\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,array,booktabs,longtable,microtype}
\usepackage[margin=28mm,headheight=14pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{153D54}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdfkeywords={mixed Tate motives, p-adic periods, Schneider conjecture, higher regulators},pdftitle={Numerical p-adic periods of mixed Tate motives and Schneider's conjecture},pdfauthor={Sihan Chen},pdfsubject={Arithmetic geometry}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\MT}{\mathrm{MT}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\G}{\mathbb{G}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cL}{\mathcal{L}}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\aug}{aug}
\DeclareMathOperator{\Fil}{Fil}
\DeclareMathOperator{\codim}{codim}
\newcommand{\HK}{\mathrm{HK}}
\newcommand{\ad}{\operatorname{ad}}

\theoremstyle{definition}
\newtheorem{assertion}[theorem]{Assertion}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\ST}{\mathsf{T}}
\title{Numerical \(p\)-adic periods of mixed Tate motives\\
       and Schneider's conjecture}
\author{Sihan Chen}
\date{27 December 2026}
\begin{document}
\maketitle
\thispagestyle{empty}
\begin{abstract}
We give a proposed proof of numerical period injectivity for
the unipotent periods of mixed Tate motives over a number field
that are unramified at a specified place above \(p\). The argument covers every prime \(p\).
With \(\log p=0\), the kernel on the full period algebra is
generated by the Kummer coordinate of \(p\). A variable logarithm
gives an injective map. The reduction to convergent iterated
integrals on one punctured line preserves the degree bound.

The main comparison concerns mixed path coefficients with two
moving endpoints. We use the December 2026 comparison preprints
of OpenAI and Davidson's method for scalar equations. We construct
a common finite approximation for the initial flags, the transport
energies and the subgroup measurements. A counting argument gives
control for a marking chosen after the arithmetic sampling.

For each \(r\ge2\) a finite collection of minors in extension
periods then gives injectivity of simultaneous localization in
degree one with coefficients in \(\Q_p(r)\) and \(\Z_p(r)\).
This yields the higher cases of Schneider's conjecture, with
the real-place contribution at \(p=2\) made explicit.

\end{abstract}

\begin{quote}\small

\end{quote}
\vfill
\begin{quote}\small
\textit{Use of artificial intelligence.}
OpenAI's ChatGPT and Codex carried out the majority of the work on
this manuscript, including the mathematical arguments, drafting,
literature searches, proof checks and revisions. These checks provide
neither independent expert review nor formal verification.
\end{quote}
\clearpage
\begingroup
\small
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:intro}

Let \(F\) be a number field and \(v\) a place above \(p\).
There are two questions about the \(p\)-adic periods of extensions
of Tate objects. Can a polynomial with algebraic coefficients
vanish at a single place without a motivic explanation? Can a global
cohomology class with \(\Q_p\)-coefficients vanish at \emph{every}
place above \(p\)? The second question concerns the rank of a
regulator. The first one concerns its entries and their products.
Even two algebraically independent elements of \(\Q_p\) are linearly
dependent over \(\Q_p\). A passage between the questions has to use
the places and the coefficient field together.

\subsection{Results and logical dependencies}
Theorem~\ref{thm:main} states the period result.
Corollary~\ref{cor:closing} gives its application to localization.
The two reductions can be read separately. Throughout, the period
algebras are the coordinate algebras of the unipotent radicals.
We fix an embedding \(\overline{\Q}\hookrightarrow\C_p\).
When a finite place is specified in advance, we choose the
embedding to induce it.

\paragraph{A. Short paths and the logarithm.}
Consider a path from the unit tangent at zero to a point closer
to zero than every other finite puncture. Keep those words
whose first integration is regular at zero. Their values are
convergent power series. In the directed union \(A\) of the
motivic coordinate algebras, let \(B\) be the algebra generated
by these coefficients. With \(\ell(p)\) the Kummer coordinate of
\(p\), the structural assertions of
Sections~\ref{sec:annulus}--\ref{sec:ring} are
\[
       A=B[\ell(p)],\qquad B=\ker D,\qquad A_{F,v}\subset B.
\]
Here \(D\) differentiates in the valuation direction and
\(A_{F,v}\) comes from motives unramified at \(v\). A comparison
on a small annulus identifies evaluation on \(B\) with the series
values. The comparison has to recover a path from a tangent,
although the two endpoints used for the cohomology calculation
are ordinary.

Write \(\ST_p(N)\) for the transfer assertion of
Theorem~\ref{thm:short} through total Tate degree \(N\).
It says that a numerical relation on one suitably normalized
line is a relation on its motivic orbit. Theorem~\ref{thm:main}
and Corollary~\ref{cor:equivalence} identify precisely what this
gives at each degree. The reduction preserves \(N\). In particular, one
can work at a finite degree without assuming the period
conjecture in higher degrees.

\paragraph{B. Higher localization.}
For \(r\ge2\) choose a totally imaginary Galois overfield
\(L/\Q\) of \(F\). The action of \(\Gal(L/\Q)\) on
\(K_{2r-1}(L)\otimes_\Z\Q\) converts a single extension period
functional into all the rows of the localization matrix.
The exact defect formula \eqref{eq:sch-defect} separates the
irreducible representations that can affect \(F\). For each relevant
representation of multiplicity \(a>0\), it suffices that
one specified nonzero polynomial of degree \(a\) in extension
periods remain nonzero. Its Tate degree is \(ar\).
Corollary~\ref{cor:sch-group} identifies the same defect with
the corank of the global group in degree two.
Corollary~\ref{cor:finite} and Remark~\ref{rem:series-test} place
all the required minors on one line. The localization argument in Section~\ref{sec:schneider}
can be read independently of the analytic transfer argument.
In particular \eqref{eq:sch-van} gives vanishing for odd primes.
For \(p=2\) it gives one copy of \(\Z/2\Z\) per real place when
\(r\) is even and vanishing when \(r\) is odd. We make no assertion
in twist \(1\).

\paragraph{C. The joint approximation.}
Part~II isolates the simultaneous comparisons in
Assertion~\ref{hyp:comparison}. Theorem~\ref{thm:conditional}
deduces transfer from them. In Part~III we construct the arithmetic
operands and prove the comparison in
Theorem~\ref{thm:simultaneous}. In Section~\ref{sec:scope} we use a
single realization for both parts of the approximation,
as provided by Lemma~\ref{disc:criterion}.
Each transport energy uses the
actual values at the two boundary components. To identify
successive values that agree only in the limit, we include a
distance comparison between them. The arithmetic comparison of
these representatives also has to survive a choice of finite
marking made after sampling. Lemma~\ref{lem:controls} handles
this choice by intersecting a large set in a finite group with
one of its translates.

The argument uses the comparison results of \cite{AC,MP,PS}
as stated in the cited preprints, together with the realization
results of \cite{OZ}. In particular,
\cite[\S11.4 and the end of \S11.7]{MP} already provides
the finite approximation procedure, including extra tests for a
constant disc. Our task is to identify a diagram of the allowed
kind with the full mixed markings and to select the arithmetic
tests for it. The scalar conclusion of
\cite[Theorem~5.1]{PS} by itself does not give the mixed
comparison. We separate these dependencies so that the period
reduction, the rank formula and the application of the
comparison results can each be checked independently.

\subsection{Relation to previous work}
Our conventions come from Deligne--Goncharov \cite{DG} and
Chatzistamatiou--\"Unver \cite{CU}. For the cyclotomic density
question see Yamashita \cite[Conjecture~4]{Ya}. The numerical
conjecture that motivates the first assertion of
Theorem~\ref{thm:main} is Dan-Cohen's
\cite[Conjecture~2.2.11]{DC}. For related formulations and
applications to integral points see
\cite[Conjecture~7.3.2]{CD}, \cite[Conjecture~5.15]{LL} and
\cite[Conjecture~2.12]{CDL}. This question involves values in a
local field. Asai's comparison with Schneider's conjecture over
\(\Q\) for odd \(p\) uses a period problem with values in
\(B_{\dR}\) \cite[Corollary~2.4.15 and Theorem~3.4.3]{Asai}.

The universality result of Kupers--Rudenko--Sierra
\cite[Theorem~A and Corollary~B]{KRS}, building on \cite{KRSLie},
is an input. Goel \cite[Theorems~1.1--1.2]{Goel} treats
complex periods and generation using ordinary endpoints.
Our generation problem imposes a strict inequality at a
specified finite place. The proof uses classical identities
for correlators \cite{GonHC,Malkin,CMRR}. Its local step is to
merge points with equal reduction modulo short coefficients,
including configurations with repeated entries.

The arithmetic argument uses the framework of \cite{AT,AC,MP,PS}
and the realization argument in \cite{OZ}. Davidson's preprint
\cite{Dav} is a direct precursor. We use his comparison of a
common point with an arc, interpolation at conjugate centers,
paired scalar equations and summation over short digit intervals.
The additional work needed here concerns the two moving endpoints,
the operators preserving the resulting flags, and compatibility of
the mixed path coefficients with the scalar comparisons. We give
the relevant constructions with the present parameters.

There are two qualifications concerning the scope of the
application. For fixed \(F\) and odd \(p\), Schneider proved the
vanishing for all but finitely many twists \(r\ge2\)
\cite[\S5, Corollar~4 and \S6, Satz~3]{Sch79}. See also
\cite[\S3.2]{Nic} and \cite[Theorem~18.3]{LRRV}.
The period test here concerns an individual specified twist,
including any exceptional one.

For odd \(p\), the
abelian case over \(\Q\) of higher localization already follows
under the hypotheses of \cite[Theorem~1.3]{Dav} by the criterion
of Nickel \cite[Theorem~4.12]{Nickel}. Indeed one can enlarge the
abelian field to a cyclotomic CM field containing \(\mu_p\).
A character of the relevant parity is
\(\psi=\rho\omega^{r-1}\), with \(\omega\) the Teichm\"uller
character and \(\rho\) even. Davidson's result gives nonvanishing
at \(r\ge2\) for the primitive representative of \(\rho\).
Omission of further Euler factors away from \(p\) preserves
nonvanishing since a root of unity times a negative integral
power of a prime cannot equal one. Nickel's criterion applies
to the \(\psi\)-component. The other parity is absent by the
regulator description recalled in Section~\ref{sec:schneider}.
The local groups in degree one with rational coefficients away
from \(p\) vanish for \(r\ge2\), and restriction is injective.
We therefore claim no priority for this consequence.
The use of conjugate regulator pairings and Artin components
also has a direct precedent in \cite[\S3]{BBdJR}.
For general \(F\) we keep the full representation and work with
minors on its multiplicity spaces.
\clearpage
\part{Periods and higher localization}

\section{The period maps}\label{sec:maps}

Let \(F\) be a number field and let \(v\mid p\) be a finite place.
Fix embeddings into \(\overline{\Q}_p\) inducing \(v\), extending them
compatibly when changing fields. Normalize the additive valuation by
\(v(p)=1\). We use rational mixed Tate motives \(\MT(F)\) as in
\cite{DG}, with the canonical graded fiber functor. Write
\[
 U_F=\ker(G_F^{\mathrm{mot}}\longrightarrow\G_m),\qquad
 A_F=\cO(U_F)=\bigoplus_{j\ge0}A_{F,j}.
\]
The degree \(j\) is the Tate index, corresponding on path homology
to weight \(-2j\). Put \(A_{F,v}=\cO(U_{F,v})\) for the subcategory
unramified at \(v\), with no restriction at other finite places.
This is a graded subalgebra of \(A_F\). For a finite set \(S\) of
finite places omitting \(v\) we have
\(A(\cO_{F,S})\subseteq A_{F,v}\).

Here is the convention for the period point. In the de Rham fiber
the opposed Hodge and weight filtrations give a splitting
\(s_H\) from the graded fiber. In a mixed Tate realization it is
given on the \(j\)-th component by the inverse to projection from
\(W_{-2j}\cap\Fil^{-j}\).
At \(v\), semistable realization gives a second splitting \(s_\phi\),
using the Frobenius slopes and the Hyodo--Kato isomorphism with a
choice of logarithm. More explicitly, with residue field of size
\(q=p^f\), the linear operator \(\phi^f\) on the semistable module
over the maximal unramified subfield of \(F_v\) acts by \(q^{-j}\)
on grade \(j\). There is a unique lift
of each graded vector in that eigenspace after scalar extension.
This follows successively along the filtration since the other
eigenvalues are different. These splittings are tensorial and natural.
We put
\[
               u_{v,\log}=s_H^{-1}s_\phi\in U_F(F_v).
\]
The order of the splittings here takes a unit vector in Hodge
coordinates to the coordinates of its Frobenius lift.
In the convention of \cite[\S\S1.2--1.3]{CU} this uses the inverse
logarithmic point. Inversion is an algebraic automorphism of the
underlying variety and negates additive characters.

All objects here have semistable realization. The objects unramified
at \(v\) have crystalline realization, by
\cite[Proposition~2.1.6 and Theorem~2.2.3]{CU}. On them the choice
of logarithm disappears. Write \(u_v\) for the corresponding point
of \(U_{F,v}\). On the full category, let \(\ell(a)\in A_{F,1}\)
be the Kummer coordinate of \(a\in F^\times\), taking the path
from \(1\) to \(a\) on \(\G_m\) and the form \(dT/T\).
This convention fixes the sign throughout. We use
\(F^\times\otimes_\Z\Q\simeq A_{F,1}\), by the Kummer
description of \(\Ext^1\) in \cite[\S\S1, 4]{DG}.

When the source is a coordinate algebra, all statements about
injectivity concern the underlying algebra over \(\Q\), or its
specified algebraic extension of scalars. They do not assert
injectivity after scalar extension to \(\Q_p\).

For any graded algebra below, the subscript \(\le N\) means
the direct sum of its homogeneous parts of degree at most \(N\).

\begin{theorem}[Numerical period injectivity]\label{thm:main}
Fix a prime \(p\), including the possibility \(p=2\).
For every \(F\) with induced place \(v\), the following hold.
\begin{enumerate}[leftmargin=*]
\item Evaluation at \(u_v\) is injective on \(A_{F,v}\).
In particular the map \(A(\cO_{F,S})\to F_v\) of
\cite[Conjecture~2.2.11]{DC} is injective for every \(v\notin S\).
\item For the branch \(\log p=0\), the kernel on \(A_F\) of evaluation
at \(u_{v,\log}\) is \((\ell(p))\).
\item For the universal logarithm, with \(\log p\) indeterminate,
the period map from \(A_F\) to \(F_v[\log p]\) is injective.
\end{enumerate}
The same statements hold with algebraic coefficients, using
\(\C_p\) and \(\C_p[\log p]\) as targets. If only \(\ST_p(N)\)
is assumed, the same conclusions hold on restriction of the
sources to degrees \(\le N\), intersecting the stated ideal
with this subspace in the second assertion.
\end{theorem}

The first assertion includes the numerical mixed Tate period
conjecture used in the study of integral points. See also the mixed Tate
case of \cite[Conjecture~7.3.2]{CD}, where the Hodge subgroup
\(F^0 U\) is trivial. In Section~\ref{sec:schneider} we deduce a
simultaneous localization result over \(\Q_p\). This deduction
requires an additional argument using the conjugates of a single
period functional.

\subsection{Path conventions}
Write \(M_X(a,b)\) for truncated path homology on
\(X=\PP^1\setminus(\Sigma\cup\{\infty\})\), with marked
points rational over the number field under discussion. Endpoints may be
ordinary or nonzero tangents. Use \cite[\S\S3--4]{DG}.
The truncation is through an arbitrary finite length \(n\).
All identities with formal series mean identities at every such
truncation. Path multiplication puts the first path on the right.
In the logarithmic coordinates the de Rham comparison of a path
has its iterated integrals as coefficients. The rightmost letter
is integrated first. The alphabet consists of \(X_a\) for
\(a\in\Sigma\), corresponding to \(dT/(T-a)\). We use the notation
\[
        J_g(a,b)=g\cdot 1_{ab},\qquad g\in U_F,
\]
where \(1_{ab}\) is the graded unit path. The coefficients of
length \(n\) are in \(A_{F,n}\) and satisfy shuffle. The local
inertia logarithm at its own tangent is a Tate generator fixed by
\(U_F\). These assertions use the canonical identification in the
graded fiber, in which the unit has series \(1\). We extend the
field in finite steps as necessary. For \(E/F\) finite,
\(U_E\to U_F\) is faithfully flat by \cite[\S2.16]{DG} and the
common grading section. Hence \(A_F\to A_E\) is injective.
The period points are compatible with these maps since the
splittings commute with scalar extension and powers of Frobenius.

\section{Transfer at a specified place}\label{sec:transfer}

Call a path short if it runs from the unit tangent \(0^+\) to
an ordinary point \(x\ne0\) of a line
\[
          X=\G_m\smallsetminus\Sigma',\qquad
           |x|_v<|a|_v\quad (a\in\Sigma').
\]
Here \(\Sigma'\) consists of finitely many nonzero points.
Retain the words not ending on the right in \(X_0\), including the
empty word. We call their coefficients in \(J_g(0^+,x)\) the short
coordinates. The associated \emph{series values} are obtained by
ordinary power series at zero, with zero initial constants for all
nonempty retained words. The first integration is of a form regular
at zero. In every subsequent integration against \(dT/T\) the
integrand prior to multiplication by that form has zero constant
term. The series converge at the endpoint. Indeed in degree \(j>0\)
at length \(n\) their coefficients have absolute value at most
\(j^n\rho^{-j}\), where \(\rho=\min_{a\in\Sigma'}|a|_v\)
and the absolute value is normalized by \(|p|_v=p^{-1}\).
This follows by expanding each regular letter as a geometric series
and using \(|1/l|_v\le l\) at each integration in degree \(l\le j\).
If there are no nonzero punctures, only the empty word is retained.

\begin{example}
For \(j\ge1\) and \(a\in\Sigma'\) the series value of the word
\(X_0^{j-1}X_a\) is
\[
                  -\sum_{m=1}^{\infty}\frac{(x/a)^m}{m^j}.
\]
At \(j=1\) this is the power series for \(\log(1-x/a)\).
Integrating against \(dT/T\) divides the \(m\)-th coefficient
by \(m\) and gives the next value. A word ending in \(X_0\)
would require an initial choice of logarithm.
\end{example}

\subsection{One normalized line}
Fix a finite Galois extension \(K/\Q\) and a place \(\mathfrak q\mid p\)
given by an embedding in \(\C_p\). Take a primitive element \(T_*\)
of \(K\) such that
\begin{equation}\label{disc:normal}
  \ord_{\mathfrak q}(T_*)>0,\qquad
  \ord_{\mathfrak r}(T_*)<0\quad(\mathfrak r\mid p,\ \mathfrak r\ne\mathfrak q),
  \qquad T_*^{-1}\in\cO_K[1/p].
\end{equation}
All \(\ord_{\mathfrak r}\) have value one on a uniformizer.
Take a nonempty finite Galois-stable set \(\Sigma\subset K^\times\)
with \(a^{-1}\in\cO_K\) for all \(a\in\Sigma\), and put
\[
       X=\PP^1_K\setminus(\{0,\infty\}\cup\Sigma).
\]
The path \(0^+\to T_*\) is short.

\begin{theorem}[Transfer on one line]\label{thm:short}
Under \eqref{disc:normal}, every polynomial over \(K\) vanishing
on the retained series values at \(T_*\) vanishes on the corresponding
coefficient functions of \(g\cdot 1_{0^+,T_*}\) on \(U_K\).
\end{theorem}

For the fixed embedding, write \(\ST_p(N)\) for this implication for all such normalized
data and all polynomials of weighted degree at most \(N\).
A retained coordinate has weight its length, and constants have
weight zero. We evaluate the empty word as the constant \(1\).

\begin{proposition}\label{prop:transfer}
Assume \(\ST_p(N)\). For any finite family of short paths and any polynomial over
\(\overline{\Q}\) of weighted degree at most \(N\), vanishing at the series values implies vanishing
at their short coordinates as a regular function of one common \(g\).
This is an identity in \(\overline{\Q}\otimes A_E\) for a field
\(E\) containing the data.
\end{proposition}

Only the implication from a numerical zero to a motivic identity
is used here. Identifying the values of the series with periods is a
different issue, addressed in Section~\ref{sec:annulus}.

\begin{proof}
Pass to a finite Galois extension \(K/\Q\) containing all data,
including the coefficients of the polynomial. Write \(\mathfrak q\)
for the selected place on \(K\).
Put \(s=a/x\) for every nonzero deleted point of each path.
Thus \(\ord_{\mathfrak q}(s)\le-1\). We may add a deleted point to
ensure a nonempty list.
By weak approximation choose a primitive element \(\pi\) of \(K\)
with
\[
 \ord_{\mathfrak q}(\pi)=1,\qquad
 \ord_{\mathfrak r}(\pi)<0,\quad
 \ord_{\mathfrak r}(\pi s)\le0
                 \quad(\mathfrak r\mid p,\ \mathfrak r\ne\mathfrak q)
\]
for every \(s\). For primitivity one may perturb a preliminary
choice by a sufficiently \(p\)-adically small rational multiple
of any primitive element. Each proper intermediate field forbids
at most one such multiple, and there are only finitely many fields.
Choose a positive rational integer \(d_0\) prime to \(p\) clearing
all denominators of \(\pi^{-1}\) and \((\pi s)^{-1}\) away from
\(p\). Write \(T_*=\pi/d_0\), and rescale the variable of each path
by \(T=T_* z/x\). Delete from the common line every conjugate of
every \(T_*s\), in addition to zero and infinity. The new punctures
have integral inverses, since the valuation inequalities apply
at every prime above \(p\). In particular the open disc of radius
one has no other puncture. No conjugate of \(T_*\)
is a puncture, since the set of punctures is Galois-stable and
\(T_*\) is not one. The same choice of \(d_0\) ensures
\(T_*^{-1}\in\cO_K[1/p]\).

The pullback of \(dT/(T-T_*s)\) is \(dz/(z-a)\).
The regular solutions therefore match by uniqueness of the recursion
at zero. On the path torsors a change of initial tangent acts by multiplication on the right
by a series in \(X_0\) of constant term one. It does not affect a
retained coefficient. This holds also for the unit orbit, by
composition with the path on the punctured tangent line. Thus
rescaling and filling punctures express the given values on this
one line, with the same expressions for the short coordinates.
The expressions hold simultaneously for the same
element of \(U_K\), by functoriality of the path actions. All changes preserve
word length, so Theorem~\ref{thm:short} in the stated degree range
applies to the resulting polynomial. The injections under extension
of scalars in the path conventions descend the identity to \(E\).
\end{proof}

\section{A small annulus and two ordinary endpoints}\label{sec:annulus}

The next proposition identifies the numerical specialization to
which Proposition~\ref{prop:transfer} applies. The nonzero punctures
may have arbitrary collisions in reduction.

\begin{proposition}\label{prop:analytic}
At the semistable point defined by the geometric Hyodo--Kato comparison,
all short coordinates are their series values.
\end{proposition}

The motivating good-reduction comparison is the interpretation
of Frobenius-fixed paths and Coleman functions in
\cite[Proposition~5.3 and \S\S5--6]{DCAndre}. Here we need to allow
bad reduction of the configuration of punctures. We make the
comparison on a smaller space where the other punctures are absent.
Using two ordinary endpoints, we can compare lifts in degrees
zero and one on their path module. The two lifts determine the
conjugate of the initial inertia generator. Its centralizer
accounts for exactly the ambiguity that is harmless for retained
coefficients.

We work first with the logarithm implicit in the geometric comparison.
Section~\ref{sec:ring} will establish branch independence on the
short coordinates by an argument that uses no transfer theorem.

\subsection{Ordinary endpoints and the double}
Fix a short path on \(X=\G_m\setminus\Sigma'\) from \(0^+\) to \(x\).

Take \(y=-x\) and \(Y=\G_m\), so \(x,y\) are distinct ordinary
points on \(X\) and \(Y\). For \(n\ge1\) let
\[
 f_n=(T_1-x)(T_n-y)\prod_{i=1}^{n-1}(T_i-T_{i+1}).
\]
On the \(n\)-fold power of either curve \(Z\), write \(D_n\) for
\(f_n=0\). Write \(B_n(Z)\) for the finite scheme over \(Z^n\)
\[
                 b(b-f_n)=0
\]
with involution \(b\mapsto f_n-b\). This is the double obtained by
identifying two copies of \(Z^n\) along \(D_n\). The identity
\[
 H^n(B_n(Z))^- = H^n(Z^n,D_n)
\]
uses the minus part for this involution. Indeed in the closed-cover
complex for the two copies, use their difference on the intersection.
The involution acts by minus one on this last term because it
reverses the two indices. In the negative summand, using the
difference of the restrictions to the two components as coordinate
makes this precisely the relative complex. This convention is
functorial for restriction to smaller domains. The factor two is
invertible also in rational \(2\)-adic cohomology.

In the algebraic setting the relative group is the dual of
\(M_Z(x,y)\), compatibly with realization. We spell out the
identification used here. Closed descent on \(D_n\) gives the
alternating complex of its labeled faces and their intersections.
A proper subcollection of the \(n+1\) faces has intersection a
power \(Z^s\), with one free coordinate per block disjoint from
the endpoints. The full intersection is empty since \(x\ne y\).
The normalization is Beilinson's path construction as presented
in \cite[Propositions~3.4 and~3.10, \S\S3.11--3.13]{DG}.
For the integral topological construction with distinct endpoints
see also \cite[Theorem~1.1]{Loo}.
We use chronological coordinates and the sign convention of
\cite[Proposition~3.2]{OZ}. Here are the details that matter for
iterated integrals. Label the faces by the gaps in
\((x,T_1,\ldots,T_n,y)\), starting with zero. An intersection is
indexed by the set \(J\) of imposed equalities. Its complement \(S\)
has size \(s+1\) and lists the gaps before, between and after
the \(s\) free blocks. After shifting the relative complex by \(n\)
and multiplying the summand for \(J\) by
\((-1)^{\sum_{j\in J}j+\binom{|J|}{2}}\), the vertical differential
in column \(-s\) is \((-1)^s d\). Deleting the \(i\)-th element of
\(S\), numbered from zero, has sign \((-1)^{s+i}\).
Indeed, for that element \(b\), exactly \(b-i\) imposed labels
precede it. The change of the exponent in the multiplier is
\(b+|J|\), and the shift contributes \(n\).

For each \(s\), sum all these copies of the cochains of \(Z^s\)
and project modulo images of the degeneracies, which forget a
coordinate. This gives a chain map to the truncated normalized
complex with horizontal differential
\(\sum_{i=0}^s(-1)^{s+i}\delta_i^*\) for \(s>0\), where the
cofaces insert \(x\), duplicate a coordinate or append \(y\).
The homotopy equivalence of \cite[Proposition~3.10]{DG} is
universal in the simplicial object, so the construction works
already in the category of motives. In particular its validity
does not depend on the number of punctures.

For clarity, the reduced cochain motive of a split punctured
affine line with \(m\) finite punctures is
\(\bigl(\Q(-1)[-1]\bigr)^{\oplus m}\), by localization and the splitting
by a rational point. In normalized degree \(s\) the quotient
by degeneracies leaves its \(s\)-th tensor power. The shift by
\(s\) puts this piece in the mixed Tate heart. Thus the resulting
object is an iterated extension in that heart. In de Rham
realization the logarithmic forms on \(\PP^1\) give a model
with zero differential. The normalized column of index \(s\)
is the space of words in \(s\) such forms. A logarithmic word
evaluates on a path by integration in chronological order on the
ordered simplex, as in \cite[\S\S3.11--3.13]{DG}. This identifies
the shifted relative object with the dual of the path module
with the conventions above. Both endpoints used in this
identification are ordinary.

We use the following precise realization facts.
\begin{enumerate}[leftmargin=*]
\item The realizations and natural comparison isomorphisms of
\cite[\S4.2, in particular (4.2) and the comparison diagram
preceding Remark~4.16]{DN} identify the algebraic Hyodo--Kato
realization of this motive with the potentially semistable
module of its \'etale realization and induce its de Rham
comparison. This applies to the cohomological motive of the
double and to its summand. In particular the use of the singular
double requires no smoothness hypothesis on the double.
See also \cite[\S3.1.3]{Shao}.
\item By \cite[Theorems~5.1 and~5.3]{Shao} analytification over
\(\C_p\) identifies these algebraic Hyodo--Kato groups with the
geometric analytic ones, compatibly with Frobenius, monodromy,
Galois and the comparison to de Rham cohomology. Using an actual
variety \(B_n(Z)\) lets us apply this result directly to a
cohomology group with its involution.
\end{enumerate}

\subsection{Restriction to the annulus}

Let \(A\) be the dagger annulus with coordinate \(U=T/x\) and
algebra \(\C_p\langle U,U^{-1}\rangle^\dagger\). In the sequel
\(B_n(A)\) denotes the finite dagger space over \(A^n\) defined
by the same double equation. The maps to \(X\) and \(Y\) extend
to strict neighborhoods of \(A\) because
\(|x|_v<|a|_v\) at all other punctures. Both endpoints, \(U=1\)
and \(U=-1\), lie in the annulus. The maps of doubles induce
restriction in geometric Hyodo--Kato and de Rham cohomology.
We recall the passage to dagger spaces to specify which de Rham
complex is being used. The cohomology theories are pulled back
to the dagger \'eh-site as in
\cite[\S\S2.3 and 3.2]{Shao}. Analytifications are partially
proper, and passing to their dagger structure leaves the
cohomology unchanged. On each smooth dagger affinoid in the face
diagram the cohomology is the filtered colimit over strict
neighborhoods. See \cite[Lemma~3.23, Remark~3.24 and
Proposition~3.25]{Bosco}. In particular all the restriction
maps in the finite face diagram use the same overconvergent
theory.

Here are further details of the descent calculation. Over a
smooth base ring \(R\) of the \(n\)-fold power, the center of the
double where the two branches meet has ideal \(I=(b,f_n)\).
Since \(I^2=f_n I\) and \(f_n\) is a nonzero divisor on the double,
its blowup is covered by the \(f_n\)-chart. Adjoining the idempotent
\(b/f_n\) gives \(R\times R\). The preimage of the center is two
copies of \(D_n\). The blowup square consequently computes the
closed-cover complex used above. For a union of faces \(gh=0\)
one separates \(g=0\) and \(h=0\) in the same way by the ideal
\((g,h)\), using \(g+h\) in place of \(f_n\). The two factors have
no common component. Indeed the face equations passing through
any point are independent, by the block description and \(x\ne y\).
The reduced intersections are again unions of coordinate faces
in these local coordinates. Iterating gives the alternating face
calculation, also on the annulus. Equivalently one may take the
nerve of the cover by the components and remove repetitions.

By \cite[Propositions~3.11 and A.7]{Shao}, the smooth dagger
powers have finite-dimensional Hyodo--Kato cohomology and the comparison
identifies its derived scalar extension to \(\C_p\) with de Rham
cohomology.
Indeed one can take both deleted sets empty in the finiteness
statement. The finite descent diagram gives the same conclusions
for the negative part of the double. Equivalently, for the
completed coefficients one has the dagger comparison and
finiteness of \cite[Theorems~3.28 and~3.29]{Bosco}. We first use
the geometric coefficient field of \cite{Shao}, the maximal
unramified extension of the local unramified field. We may then
extend its finite-dimensional cohomology groups to the completion
\(\breve{\Q}_p\), with scalar extension of Frobenius. On these
finite-dimensional groups the comparison to \(\C_p\) is ordinary
extension of scalars.

In particular the restriction
from \(B_n(Y)\) to \(B_n(A)\) is an isomorphism on negative
Hyodo--Kato cohomology. To check this after scalar extension,
on de Rham cohomology the inclusion of the annulus into the
torus is an isomorphism on each power. In one variable integrate
the Laurent series except the \(dU/U\) term. Division by a nonzero
integer loses at most polynomial growth, so it preserves
overconvergence. Integrate one variable at a time on products,
leaving precisely the exterior algebra on the logarithmic forms.
The alternating face computation now proves the assertion for
the doubles. On finite-dimensional spaces an isomorphism after
extension to \(\C_p\) detects an isomorphism over
\(\breve{\Q}_p\).

Thus restriction from \(X\), followed by inverse restriction
to \(Y\) and dualization, gives a Frobenius-compatible map
\begin{equation}\label{eq:hk}
             M_Y(x,y)_{\HK}\longrightarrow M_X(x,y)_{\HK}
\end{equation}
over \(\breve{\Q}_p\). Its de Rham description over \(\C_p\)
is the same composition of restrictions and dualization.
Nothing here identifies the full \(p\)-adic \'etale fundamental
group of an annulus with that of the torus.

\subsection{The formula in de Rham coordinates}
Put
\[
  \Omega_X=X_0\frac{dT}{T}+\sum_{a\in\Sigma'}X_a\frac{dT}{T-a},
  \qquad d\Psi=\Omega_X\Psi-\Psi X_0\,dT/T,\qquad\Psi(0)=1.
\]
This regular factor exists on the open disc of radius
\(\min_{a\in\Sigma'}|a|_v\), with infinite radius for an empty set.
In degree \(m>0\) in \(T\) one inverts \(m-\ad X_0\).
Its inverse is a finite geometric sum at any fixed word bound.
Each contribution in length at most \(n\) uses at most \(n\)
regular letters and at most \(n\) commutators in total.
Hence the losses from denominators are bounded by a fixed
polynomial in \(1+m\), after factoring out the radius bound
from the expansions of the regular forms. This proves the asserted
convergence. Its retained coefficients are exactly the series
values, by the differential recursion. In fact the subtracted
term involves only words ending on the right in \(X_0\).

We claim that in the de Rham realization the map
\eqref{eq:hk}, evaluated on the generating polynomial for the
torus, has formula
\begin{equation}\label{eq:analytic}
          \exp(LX_0)\longmapsto
              \Psi(y)\exp(LX_0)\Psi(x)^{-1}.
\end{equation}
Here \(L\) is an indeterminate and the exponentials are truncated.
The formula determines a linear map by taking coefficients in
\(L\).

To verify this, put \(E=\cO^\dagger(A)\), and use the two-term
algebra \(E\to E\,dT/T\). On each power of the annulus the
ordinary tensor power of this complex maps quasi-isomorphically
to the overconvergent de Rham complex, by the Laurent computation
above. This map respects faces and degeneracies. We can therefore
calculate with the finite normalized bar complex of the two-term
algebra, using the same normalization as for the algebraic faces.
Indeed that normalization is a quasi-isomorphism on the source
torus and the restriction to the annulus is a quasi-isomorphism
at each column, also on normalized summands. Degree zero in the
total complex consists of words in one-forms. The boundaries
come from words with exactly one zero-form \(h\) in a slot.
Reading in chronological order, the relation replaces \(dh\)
in that slot by the difference between deleting the slot and
multiplying the following form by \(h\), and deleting the slot
and multiplying the preceding form by \(h\). At a missing following
or preceding form take \(h(y)\) or \(h(x)\), respectively.
For example
\[
        [dh\mid\omega]=[h\omega]-h(x)[\omega],
 \qquad [\omega\mid dh]=h(y)[\omega]-[h\omega].
\]
These signs follow from the vertical sign \((-1)^s\), the
Koszul sign at the zero-form and the two adjacent cofaces.
For a single slot the formula is \([dh]=h(y)-h(x)\).

Give \(E[L]\) the derivation with \(dL=dT/T\). Any one-form
over this ring has a primitive unique after specifying its value
at \((x,0)\). Indeed, write in powers of \(U\) with polynomial
coefficients in \(L\) and use \(dU/U\). On the coefficient of
\(U^m\), \(m\ne0\), invert \(m+\partial_L\) by a finite sum.
At \(m=0\) integrate the polynomial in \(L\). These operations
preserve overconvergence by the same polynomial bound, and the
kernel consists of constants. Starting with \(1\), successively
multiply by the next one-form, take the primitive vanishing at
\((x,0)\), and finally evaluate at \((y,L)\). This functional on
words through length \(n\) takes values in polynomials of degree at
most \(n\). Integration by parts gives precisely the relations just
listed, so the functional descends. On \(s\) copies of \(dT/T\)
it gives \(L^s/s!\), as desired for the torus.

Writing each chronological word in reverse order as a monomial
in our alphabet, the differential equation for the resulting series
of primitives is \(dC=\Omega_X C\) with \(C(x,0)=1\).
The unique solution is
\(\Psi(T)\exp(LX_0)\Psi(x)^{-1}\).
This proves \eqref{eq:analytic} directly on the relative realization.

\subsection{Recovering the path from its inertia}
On the torus the ratio of the endpoints is \(-1\). The Kummer
path object is split, since the ratio is torsion, and the unipotent
action on the based torus group is trivial. Thus the first two
terms \(1,X_0\) of the polynomial on the left of
\eqref{eq:analytic} are the Hodge coordinates of the Frobenius
lifts of their respective grades. Their images on the right are
\[
        \Psi(y)\Psi(x)^{-1},\qquad
        \Psi(y)X_0\Psi(x)^{-1}.
\]
The lowest grades of these vectors are \(1\) in degree zero and
\(X_0\) in degree one.

We justify uniqueness after the geometric scalar extension.
Over \(\breve{\Q}_p\) use the semilinear Frobenius \(\phi\)
itself. In grade \(j\) it acts as \(p^{-j}\sigma\) on coefficients
in the rational Tate basis, where \(\sigma\) is isometric. The
lifts of a rational graded vector obtained over the finite
unramified field satisfy \(\phi z=p^{-j}z\), by uniqueness for
\(\phi^f\) there. A nonzero difference of two lifts with this
property would first occur in some degree \(i>j\), giving
\(p^{-i}\sigma a=p^{-j}a\) for a nonzero vector \(a\).
Taking norms is a contradiction. Here passing a rational graded
vector between de Rham and Hyodo--Kato uses the canonical Tate
comparison. The weight filtration and its graded quotients are
already defined over the finite field of coefficients.
Thus \eqref{eq:hk} carries these two lifts to the unique lifts of
the indicated grades.

Write \(u=u_{v,\log}\) for the point using this comparison and
\(J_u(z)=J_u(0^+,z)\). In path homology the empty path from \(x\)
to \(y\) is the composite of the two units via \(0^+\).
The word \(X_0\) is the same composite with the logarithm of
inertia inserted at the tangent. Applying \(u\), which fixes this
inertia at its own base, the two unique lifts must have Hodge
coordinates
\[
         J_u(y)J_u(x)^{-1},\qquad
         J_u(y)X_0J_u(x)^{-1}.
\]
Inverting the first factor and multiplying by the second gives
\[
                 J_u(x)X_0J_u(x)^{-1}
                    =\Psi(x)X_0\Psi(x)^{-1}.
\]
The identities hold to every finite order. It follows that
\(\Psi(x)^{-1}J_u(x)\) is a power series in \(X_0\) alone.
Indeed, a homogeneous polynomial commuting with \(X_0\) must
have every nonconstant monomial starting with \(X_0\), by comparing
the two products. Cancel that letter and induct. Use the identity
through order \(n+1\) for the degree \(n\) assertion. The constant
term is one, so the retained coefficients agree. This proves
Proposition~\ref{prop:analytic}.\hfill\(\square\)

\section{Generation by local paths}\label{sec:cyclic}

Take the filtered union \(A=\varinjlim_E A_E\) over all number
fields in \(\overline{\Q}\), using the chosen \(p\)-adic embedding.
The colimit consists of regular functions, each given at a finite
stage. Let \(I=A_{>0}\), and let \(B\subset A\) be the graded
\(\Q\)-algebra generated by all short coordinates. We will prove
\begin{equation}\label{eq:generation}
                        A=B[\ell(p)] .
\end{equation}
Passing to the union permits the choice of auxiliary roots of
unity and affine coordinates. All constructions in a fixed
expression use only finitely many such elements.

The classical operations on correlators used below are cyclic
symmetry and distribution. For Goncharov's correlators see
\cite{GonHC} and \cite[\S2.2, especially \S2.2.3]{Malkin}.
For the corresponding formal identities and their motivic
realization see \cite[relation~(A1), Propositions~12 and~50]{CMRR}
and \cite[Theorem~C.a and Theorems~7.28--7.29]{KRSLie}.
We verify the identities directly in our word convention. The
additional step here is to compare configurations with the same
reduction modulo the subspace spanned by short coordinates.
\subsection{Cyclic coefficients}
Fix \(n\ge2\). We first work in \((I/I^2)_n\). For a finite set
\(S\) of finite punctures on the affine line let \(v_a\) be the
unit tangent in the coordinate \(z-a\) at \(a\in S\).
Use \(v_\infty\) with coordinate \(1/z\). Put
\[
 J_a=J_g(v_\infty,v_a),\qquad
 C(a_0,\ldots,a_n)=[X_{a_1}\cdots X_{a_n}](J_{a_0}-1)
                                   \pmod {I^2}.
\]
Brackets mean coefficient extraction. The tuple may have repeated
entries. It suffices for \(S\) to contain all its entries. Indeed
filling extra punctures acts by putting the corresponding generators
equal to zero. Changing a tangent multiplies the series at one
end by an exponential in a local inertia generator with a Kummer
coordinate as scalar. Its effect on degree \(n\) modulo \(I^2\)
vanishes. This follows either by composition or by the description
of the punctured tangent line in \cite[\S4]{DG}. Consequently
\(C\) is invariant under a common affine change of the entries.
The logarithmic forms transform exactly by relabeling in such a
change.

\begin{lemma}\label{lem:cyclic}
The coefficient \(C\) is invariant under cyclic rotation.
The classes of these coefficients span \((I/I^2)_n\).
\end{lemma}
\begin{proof}
At the base tangent \(v_\infty\), the sum of the logarithms
of finite inertia transported by the canonical unit paths equals
the negative of the inertia logarithm at infinity. This is the
identity \(X_\infty=-\sum_{a\in S}X_a\) in the graded de Rham
realization, from the residues of the logarithmic forms. Apply
\(g\) and use invariance of each local Tate generator at its own
basepoint. Thus
\[
      \sum_{a\in S}J_a^{-1}X_aJ_a=\sum_{a\in S}X_a,\qquad
      \sum_{a\in S}[X_a,J_a-1]=0\pmod {I^2}.
\]
The coefficient of \(X_{a_0}\cdots X_{a_n}\) in the last
identity gives the rotation. Only the two ends are cut, so no
multiplicity or distinctness condition is needed.

It remains to check that these coefficients suffice. The
universality theorem of Kupers, Rudenko and Sierra
\cite[Theorem~A and Corollary~B]{KRS} gives spanning by motivic
multiple polylogarithms over each number field. We explain the
passage to our frames. A homogeneous frame is a graded vector and
a graded covector giving a matrix entry on the unipotent group.
Such entries span its coordinate algebra by the matrix coefficient
description of an affine group and the tensor product formula.
On taking differentials at the identity, products of positive
degrees disappear and one obtains the cotangent space \(I/I^2\).
In degree \(n\), a length-\(n\) iterated integral is the entry
from the unit path to a word of length \(n\). Dualizing
the representation negates its infinitesimal matrix, up to
transpose, and does not change the resulting span. One can
also use \cite[Lemma~2.1 and the proof of (2.3)]{Goel}, which
gives the stronger spanning statement using ordinary paths
with all \(n+2\) entries distinct. No distinctness assumption
will be needed in the reduction below.
For two finite endpoints add ordinary endpoints to the punctures
temporarily and use tangents there. In the resulting line the
path from \(v_a\) to \(v_b\) has translated series \(J_b J_a^{-1}\).
After filling the added punctures its length-\(n\) coefficients
modulo products are differences of the stated classes. The same
argument covers tangents, with the identity path at infinity if
needed. This proves spanning.
\end{proof}

\subsection{Merging a residue class}
Let
\[
           D_n=(I/I^2)_n\,/\,\im(B_n),
\]
where \(B_n\) here means the homogeneous degree-\(n\) part of \(B\).
In this section we write \(\bar C\) for the image of \(C\) in
\(D_n\). The variety used in the preceding section will no longer
be needed.

\begin{lemma}\label{lem:merge}
Suppose the entries are integral at the chosen place, with at
least two distinct reductions. Replacing the entries of any one
residue class by a single integral lift of that reduction does
not change \(\bar C\).
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:cyclic}, rotate the tuple so that the
distinguished endpoint \(a_0\) is outside the moving class.
Write \(b\) for the chosen lift. Each distinct point \(a\) in
the class moves according to
\[
                  a(t)=b+t(a-b)
\]
and all other points are fixed. Work with a separate generator
for each distinct point before merging. At \(t=0\) use the list
with the single merged point \(b\). The substitution \(\iota\)
sending its generator to the sum of all generators in the class
and fixing the others takes a path series to the series with every
moving letter interpreted as the same logarithmic form.

Use as parameter line the complement of \(0,\infty\) and the
finite nonzero collision parameters. All such nonzero parameters
have absolute value greater than one. Indeed collisions of distinct
members of the class occur only at zero. A collision with a fixed
point \(d\) requires \(t=(d-b)/(a-b)\), with numerator of norm one
and denominator of norm less than one. This includes possible
collisions with the fixed endpoint. A stationary member \(a=b\)
adds no new parameter.

We detail the comparison at the collision. In a complex embedding
take the path series \(P(t)\) from \(v_\infty\) to \(v_{a_0}\)
in a locally flat family away from the collision parameters.
We use the differential equation for multiple polylogarithms
of \cite[Theorem~2.1, (21)]{GonMP}. We give the calculation to
account for coincident letters and fixed tangents. In matrix
form the equation and the property of its residue that we need are
\[
              dP=\sum_s N_s\,\frac{dt}{t-s}P,\qquad
              N_0\iota=0,
\]
where the \(N_s\) are integral degree-one raising operators.
For a chronological word of poles \(w_1,\ldots,w_m\)
write \(\widehat P_j\) for the coefficient omitting position \(j\)
and set both exterior omissions equal to zero. Cut the endpoints
off at \(w_0=1/\epsilon,\ w_{m+1}=a_0+\epsilon\). Differentiating
under the integral and integrating by parts gives the sum
\[
 \sum_{j=0}^m(\widehat P_j-\widehat P_{j+1})\,
                   d_t\log(w_{j+1}-w_j).
\]
An identically zero gap has identically zero boundary numerator
before partial fractions and is omitted. At infinity the first
logarithmic derivative is \(O(\epsilon)\). At the other end a
pole identical to \(a_0\) gives zero logarithmic derivative.
Every other final gap can be replaced by \(a_0-w_m\) up to an
\(O(\epsilon)\) error. The omitted integrals grow at most as fixed
powers of \(1+|\log\epsilon|\). The regular-singular expansions
at both fixed ends have locally holomorphic coefficients in \(t\)
and fixed residues, so taking the constant terms commutes with
differentiation. All remaining gaps are affine in \(t\).
The residue at zero comes only from distinct adjacent members of
the moving class. On \(\im\iota\) their two omissions agree, proving
the second identity.

For a path series \(S\) on the parameter line let \(H(S)\)
replace its generator at \(s\) by \(N_s\). The formula
\[
                  S\otimes P_0\longmapsto H(S)\iota(P_0)
\]
defines a morphism of mixed Tate motives
\[
 M_{\rm par}(0^+,1)\otimes M_{\rm merged}(v_\infty,v_{a_0})
             \longrightarrow M_{\rm original}(v_\infty,v_{a_0}).
\]
We verify both the rationality and the compatibility with
comparison in this assertion. Use a common length bound \(n\)
and truncate the output to the same bound. Each \(N_s\)
raises length by one, so the formula is bilinear on the two
truncations and is zero on terms of total length greater than
\(n\). All its coefficients are rational in the split word
bases. Thus it preserves the grading, hence also the two
filtrations in the de Rham realization.

Fix a complex embedding and choose a Betti path on the merged
line with fixed radial ends and a Betti path on the parameter
line from its unit tangent at zero to \(1\). The former
contour misses a neighborhood of \(b\) and works for all sufficiently small \(t\), also when some
letters are repeated. Its regularized integrals are holomorphic
there, with value \(\iota(P_0)\) at zero. Drag this path along
the parameter contour from a small initial cutoff to \(1\).
Transport in the parameter equation grows by at most a power
of the absolute logarithm of the cutoff. The error from replacing
the initial series by \(\iota(P_0)\) therefore tends to zero.
The tangential exponential at the parameter origin fixes
\(\iota(P_0)\) exactly. The series of the resulting Betti path
is thus the stated formula.

To pass from path classes to a comparison of linear maps, choose
a reference path and identify the truncated path space with the
group ring of loops modulo the \((n+1)\)-st power of its
augmentation ideal. Thus genuine paths span the Betti space.
At each embedding the formula on spanning pairs agrees with a
Betti path and therefore carries rational Betti vectors to rational
Betti vectors. The comparison isomorphism shows at once that the
assignment respects every linear relation between spanning pairs.
The construction with conjugate contours agrees with conjugation.
These are exactly the data of a morphism of the systems in
\cite[\S2.13]{DG}. Full faithfulness
\cite[Proposition~2.14]{DG} now gives the claimed motivic
morphism. The product of the two graded units has image the
graded unit of the target, so the formula also holds on their
translates by a common \(g\).

Only retained words of the parameter occur because \(N_0\iota=0\).
Their coefficients belong to \(B\). In total degree \(n\), the terms
using positive degrees from both paths are products. The term of
degree \(n\) from the parameter alone is in \(B_n\). What remains
in \(D_n\) is the coefficient with \(\iota\) applied to the
merged path. Extracting a specified word from this substitution
identifies each moving letter with the merged one, with coefficient
one. This proves the lemma.
\end{proof}

\subsection{Distribution after merging}

\begin{proposition}\label{prop:gen}
The algebra \(A\) is generated by \(B\) and \(\ell(p)\).
\end{proposition}
\begin{proof}
If all entries of a tuple are equal, its coefficient in degree
\(n\ge2\) vanishes modulo products by shuffle on a single letter.
Otherwise subtract one entry and divide by a difference of
maximal absolute value. The resulting entries are integral and
use at least two residue classes. Translate by an integral element
making every entry a unit. Such a translation exists after finite
extension since the residue field of the algebraic closure is
infinite. We have made only affine changes. Apply
Lemma~\ref{lem:merge} successively, including to singleton classes,
choosing the Teichm\"uller lift for each nonzero reduction.
Consequently it suffices to treat tuples \(a_0,\ldots,a_n\) of
roots of unity of order prime to \(p\) with at least two reductions.

We verify the distribution formula in the form of
\cite[Proposition~12, (15)]{CMRR}. To see directly why the
distinguished entry has no summation index in our convention,
use the power map \(z\mapsto z^p\), with the target punctured
at zero, infinity and all the \(a_i^p\), and the source punctured
at their full inverse image. In logarithmic forms we have
\[
          d\log(z^p-a_i^p)=
               \sum_{b^p=a_i^p}d\log(z-b).
\]
Use the source endpoints \(v_\infty,v_{a_0}\).
At the finite endpoint the tangent changes by \(p a_0^{p-1}\).
At infinity the local map in the two reciprocal coordinates is
\(u\mapsto u^p\), with leading coefficient one. In particular a
cutoff \(u=\epsilon\) maps to \(\epsilon^p\), and the two
regularizations agree because the inertia generator maps to
\(p\) times the target inertia generator. This last assertion also
follows directly on the truncated series by matching the two
radial exponentials. The induced map on words preserves degree,
sends the unit to the unit and carries Betti paths to Betti paths
with the indicated tangents at every embedding, so it is motivic
by \cite[Proposition~2.14]{DG}. Changing the finite tangent back
does not affect \(C\). Thus
\[
 \bar C(a_0^p,\ldots,a_n^p)
   =\sum_{\substack{b_i^p=a_i^p\\1\le i\le n}}
                       \bar C(a_0,b_1,\ldots,b_n).
\]
Every choice of the \(b_i\) has the same reductions as the
original tuple, including at positions where \(a_i=a_0\).
Lemma~\ref{lem:merge} applies to each class, using rotation again
when the class contains the distinguished endpoint. Each summand
is therefore \(\bar C(a_0,\ldots,a_n)\). The choices are made
independently at every position, even for repeated letters.
The multiplier is \(p^n\).

For some \(h>0\) all the \(a_i\) are fixed by the \(p^h\)-power
map. Iteration gives \((p^{hn}-1)\bar C=0\). The coefficient
space is rational, hence \(D_n=0\) by Lemma~\ref{lem:cyclic}.

In degree one take \(a\ne0\) and choose integers \(m>0,k\) with
\(m v(a)=k\). The unit \(a^m p^{-k}\) has a positive integral
power \(c\) reducing to one. If \(c\ne1\), then \(\ell(c)\)
is the short coefficient of \(dT/(T-1)\) from \(0^+\) to \(1-c\).
Indeed pull back \(dZ/Z\) by \(Z=1-T\). If \(c=1\), its Kummer
coordinate is zero. Additivity gives degree-one generation.
Induction on degree now proves \eqref{eq:generation}, since
products of positive degrees in degree \(n\) involve only
strictly lower degrees.
\end{proof}

\section{The valuation direction}\label{sec:ring}

Write \(\nu\) for the homogeneous Lie element of degree one
defined by the additive valuation,
\[
                \langle d\ell(a),\nu\rangle=v(a).
\]
The tangent space of a pro-unipotent group is the dual of its
indecomposables, with projective limits understood. In degree
one there are no products. Thus \(\nu\) exists over \(\Q\) and the
elements for different fields are compatible. Define a derivation
on regular functions by
\[
        (Df)(g)=\left.\frac{d}{dt}f(g\exp(t\nu))\right|_{t=0}.
\]
It lowers degree by one and preserves each \(A_F\).
Its image direction in \(\Lie U_{F,v}\) is zero, since the
degree-one extension classes there are units at \(v\).
In particular \(D A_{F,v}=0\).

Here \(D\) tests invariance under right translation by one
additive subgroup. The quotient \(U_F\to U_{F,v}\) instead
has a normal kernel. We use only the inclusion
\(A_{F,v}\subseteq\ker D\).
\begin{lemma}\label{lem:val}
We have \(D B=0\) and \(D\ell(p)=1\). The presentation
\(A=B[\ell(p)]\) is a polynomial extension, with \(B=\ker D\).
\end{lemma}
\begin{proof}
For a short path the first-order variation of
\(J_{\exp(t\nu)}(0^+,x)\) is \(v(x) X_0\).
Indeed only length one occurs to first order by homogeneity.
The \(X_0\) coordinate is \(\ell(x)\), and the coordinate for
\(a\ne0\) is \(\ell(1-x/a)\), killed by the valuation. Applying
\(g\) to this first-order variation and using the inertia at
the initial tangent yields
\[
             D J_g(0^+,x)= v(x) J_g(0^+,x) X_0 .
\]
The position of \(X_0\) follows from composing at the initial
point. Thus \(D\) kills every retained coordinate.
The Kummer character \(\ell(p)\) is additive and has derivative
one. In a putative polynomial relation of degree \(j\) with
coefficients in \(B\), application of \(D^j\) gives \(j!\) times
the leading coefficient. This proves freeness. The assertion
on the kernel follows from Proposition~\ref{prop:gen}.
\end{proof}

\begin{lemma}[Normalization of the logarithm]\label{lem:branch-normalization}
For \(L=\log(p)\), let \(u_L\) be the semistable point and
let \(u_0\) be its specialization at \(L=0\). In the path
convention of this paper,
\[
                 u_L=u_0\exp(L\nu),\qquad
                 \ell(a)(u_L)=\log_0(a)+v(a)L.
\]
Here \(\log_0\) is the branch with \(\log_0(p)=0\).
\end{lemma}
\begin{proof}
In slope coordinates monodromy is a tensor derivation of
degree one, by \(N\phi=p\phi N\). The change-of-branch formula
\cite[(1.3.7), (1.3.9) and Lemma~1.3.12]{CU} multiplies the
map from the slope basis to the Hodge lifts on the left by an
exponential of monodromy. Our point is its inverse, so the
exponential occurs on the right. The resulting Lie element of
degree one is determined by its pairings with \(d\ell(a)\).

The length-one path on \(\G_m\) realizes the Kummer extension
up to the orientation of its Tate generator. This can be seen
on the inverse system of power covers of \(\G_m\), where the
fiber of the path from \(1\) to \(a\) is the torsor of compatible
roots of \(a\), with the same inertia generator for every \(a\).
Consequently \cite[Example~1.3.13]{CU} gives a common sign
\(c\) such that \(\ell(a)(u_L)=c(\log_0(a)+v(a)L)\).
The valuation in this expression is normalized by \(v(p)=1\),
since the change of logarithm takes the value \(L\) on \(p\).

The sign can be fixed without assuming any transcendence.
Pull \(dZ/Z\) back along \(Z=1-T\) on a short path ending at
\(x=p^2\). Proposition~\ref{prop:analytic} for the geometric
comparison gives
\[
 \ell(1-p^2)(u_L)=-\sum_{m\ge1}\frac{p^{2m}}m
                 =\log_0(1-p^2).
\]
This value is independent of \(L\) since \(1-p^2\) is a unit.
It is nonzero, since the initial term has strictly smaller
valuation than all the others, including when \(p=2\).
Thus \(c=1\). The exponential formula follows from the
degree-one pairings, and is polynomial in \(L\) on every
finite truncation.
\end{proof}

\begin{proof}[Reduction of Theorem~\ref{thm:main} to Theorem~\ref{thm:short}]
We prove the bounded statement under \(\ST_p(N)\). The general
one then follows by taking the union over \(N\), since
Theorem~\ref{thm:short} is proved in Section~\ref{sec:finish}
independently of this implication.
By Lemmas~\ref{lem:branch-normalization} and~\ref{lem:val},
every retained coordinate is independent of the logarithm.
By Propositions~\ref{prop:analytic} and
\ref{prop:transfer}, evaluation at \(u_0\) is injective on
\(\overline{\Q}\otimes_\Q B_{\le N}\). In fact every element here
is a polynomial of weighted degree at most \(N\)
in finitely many such coordinates and is defined at a finite
stage. If its evaluation vanishes it gives a series relation, and
transfer gives its vanishing as a regular function.

For the assertion at a specified finite stage, define
\[
  E(f)=\sum_{j\ge0}\frac{(-\ell(p))^j}{j!}D^j f.
\]
On \(B[\ell(p)]\) this is evaluation at \(\ell(p)=0\), by
the binomial identity. Since \(D\) preserves each \(A_F\) and
lowers degree by one, for \(f\in A_{F,\le N}\) we have
\[
 f=\sum_{i=0}^N b_i\ell(p)^i,\qquad
 b_i=E(D^if)/i!\in A_F\cap B_{\le N-i}.
\]
The same holds with algebraic coefficients. Evaluation with
universal logarithm gives \(\sum_i b_i(u_0)L^i\), so a zero
forces every \(b_i\) to vanish. At \(L=0\) it forces exactly
\(b_0=0\). The displayed expansion then exhibits divisibility
by \(\ell(p)\) inside the same finite-stage algebra.
Finally \(A_{F,v}\subseteq\ker D=B\), proving the first assertion
as well. Restriction of scalars to rational coefficients gives
the rational formulations.
\end{proof}

\begin{corollary}\label{cor:equivalence}
For the chosen embedding, the following statements are equivalent
at each \(N\ge0\), with algebraic coefficients.
\begin{enumerate}[leftmargin=*,label=(\roman*)]
\item \(\ST_p(N)\) holds.
\item On every \(A_{F,\le N}\) the kernel for \(\log p=0\)
is the intersection with the ideal \((\ell(p))\).
\item For every \(F\) universal logarithmic evaluation is injective
on \(A_{F,\le N}\).
\end{enumerate}
\end{corollary}
\begin{proof}
Theorem~\ref{thm:main} proves both implications from (i).
A relation as in Theorem~\ref{thm:short} defines a function
\(f\) of degree at most \(N\) over \(K\). It is killed by \(D\).
By Proposition~\ref{prop:analytic} its evaluation is zero for
every logarithm, proving (iii) implies (i). Under (ii),
\(f\in(\ell(p))\), and \(B\cap(\ell(p))=0\) by the polynomial
decomposition, also after extending coefficients. This proves
(ii) implies (i).
\end{proof}

\begin{example}[The unramified algebra and the valuation direction]
\label{ex:strict}
One can already see the distinction in degree two over \(\Q\).
Choose a rational prime \(q\ne p\) and let \(\mu\) be the
degree-one Lie element defined by the \(q\)-valuation. In the
quotient for \(\Z[1/pq]\), the images of \(\nu,\mu\) form a basis
in degree one, dual to \(\ell(p),\ell(q)\). Their bracket is
nonzero by the freeness statement
\cite[Proposition~2.3 and \S2.5]{DG}. No choice of generators in
higher degrees is involved.

Choose a degree-two function \(f\) on this quotient with
\(df_1([\nu,\mu])\ne0\), where \(df_1\) denotes the differential
at the identity. Such a function exists by cotangent duality.
View \(f\) in \(A_{\Q}\) and form
\[
 f_0=f-\ell(p)Df+\tfrac12\ell(p)^2D^2 f .
\]
Then \(Df_0=0\), since \(D\ell(p)=1\) and \(D^3 f=0\).
The correction is decomposable, so \(d(f_0)_1=df_1\).
The image of \(\nu\) in \(\Lie U_{\Q,p}\) is zero, and hence
the bracket also maps to zero. The differential of a function
from \(A_{\Q,p}\) would kill it. Thus \(f_0\in B\cap A_{\Q}\)
lies outside \(A_{\Q,p}\).
\end{example}

In particular Corollary~\ref{cor:equivalence} does not identify
the one-line statement with the unramified conjecture by an
equality of source algebras.

\section{From extension periods to higher localization}\label{sec:schneider}

For a single extension of Tate objects the numerical period is,
up to sign, the Bloch--Kato logarithm of the local class. Passing
to a family of extensions raises a question about scalars.
Independence over \(\overline{\Q}\) at one place does not by itself
give independence over \(\Q_p\) there. We use all the translates
of a single period functional to test simultaneous localization.
The proof will specify a finite-dimensional space of products on
which period injectivity suffices.

\subsection{Statement and scope}

Let \(F\) be a number field, \(p\) a prime, and \(r\ge 2\).
In this section \(S\) contains all the places of \(F\) above \(p\)
and all the archimedean places, and is finite.
Let \(G_{F,S}\) denote the Galois group of the maximal extension
unramified outside \(S\). We use continuous cohomology.
Write \(r_1(K)\) and \(r_2(K)\) for the numbers of real places
and complex places of a number field \(K\).

Choose a totally imaginary finite Galois extension \(L/\Q\)
containing \(F\), a place \(v\mid p\) of \(L\), and an embedding
\(L_v\hookrightarrow\C_p\). Put
\[
 W=\Ext^1_{\MT(\cO_L)}(\Q(0),\Q(r))
   =\Ext^1_{\MT(L)}(\Q(0),\Q(r))
   =K_{2r-1}(L)\otimes_{\Z}\Q .
\]
The equalities follow from \cite[\S1.6 and Proposition~1.9(i)]{DG}.
In particular every such extension is unramified at every finite
place in the mixed Tate sense. Write \(\lambda(w)\in L_v\) for its
numerical period, i.e.\ the off-diagonal entry of \(u_v\) on the
extension, with subobject and quotient identified with the indicated
Tate objects. Fix \(\overline{\Q}\hookrightarrow\C_p\) compatibly.
For \(k=\Q\) or \(\overline{\Q}\) and \(a\ge 0\) define
\begin{equation}\label{eq:sch-products}
 P_{a,k}\colon\Sym^a_k(W\otimes_\Q k)\longrightarrow\C_p,\qquad
 w_1\cdots w_a\longmapsto\prod_{j=1}^{a}\lambda(w_j),
\end{equation}
using \(k\)-linear extension. For \(a=0\) this is the inclusion of \(k\).

\begin{theorem}[A sufficient period condition for higher localization]
\label{thm:schneider}
Choose an intermediate field \(F\subseteq E\subseteq L\).
For \(p=2\) require \(E\) to be totally imaginary.
Set
\[
 d=r_2(E)+
 \begin{cases}
 r_1(E)&\text{if \(r\) is odd},\\
 0&\text{if \(r\) is even}.
 \end{cases}
\]
If \(P_{d,\Q}\) is injective, then both simultaneous localization maps
\begin{equation}\label{eq:sch-loc}
 H^1(G_{F,S},R(r))\longrightarrow
 \prod_{w\mid p} H^1(F_w,R(r)),\qquad R=\Q_p,\ \Z_p ,
\end{equation}
are injective. Moreover,
\begin{equation}\label{eq:sch-van}
 H^2(G_{F,S},(\Q_p/\Z_p)(1-r))\simeq
 \begin{cases}
  (\Z/2\Z)^{r_1(F)} &\text{if \(p=2\) and \(r\) is even},\\
  0 &\text{otherwise}.
 \end{cases}
\end{equation}
\end{theorem}

One can always take \(E=L\). Taking \(E=F\) when allowed
reduces the degree required if \(F\) has fewer relevant
archimedean places. For odd \(p\), \eqref{eq:sch-van} is the
vanishing in Schneider's conjecture for \(r\ge2\)
\cite[p.~192]{Sch79}. For its relation to localization see
\cite[\S3.2, especially Proposition~3.8]{Nic}
and \cite[\S18]{LRRV}. The twist \(r=1\), related to Leopoldt's
conjecture, is outside the statement.

\begin{lemma}\label{lem:sch-primitive}
The map \(P_{a,k}\) is the restriction of numerical period evaluation
to a copy of \(\Sym^a_k(W\otimes_\Q k)\) in
\(A(\cO_L)_{ar}\otimes_\Q k\), where the subscript denotes Tate degree.
\end{lemma}

\begin{proof}
Write \(U\) for the unipotent radical of the graded Tannaka group
of \(\MT(\cO_L)\). On the graded fiber of the extension \(w\), an
element of \(U\) has matrix
\(\left(\begin{smallmatrix}1&0\\a_w&1\end{smallmatrix}\right)\)
in quotient-first order. Thus \(a_w\) is an additive character of
degree \(r\). Baer addition adds the entries, and scalar pushout
scales them. If \(a_w=0\), the action factors through the grading
torus, so the extension splits. Hence \(w\mapsto a_w\) is injective.

For a basis of \(W\) the joint map from \(U\) to the corresponding
vector group has Zariski-dense image. Indeed, it factors through the
algebraic group acting on the direct sum of the extensions, and the
closure of its image is a vector subspace in characteristic zero.
A proper subspace would give a linear relation among the characters.
Pullback therefore embeds the polynomial ring \(\Sym_\Q W\)
in \(A(\cO_L)\). The embedding survives extension of scalars.
Evaluation on its homogeneous part of polynomial degree \(a\)
gives \eqref{eq:sch-products}.
\end{proof}

In particular, the numerical conjecture of
\cite[Conjecture~2.2.11]{DC} applied to \(\Spec\cO_L\)
at \(v\) suffices for Theorem~\ref{thm:schneider}.
Dan-Cohen also formulates a linear Hasse condition
\cite[\S2.2.12 and Condition~2.2.13]{DC}. We spell out the
passage between these types of statements because the coefficient
fields and the sets of places differ.

\subsection{One determinant over the rationals}

Put \(G=\Gal(L/\Q)\) and \(H=\Gal(L/E)\). For a field \(B\)
of characteristic zero write \(W_B=W\otimes_\Q B\). For a
\(B\)-linear functional \(t\) on \(W_B\) consider
\[
 T_t\colon W_B\longrightarrow \mathrm{Fun}(G,B),\qquad
 T_t(x)(g)=t(gx),
\]
where \(G\) acts on functions by \((a\cdot f)(g)=f(ga)\), so \(T_t\)
is equivariant.

\begin{lemma}\label{lem:sch-rank}
We have \(\dim_\Q W^H=d\). For any basis \(x_1,\ldots,x_d\)
of \(W^H\) there exist \(g_1,\ldots,g_d\in G\) such that
\[
 D=\det(g_i x_j)_{1\le i,j\le d}\in\Sym_\Q^d W
\]
is nonzero. Consequently \(P_{d,\Q}(D)\ne0\) suffices for
\(T_\lambda\) to be injective on \((W_{\C_p})^H\).
\end{lemma}

\begin{proof}
Fix an embedding \(\iota:L\hookrightarrow\C\), and let \(c\in G\)
satisfy \(\iota c=\overline{\iota}\). Put \(\epsilon=(-1)^{r-1}\).
Borel's regulator theorem \cite{Bor}, in the equivariant form of
\cite[\S3.3, (3.5)]{Nickel}, identifies
\[
 W_\R \simeq
 \{ f:G\to\R\mid f(cg)=\epsilon f(g)\}.
\]
Here \(g\) indexes the embedding \(\iota g\), and one uses a basis
of the real Tate line of degree \(r-1\). The sign comes from complex
conjugation on that line. Left multiplication by \(c\) commutes
with the indicated action by right translations even when \(c\)
is not central.

The \(H\)-invariant functions descend to \(G/H\), the set of
embeddings of \(E\). Each complex pair gives one free coordinate,
and a real embedding contributes one exactly for \(\epsilon=1\).
This proves the dimension formula. Compose the regulator with
evaluation at the identity to get \(t_\infty\in W_\R^\vee\).
Then \(T_{t_\infty}\) is the regulator in these coordinates.
Its restriction to \(W_\R^H\) has rank \(d\). Choose rows
giving a nonzero minor. Evaluation at \(t_\infty\) sends the
corresponding element \(D\) of the symmetric algebra to this
minor, so \(D\ne0\) over \(\Q\). Finally \(P_{d,\Q}(D)\) is
the identical minor evaluated at \(\lambda\). For \(d=0\)
the empty determinant is \(1\).
\end{proof}

This is the higher-weight counterpart of using the archimedean
regulator to witness the structural rank of a matrix of logarithms
in the Leopoldt problem. See \cite[Proposition~4.6]{Das} for the
weight-one argument. No comparison of the real and \(p\)-adic
values of the regulator is assumed.

\subsection{From the conjugate matrix to cohomology}

\begin{proof}[Proof of Theorem~\ref{thm:schneider}]
For a number field \(K\) write \(H^1(K,-)\) for cohomology of its
absolute Galois group. The \(p\)-adic realization gives a
\(G\)-equivariant map
\[
 b_L:W_{\Q_p}\longrightarrow H^1(L,\Q_p(r)).
\]
For \(g\in G\) the action on cohomology is via a lift acting on
both the group and the Tate coefficient. Inner changes of lift act
trivially on cohomology. Functoriality is with respect to transport of
the extension by the field automorphism. By
\cite[Theorem~2.3.3]{CU}, on \(W\) the functional \(\lambda\) agrees
up to the sign from inversion of the period point with the composite
of \(b_L\), localization at \(v\), and the inverse Bloch--Kato
exponential on crystalline classes. For the sign in terms of
the difference of the Hodge and crystalline lifts and the
comparison with the syntomic regulator, see also
\cite[Propositions~7.4.5 and~7.4.8]{CD}.
This identity extends
\(\Q_p\)-linearly. In particular, for \(x\in W_{\Q_p}\),
\[
 \bigl(\operatorname{loc}_w b_L(x)=0 \text{ for all }w\mid p\bigr)
 \ \Longrightarrow\
 \lambda(gx)=0 \text{ for all }g\in G .
\]
Indeed, transport the vanishing at \(g^{-1}v\) to \(v\).
Lemma~\ref{lem:sch-rank} implies that \(x=0\) if \(x\) is
\(H\)-invariant. This use of all places over \(p\) is essential
to the argument.

We check that the realized classes account for the entire group
over \(E\). For every number field \(K\), classes in
\(H^1(K,\Q_p(r))\) are unramified at every finite \(u\nmid p\).
Inertia acts trivially on the coefficients, so restriction is a
homomorphism on inertia. Its wild part is zero, and it factors
through the pro-\(p\) part \(\Z_p(1)\) of tame inertia.
Frobenius invariance puts this homomorphism in the invariant
part of \(\Q_p(r-1)\), which vanishes since
\((\#\kappa(u))^{r-1}\ne1\). Thus inflation identifies
\(H^1(G_{K,S'},\Q_p(r))\) with \(H^1(K,\Q_p(r))\) for any
finite \(S'\) containing the infinite and \(p\)-adic places.

Restriction identifies \(H^1(E,\Q_p(r))\) with
\(H^1(L,\Q_p(r))^H\) by inflation--restriction and averaging
over the finite group \(H\). By \cite[(18.1) and Theorem~18.2]{LRRV}
the former space has dimension \(d\). The hypothesis there at
\(p=2\) holds for \(E\). In passing from integral rank to rational
dimension one may clear denominators on continuous cocycles since
their images are compact. We have proved that \(b_L\) on the
\(d\)-dimensional space \((W_{\Q_p})^H\) is injective even after
simultaneous localization. Hence it is onto the invariant global
space, and any class over \(E\) trivial at every place above \(p\)
is zero. Restriction from \(F\) to \(E\) preserves local triviality
and is injective over \(\Q_p\) by corestriction. This proves
\eqref{eq:sch-loc} over \(\Q_p\).

Put \(T=\Z_p(r)\). An integral class in the kernel maps to zero
over \(\Q_p\) and so comes by the connecting homomorphism from
\(H^0(G_{F,S},(\Q_p/\Z_p)(r))\). These invariants inject into the
invariants at any \(w\mid p\). The local connecting homomorphism
is injective since \(H^0(F_w,\Q_p(r))=0\). This proves
\eqref{eq:sch-loc} over \(\Z_p\).

Finally let \(V=(\Q_p/\Z_p)(1-r)\) and put
\[
 K_S(T)=\ker\!\left(H^1(G_{F,S},T)\longrightarrow
       \prod_{w\in S} H^1(F_w,T)\right).
\]
With \(\vee\) denoting Pontryagin duality, Poitou--Tate gives
\[
 0\longrightarrow K_S(T)^\vee
 \longrightarrow H^2(G_{F,S},V)
 \longrightarrow \prod_{w\in S} H^2(F_w,V)
 \longrightarrow H^0(G_{F,S},T)^\vee\longrightarrow0 .
\]
Use Tate cohomology at infinity. More explicitly, one applies
\cite[Chapter~I, Theorem~4.10]{Mil} to \(V[p^n]\), whose Cartier
dual is \(T/p^nT\), and takes the direct limit. Cohomology of the
discrete union commutes with this limit. On the dual side the
inverse systems of finite groups satisfy the Mittag--Leffler
condition, so the degree-one inverse limits compute continuous
cohomology with coefficients \(T\). The group \(K_S(T)\) is zero by
integral localization, and the global invariants on the right vanish.
For finite \(w\), local duality gives
\(H^2(F_w,V)^\vee=H^0(F_w,T)=0\). At a real place with complex
conjugation \(\tau\), the group is \(V^\tau/(1+\tau)V\).
Trivial action gives zero by divisibility, and the sign action
gives \(V[2]\). The latter action occurs precisely for even \(r\).
This gives \eqref{eq:sch-van}, in agreement with the real-place
term of \cite[Proposition~2.26]{deJN}.
\end{proof}

\subsection{Reducing the degree by character decomposition}

The conjugate regulator pairing and passage to Artin components
already occur in Besser, Buckingham, de Jeu and Roblot
\cite[\S3, (3.4), Definition~3.6 and Proposition~3.8]{BBdJR}.
They form determinants in the square case and describe the
parity criterion for that case. Here we retain rectangular
blocks as well, using maximal minors and computing the dimensions
of the kernels on descent to \(F\). For the application of character
components to the ranks of unit regulators, compare \cite[equation~(8)]{Mak}
and \cite[\S4.2.2]{Das}.

Let \(\rho\) run over the irreducible representations of \(G\)
over \(k=\overline{\Q}\), with representation spaces \(V_\rho\).
For the \(c\) and \(\epsilon\) of Lemma~\ref{lem:sch-rank} define
\[
 m_\rho=\dim_k V_\rho^{c=\epsilon},\qquad
 m=\max\bigl(\{m_\rho: V_\rho^H\ne0\}\cup\{0\}\bigr).
\]
The dimension of the eigenspace is unchanged if \(c\) is replaced
by a conjugate.

\begin{proposition}\label{prop:sch-components}
We have \(m\le d\). In Theorem~\ref{thm:schneider} one may
replace injectivity of \(P_{d,\Q}\) by injectivity of
\(P_{m,\overline{\Q}}\).
\end{proposition}

\begin{proof}
The real description in Lemma~\ref{lem:sch-rank} gives the
character of the representation induced from the character
\(c\mapsto\epsilon\) of \(\langle c\rangle\). After extending
scalars to a splitting field, Frobenius reciprocity gives
\[
 W_k=\bigoplus_\rho V_\rho\otimes_k M_\rho,\qquad
 M_\rho=\Hom_G(V_\rho,W_k),\qquad
 \dim_k M_\rho=m_\rho .
\]
Consequently \(d=\sum_\rho m_\rho\dim_k V_\rho^H\), proving
\(m\le d\). If \(d=0\) there is nothing to check.

For a variable functional \(t\in W_k^\vee\), define
\[
 B_\rho(t):M_\rho\longrightarrow V_\rho^\vee,\qquad
 B_\rho(t)(z)(y)=t\bigl(z(y)\bigr).
\]
Every matrix of this size occurs. Indeed a functional on
\(V_\rho\otimes M_\rho\) is an arbitrary bilinear form,
and extends by zero on the other summands. Since
\(m_\rho\le \dim_k V_\rho\), some maximal minor is a nonzero
homogeneous polynomial of degree \(m_\rho\) on \(W_k^\vee\).
For \(V_\rho^H\ne0\) and \(m_\rho>0\), multiply such a minor by
a power of a nonzero linear form to reach degree \(m\).
The product is still nonzero. Injectivity of
\(P_{m,\overline{\Q}}\) shows that the minor itself is nonzero
at \(\lambda\). Thus \(B_\rho(\lambda)\) is injective after
extension to \(\C_p\) for every such \(\rho\).

To see why this suffices, \(\ker T_\lambda\) is the largest
\(G\)-submodule contained in \(\ker\lambda\). On the
\(\rho\)-summand its multiplicity space is precisely
\(\ker B_\rho(\lambda)\), since a \(G\)-map \(z\) has image
in \(\ker\lambda\) exactly when \(\lambda\circ z=0\).
In particular,
\begin{equation}\label{eq:sch-mult}
 \dim_{\C_p}(\ker T_\lambda)^H
 =\sum_\rho \dim_k V_\rho^H\,
             (m_\rho-\rk_{\C_p}B_\rho(\lambda)).
\end{equation}
The preceding minor test makes the right side zero. The
cohomological argument above applies without change.
\end{proof}

\begin{remark}
For abelian \(G\), \(m\le1\). Thus in this case linear independence of the extension periods over
\(\overline{\Q}\) suffices. This uses the translates of the
functional even though no product of two periods is required.
\end{remark}

\subsection{An exact formula for the localization defect}

For necessity as well as sufficiency one must know, independently
of any period conjecture, that the global realization detects
extensions. We isolate this input before making the comparison.

\begin{lemma}\label{lem:sch-etale}
For \(L\) totally imaginary as above, \(b_L\) is an isomorphism
for every prime \(p\).
\end{lemma}

\begin{proof}
There is a classical description of this isomorphism. In the
notation of Goncharov \cite[(94)--(95) and Theorem~3.12]{GonMP},
take the finite places in \(S_L\) to be exactly the places above
\(p\). The higher regulator comparison of Soul\'e
\cite{Sou79,Sou81} enters in degree one and Tate index \(r\).
The motivic source is unchanged on inverting \(p\) for \(r>1\).
On the representation side, every extension of \(\Q_p(0)\) by
\(\Q_p(r)\) unramified outside these places is a mixed Tate
representation. The corresponding extension group is therefore
\(H^1(G_{L,S_L},\Q_p(r))\), with infinite places understood.
This is the full global group by the inertia calculation above.
For odd \(p\) compare also \cite[Theorem~2.2]{Nic}. To specify
the realization map and cover the auxiliary prime \(2\) in the
same notation, we include the finite-coefficient argument.

We follow
\cite[Lemma~3.1, the proof of Lemma~4.1, and Appendix~A.4]{OZ}.
This also supplies the higher Tate indices for the density
argument in Lemma~\ref{lem:orbit}. It uses no claim of
transcendence. The compatibility in the cited appendix allows
a general coefficient prime.

Put \(B_q^j=H^j_{\mathrm{mot}}(L,\Z(q))\), so that
\(B_r^1\otimes\Q=W\). The finite-coefficient comparison used
here is Beilinson--Lichtenbaum in degrees \(j\le q\) over a
characteristic-zero field
\cite[Theorems~6.16--6.17]{Voev}. For prime-power coefficients
one can compare the integral motivic and \'etale motivic cohomology
groups in degrees \(j,j+1\le q+1\)
\cite[\S7.1.7]{CDe}, then apply the two coefficient sequences
and \'etale rigidity.
In particular the coefficient sequence
and comparison give
\[
 B_r^1/p^a B_r^1\ \lhook\joinrel\longrightarrow\
 H^1_{\mathrm{mot}}(L,\Z/p^a(r))
 \xrightarrow{\ \sim\ } H^1(L,\Z/p^a(r)).
\]
We recall why \(B_r^1\) is finitely generated. In the
Bloch--Lichtenbaum spectral sequence
\cite[Theorem~13.6]{FS}
\(E_2^{i,j}=B_{-j}^{i-j}\Rightarrow K_{-i-j}(L)\)
it occurs at \((1-r,-r)\). For each \(s\ge2\) the incoming
source and outgoing target for the differential \(d_s\) have
motivic degrees \(2-2s\) and \(2s\), respectively.
In those degrees \(b\), \(B_q^b\) vanishes rationally by the
Adams grading of the \(K\)-groups of a number field
\cite[\S\S1.1, 1.6]{DG}. To exclude torsion, the cases \(q<0\)
or \(b>q\) vanish already by the cycle description for a field.
Otherwise the \(\ell\)-torsion is a quotient of
\(H^{b-1}_{\mathrm{mot}}(L,\Z/\ell(q))\). By finite-coefficient
comparison this is Galois cohomology in negative degree or
in degree at least three. It vanishes since \(L\) is totally
imaginary and has \(\ell\)-cohomological dimension two for
every prime \(\ell\). Thus \(B_r^1\) survives to the limit
and is a subquotient of \(K_{2r-1}(L)\). The latter is finitely
generated by localization, Quillen's finite generation theorem
for \(\cO_L\) and the vanishing of \(K_{2r-2}\) of finite fields,
since \(r\ge2\) \cite{Qfinite,Qloc,Qintegers}.

Take \(c_i\in B_r^1\) giving a rational basis. The compatibility
of \'etale realization with reduction
\cite[Lemma~3.1 and Appendix~A.4]{OZ} provides integral cocycles
\(z_i\) realizing the \(c_i\), with the indicated reductions
at every level. A rational \(p\)-adic dependence of their classes
says that \(\sum_i b_i z_i\) is a coboundary. Scaling by a common
power of \(p\) makes both the coefficients and the cobounding vector
integral. Reducing modulo \(p^a\) now yields
\(\sum_i (b_i\bmod p^a)c_i=0\) in \(B_r^1/p^a B_r^1\)
for every \(a\). Finite generation identifies the inverse limit
with \(B_r^1\otimes\Z_p\), so all \(b_i=0\) after inverting \(p\).
This proves injectivity. The source and target both have dimension
\([L:\Q]/2\) by Borel's theorem and
\cite[(18.1) and Theorem~18.2]{LRRV}.
\end{proof}

\begin{corollary}[Localization defect]\label{cor:sch-exact}
Set \(J=\Gal(L/F)\), and let \(\delta_{F,p,r}\) be the
\(\Q_p\)-dimension of the kernel in \eqref{eq:sch-loc} for
\(R=\Q_p\). For every prime \(p\), including \(2\), one has
\begin{equation}\label{eq:sch-defect}
 \delta_{F,p,r}=
 \dim_{\C_p}(\ker T_\lambda)^J
 =\sum_{\rho} \dim_{\overline{\Q}} V_\rho^J\,
      (m_\rho-\rk_{\C_p} B_\rho(\lambda)).
\end{equation}
In particular the vanishing of this defect is equivalent to full
column rank of \(B_\rho(\lambda)\) for every \(\rho\) with
\(V_\rho^J\ne0\).
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:sch-etale} it suffices first to compute the
localization kernel over \(L\) on \(W_{\Q_p}\). Every localization
of a realized class is crystalline. At each place \(w\mid p\)
the inverse exponential, with the sign appropriate to \(u_w\),
identifies this local test with the extension period
\(\lambda_w:W_{\Q_p}\to L_w\). Thus the simultaneous kernel is
the kernel of the \(\Q_p\)-linear map to \(\prod_{w\mid p}L_w\)
with these components. On extending scalars to \(\C_p\) use
\[
 \left(\prod_{w\mid p}L_w\right)\otimes_{\Q_p}\C_p
 \simeq L\otimes_\Q\C_p
 \simeq \prod_{g\in G}\C_p .
\]
The \(g\)-coordinate on the right takes the \(g^{-1}v\)-component,
applies the field isomorphism \(g:L_{g^{-1}v}\to L_v\), and
then uses our fixed embedding \(L_v\hookrightarrow\C_p\).
By functoriality of the two splittings on a crystalline extension,
as in \cite[Theorem~5.19]{LL}, we have
\[
       g\bigl(\lambda_{g^{-1}v}(x)\bigr)=\lambda_v(gx)
                   \qquad(x\in W).
\]
Here \(g\) on the left acts between completions. No action of
\(G\) on the whole coefficient field \(\C_p\) is being chosen.
Consequently the scalar extension of the simultaneous period
map is exactly \(T_\lambda\). Keeping just one coordinate would
lose this identification.

Restriction identifies the rational global classes over \(F\) with
the \(J\)-invariant classes over \(L\). Local restriction is
injective over \(\Q_p\) by corestriction, so the same identification
holds for the kernels. Taking \(J\)-invariants commutes with
scalar extension by averaging. Equation~\eqref{eq:sch-mult} with
\(J\) in place of \(H\) proves the formula.
\end{proof}

\begin{corollary}[The global group without an injectivity assumption]
\label{cor:sch-group}
Let \(\delta=\delta_{F,p,r}\) be given by \eqref{eq:sch-defect}.
As a discrete abelian group one has a noncanonical decomposition
\[
 H^2(G_{F,S},(\Q_p/\Z_p)(1-r))\simeq
 (\Q_p/\Z_p)^\delta\oplus
 \begin{cases}
  (\Z/2\Z)^{r_1(F)}& p=2,\quad r\ {\rm even},\\
  0&\text{otherwise}.
 \end{cases}
\]
The first summand is the kernel of localization over \(S\).
For the divisible group at odd \(p\) see
\cite[\S4, Lemma~2]{Sch79} and \cite[Theorem~18.3]{LRRV}.
The point of the formula here is to compute its multiplicity
from the rectangular matrices in \eqref{eq:sch-defect}.
\end{corollary}
\begin{proof}
Return to the Poitou--Tate sequence in the proof of
Theorem~\ref{thm:schneider}, this time retaining \(K_S(T)\).
The module \(H^1(G_{F,S},T)\) is compact and finitely generated
over \(\Z_p\). Indeed it is the inverse limit of the finite
degree-one groups for \(T/p^nT\), and its quotient modulo \(p\)
embeds in the finite group for \(T/pT\). Lifts of generators
modulo \(p\) generate by compactness, since their span is closed
and the resulting quotient is a pro-\(p\) group on which
multiplication by \(p\) is surjective. The local connecting-map
argument used there proves that \(K_S(T)\) is torsion-free even
without the numerical hypothesis.

Tensoring with \(\Q_p\) commutes with this finite kernel
calculation. For a finite \(w\nmid p\) inertia contributes
nothing by the tame calculation above. The unramified quotient
contributes nothing either, since Frobenius minus one acts
invertibly on \(\Q_p(r)\). Degree-one cohomology at infinity
with rational coefficients vanishes by averaging. Thus
\(K_S(T)\) is free of rank \(\delta\). Its Pontryagin dual
is a direct sum of \(\delta\) copies of \(\Q_p/\Z_p\).
The local terms in degree two were computed in the same proof.
The resulting short exact sequence splits as a sequence of
abelian groups because its kernel is divisible.
\end{proof}

This also permits \(E=F\) in both period tests when \(p=2\) and
\(F\) has real places, using Lemma~\ref{lem:sch-etale} over \(L\).
The real-place term in \eqref{eq:sch-van} is unchanged. The exact
test concerns the ranks of the indicated matrices. Injectivity of
\(P_{a,k}\) on a whole symmetric power is only a sufficient condition
at the specified degrees.

\begin{remark}
For odd \(p\) and motives over \(\Z\), Asai
\cite[Corollary~2.4.15 and Theorem~3.4.3]{Asai}
relates the odd twists over \(\Q\) to a period conjecture
for a realization with values in Fontaine's
\(B_{\mathrm{dR}}\). Here the input concerns numerical
evaluation in a finite extension of \(\Q_p\), taken at one
place of a Galois overfield. The argument makes no claim of
equivalence with the full numerical period conjecture.
\end{remark}

\subsection{A finite set of tests for a given field and twist}

\begin{corollary}\label{cor:finite}
Fix \(F,p,r,L,v\) as in Section~\ref{sec:schneider}, and put
\[
 m_F=\max\bigl(\{m_\rho: V_\rho^{\Gal(L/F)}\ne0\}\cup\{0\}\bigr).
\]
If \(\ST_p(rm_F)\) holds, then \eqref{eq:sch-loc} is injective
for both coefficient rings and \eqref{eq:sch-van} holds.
In fact, for \(m_F>0\), it suffices to have the transfer implication
for a finite list of individual rows on one normalized line,
of lengths at most \(rm_F\).
\end{corollary}
\begin{proof}
For each \(\rho\) with \(V_\rho^{\Gal(L/F)}\ne0\) and \(m_\rho>0\)
choose a maximal minor of \(B_\rho(t)\) nonzero as a polynomial.
The existence was proved in Proposition~\ref{prop:sch-components}.
By Lemma~\ref{lem:sch-primitive} this polynomial defines a nonzero
element of \(A(\cO_L)_{rm_\rho}\otimes_\Q\overline{\Q}\).
It belongs to \(B\otimes_\Q\overline{\Q}\) by Lemma~\ref{lem:val}.
Since the generators of \(B\) are homogeneous, we can express it
using monomials of weighted degree exactly \(rm_\rho\) in short
coordinates. Only finitely many paths occur, even after taking
the union of the lists for all relevant \(\rho\).

Apply the normalization in Proposition~\ref{prop:transfer} once
to the entire list. Enlarge the field to include all coefficients.
On the common line the shuffle identity replaces each monomial by
a sum of single words. Each shuffled word still ends on the right
in a nonzero letter, and its length is \(rm_\rho\).
The resulting row is nonzero on the motivic orbit, since the
maps on coordinate rings under extension of the field are
injective. By Proposition~\ref{prop:analytic}, its series value is
the chosen minor at \(\lambda\). Transfer for this one row
precludes its vanishing. Thus all the required matrices have full
column rank. If \(m_F=0\), there are no rows to test.
Corollary~\ref{cor:sch-exact} gives rational injectivity in either
case. The torsion and duality arguments in the proof of
Theorem~\ref{thm:schneider} now apply over \(F\).
\end{proof}

\begin{remark}[An exact test by series values]\label{rem:series-test}
To eliminate the choice of a minor, take \emph{all} maximal
minors of each relevant \(B_\rho(t)\), omitting identically zero
ones. Carry out the same simultaneous normalization for their
union. For each \(\rho\) let \(\mathcal R_\rho\) be the finite
list of resulting rows, and \(\xi\) the vector of retained series
values through length \(rm_F\). Then
\[
 \delta_{F,p,r}=0
 \quad\Longleftrightarrow\quad
 \text{for each such \(\rho\) there is \(e\in\mathcal R_\rho\)
 with \(e\xi\ne0\)} .
\]
This equivalence uses only the identities between evaluations
and the rank formula. In particular it uses no transfer of a
numerical zero to a motivic zero. If one chooses just one
nonzero polynomial for each representation, the resulting test
is sufficient. Failure of a particular chosen minor need not
signify failure of full column rank. The construction is an
existence statement about finite expressions and gives no
uniform bound on the heights or number of their punctures.
\end{remark}

\begin{corollary}[A bound from periods of a single degree]
\label{cor:partial-rank}
If \(P_{a,\overline{\Q}}\) is injective for some \(a\ge1\), then
\[
   \delta_{F,p,r}\le
   \sum_\rho \dim_{\overline{\Q}}V_\rho^{\Gal(L/F)}
                              \max\{m_\rho-a,0\}.
\]
In particular the same bound holds under \(\ST_p(ar)\).
\end{corollary}
\begin{proof}
For each positive \(m_\rho\), set \(b=\min\{a,m_\rho\}\).
The map from a variable functional to \(B_\rho(t)\) is
surjective. Thus some \(b\)-rowed minor is a nonzero polynomial
of degree \(b\). Multiply it by the \((a-b)\)-th power of a
nonzero linear form. The product remains nonzero in the
symmetric algebra, and by hypothesis its value at \(\lambda\)
is nonzero. In particular the matrix has rank at least \(b\).
Substitute this lower bound in \eqref{eq:sch-defect}. For the
last assertion use Lemma~\ref{lem:sch-primitive} and the bounded
version of Theorem~\ref{thm:main} over \(L\).
\end{proof}

\begin{example}[A rectangular block]
Suppose \(L/\Q\) is totally imaginary with Galois group \(S_3\)
and let \(F\) be a cubic subfield. Complex conjugation is a
transposition and \(\Gal(L/F)\) is a subgroup of order two.
The representations with nonzero fixed space are the trivial
and the standard representation, each with a one-dimensional
fixed space. The standard representation has one eigenvector of
each sign under complex conjugation. It contributes a two-by-one
matrix for either parity of \(r\). Its contribution to the defect
is one exactly when both entries vanish. The trivial representation
adds a scalar test for odd \(r\) only. Thus \(m_F=1\), even though
for odd \(r\) the determinant of Lemma~\ref{lem:sch-rank} with
\(E=F\) has size two when \(p\ne2\).
\end{example}

\begin{example}
For \(F=\Q\) only the trivial representation contributes.
Its multiplicity is zero for even \(r\), and one for odd \(r\).
In the latter case the test is nonvanishing on the invariant
extension line. This illustrates how much less information the
localization question can require than the full assertion
about polynomial relations.
\end{example}

\clearpage
\part{Transfer of relations on one line}
\section{Strategy and comparison inputs}\label{disc:overview}
The proof of Theorem~\ref{thm:short} occupies
Sections~\ref{sec:setup}--\ref{sec:sampling}. We separate the linear algebra
of the test from its arithmetic realization. The following four points
describe how the two are connected.
\begin{enumerate}[leftmargin=*,label=(\roman*),font=\normalfont]
\item Section~\ref{sec:setup} replaces the polynomial by a single row
\(e^*\) on a path quotient \(V\). We must show it annihilates the span \(U\)
of a motivic orbit. An auxiliary \(L\)-adic realization supplies
\(d=\dim U\) independent translates of one local path.
\item Sections~\ref{alg:flags}--\ref{alg:equations} construct equations
whose solutions have a prescribed family of moments in \(V\).
The key point is Lemma~\ref{alg:scalar}. Independent changes of
both endpoints force the surviving operators on a short truncation
to be scalar. The common center then sees a nonzero row on \(U\),
whereas a modified row on the arc kills the local path.
\item The two rows differ as analytic germs. Section~\ref{alg:guard}
compares them after specialization, using divisibility of the
difference. Section~\ref{alg:length} deduces the incompatible
bounds \eqref{alg:upper}, \eqref{alg:lower} and \eqref{alg:sum}
from the comparison rules in Section~\ref{sec:rules}.
\item Sections~\ref{sec:implementation}--\ref{sec:sampling}
address the scalar coding, the transport for path coefficients,
the agreement of the two markings and the simultaneous choice of tests.
This last part is needed even when \(K=\Q\). An estimate at a
separately chosen embedding for each test would not give
\eqref{alg:sum}.
\end{enumerate}

\paragraph{Inputs and scope.}
The transfer result depends on the comparison statements in
\cite{AC,MP,PS}. We take them as inputs in their December 2026
versions. The cohomological description and the density argument
also use \cite{OZ}. We give the references for these inputs at
the steps where they enter.
We adapt the common point and arc comparison, conjugate
interpolation and short digit intervals in the depth-one
argument of Morley Davidson~\cite[\S4 and
\S\S9--19]{Dav}, also conditional on comparison results.
Here the coefficients form a full truncated path module. We must account
for the motion of its two endpoints and for their changes of marking.
The scalar realization theorem in \cite{PS} does not assert these steps.
Within the transfer proof, the letter \(v\) in the analytic charts
denotes a moving endpoint. We write \(\mathfrak q\) for the selected place. The letter
\(L\) denotes the auxiliary prime, distinct from \(p\).

\subsection{Notation for the transfer argument}

There are three different truncations. The first fixes the proposed
relation. The second makes the finite-dimensional operator argument
possible. The last approximates a transport and must tend to infinity
in an inner limit. The symbols \(A,B,D\) from Part~I are no longer
in use.

\begin{center}\small
\begin{tabular}{@{}p{.25\linewidth}p{.70\linewidth}@{}}
\toprule
Symbol & Meaning in Parts II and III\\
\midrule
\(p,\mathfrak q,L\) & Residue characteristic, chosen place of \(K\), auxiliary prime.\\
\(T_*,T,v\) & Algebraic endpoint, variable terminal point, variable initial point.\\
\(W,B,V\) & Original length bound, full truncation, quotient \(B/BX_0\) by rightmost initial inertia.\\
\(U,n,d\) & Orbit span in \(V\), dimension of \(V\), dimension of \(U\).\\
\(R,Q,A\) & Moment order, number of moments per vector, sum of the successive moment counts.\\
\(D,E,M\) & Enlarged length bound, full word space through \(D\), common scalar input index \(R+D+1\).\\
\(Z_U,Z_0\) & Full solutions with moments in the orbit span and with moments zero. Both retain the auxiliary variables.\\
\(k,a,s\) & Outer scale and two exponents, with \(0<a<s<1\).\\
\(n_*,B_{\rm cl}\) & Number of replicas and cloud index in the comparison. These enter after the finite equations have been fixed.\\
\(D_*,\lambda\) & Number of Taylor coefficients of a gate and scale \((n_*B_{\rm cl})^{-1/2}\). The choice of \(D_*\) depends on the gate.\\
\bottomrule
\end{tabular}
\end{center}

The subscript \(B\) on a vector space denotes its Betti realization.
A projection that drops a variable in a linear system is distinct
from setting that variable to zero. The former operation costs the
size of a kernel, as in \eqref{rule:image}. This distinction is
used twice, first for the additional scalar inputs and then for
the passage from solutions to moments.

\section{A path module and two orbit spans}\label{sec:setup}

In the argument for Theorem~\ref{thm:short} we will use both ordinary and
tangential basepoints. We describe the comparison conventions and the
Galois input first. We use the path objects of \cite[\S4]{DG}, in
particular Theorem~4.4 there. By the path module of order \(j\) we mean
the linear dual of the coordinate functions through length \(j\).
Its Betti lattice can be taken to be the integral group ring of the
path torsor modulo the \((j+1)\)-st power of the augmentation ideal
acting on it. Indeed, choose a path and a free set of loops. Monomials
in the loop differences \(\gamma_i-1\) through degree \(j\) are a basis.
The mutually inverse substitutions \(\gamma_i\mapsto1+z_i\) and
\(z_i\mapsto\gamma_i-1\) prove this with integral coefficients, using the
finite geometric expansion for inverse loops. Weight \(-2l\) corresponds
to the grade of length \(l\). The corresponding \(L\)-adic lattice uses
the completed group ring at the auxiliary prime \(L\).

\subsection{The de Rham space and the relation}
Write
\[
 P(x)=\prod_{\alpha\in\Sigma}(1-x/\alpha)\in\Z[x].
\]
Beside \(dx/x\), use \(x^i\,dx/P(x)\), \(0\le i<\deg P\).
These forms are obtained over \(K\) from the logarithmic forms by a
constant invertible change of basis, as one sees by taking residues.
All assertions about rational graded realizations can first be made
in the split logarithmic basis of \cite[\S4]{DG} and then transported
by this change over \(K\). Denote the letter of \(dx/x\) by \(X_0\).
The full de Rham module through any finite order is the free associative
algebra on the letters truncated by length, as a vector space.
The comparison from the Betti basis sends a path to its series of
iterated integrals. Its associated graded in loop-difference coordinates
is the tensor algebra on the matrix of \(2\pi i\) times the residues.
This also follows by concatenation and taking the first term of each
loop difference. In particular it is invertible grade by grade.

For the initial tangent take the quotient by the image of right multiplication by the
initial loop difference, that is, by the subspace spanned by
\(a(\gamma_0-1)\). This is a saturated sublattice, choosing the initial
loop among the free generators. Rationally it is also the image of
the logarithm of initial monodromy. This map with its Tate twist
is motivic by the local monodromy morphism in
\cite[\S4.4, (4.4.1)--(4.4.2)]{DG}. Its de Rham image consists of the words
ending in \(X_0\), since the residue is \(X_0\). This describes the
quotient in all realizations and explains independence of the choice
of initial scale on the retained coefficients.

Shuffle multiplication expresses the given polynomial as a linear
functional \(e^*\) over \(K\) on a sufficiently large such quotient
\(V\), of length bound \(W\ge1\). The shuffle of two retained words
is a sum of retained words. We include the empty word and use no
homogeneity assumption. Write \(\xi(T)\) for the vector of
power-series solutions on this quotient, of augmentation one and
with value the empty word at zero. Thus
\begin{equation}\label{eq:putative}
                        e^*\xi(T_*)=0 .
\end{equation}
In our new basis the coefficients are rational. In degree \(l\ge1\)
their denominators divide \(\operatorname{lcm}(1,\ldots,l)^W\).
In fact the regular forms have integral series coefficients and
successive integrations divide by positive partial degrees at most
\(l\). No zero is encountered since a regular form is integrated
first. The coefficients have at most exponential complex growth by
the rational series expansions, or by convergence on a sufficiently
small complex disc. At \(p\) the denominator bound gives convergence
throughout \(|T|_p<1\).

Let \(U\) be the smallest motivic subobject of \(V\) whose graded
realization contains the empty vector. In the graded fiber it is the
linear span of its orbit. Indeed the unipotent orbit span is stable
also under the grading torus, which fixes the vector and normalizes the
unipotent radical. This gives the same description after extension of
scalars. With the subscript \(B\) for a Betti realization at a fixed
infinite embedding, comparison therefore satisfies
\[
                 \Phi_V(T_*)\,U_B= U_{\dR}
\]
over \(\C\). The right side is a graded subspace. We will argue by
contradiction, assuming that \(e^*\) is nonzero on \(U_{\dR}\).
Set \(n=\dim V\), \(d=\dim U\). Both are fixed before the auxiliary
orders below are chosen.

\subsection{The direction at the finite place}
Take \(L=2\) for \(p\ne2\) and \(L=5\) for \(p=2\). Use the Betti to
\'etale comparison for the specified infinite embedding and fix the
embedding at \(p\) on an algebraic closure. On the open disc
\(|T|_p<1\), with its possible puncture at zero, continuation from the
tangent gives a vector \(v_0\) in \(V_B\otimes\Z_L\). To see precisely
which continuation is meant, work first modulo \(L^\nu\). The
geometric monodromy on the truncated lattice is unitriangular, hence
its image is an \(L\)-group. On the punctured disc the cover is
trivialized by taking a suitable \(L\)-power root of the parameter.
One may apply the cyclic covering argument of
\cite[Lemma~H.13]{AC} and \cite[Appendix~A.4, Lemma~A.1]{PS} along a central
series, with no radius loss because \(p\ne L\).
Equivalently, use the tame Kummer description on each concentric
disc, with the marking fixed at the puncture.
Apply the continuation to the constant path at the initial tangent.
Inertia changes this path by powers of the initial loop. Its class
in the quotient is unchanged, also for \(L\)-adic powers, by the
integral binomial expansion. Compatible finite levels give the vector
asserted above. In particular its augmentation is one. This construction
commutes with local Galois action because changes of the roots have
just the stated inertia ambiguity.

\begin{lemma}\label{lem:orbit}
Over any fixed finite auxiliary extension of \(K\), the global
\(L\)-adic orbit of \(v_0\) spans \(U_B\otimes\Q_L\).
\end{lemma}
\begin{proof}
We give the details of the density input since the auxiliary punctures
need not be unramified over the integers. For the equivalence
after coefficient extension over a ring of \(S\)-integers with
all primes above \(L\) in \(S\), see
\cite[Theorem~3.12]{GonMP}. For the dyadic density argument see
\cite[\S\S3--4, Proposition~4.4]{Goel}. We include the argument
for the auxiliary prime five and the particular vector \(v_0\).

Take the finite Tannakian
problem generated by \(V\) and \(\Q(1)\). Its group is an extension of
the grading torus by a unipotent group. The proof of
\cite[\S4]{OZ} applies with the following changes.

Enlarge the ground field to a totally imaginary number
field \(F\), Galois over \(\Q\), containing the auxiliary field. Restriction of rational motivic
extension classes from \(K\) is injective by restriction and norm
\cite[\S2.16]{DG}. For Tate index one, any finite family of Kummer
classes comes from the units of one ring of \(S\)-integers of \(F\).
This subgroup of \(F^*\) is saturated by the valuations outside \(S\).
Kummer theory modulo \(L^a\), followed by completion of this finitely
generated group and inversion of \(L\), proves injectivity even for
\(\Q_L\)-linear combinations of independent classes.

In index \(j\ge2\) apply Lemma~\ref{lem:sch-etale} to the
field \(F\) and coefficient prime \(L\). Only the injectivity
part is needed. It applies to all extension classes in this
index, regardless of the places removed for the path.

The cyclotomic image is infinite. If the Zariski closure met the
unipotent radical in a subgroup with proper image in its
abelianization, a nonzero homogeneous linear form killing that image
would yield a nonsplit extension of Tate lines split on the closure.
Indeed on the closure it would factor through the torus. This contradicts
the injectivity just checked, by the extension description in
\cite[\S4.1 and \S4.3]{OZ}. Surjectivity on the abelianization
implies equality by the lower central series. We have thus obtained
Zariski density on the original finite problem, even upon restriction
to the indicated finite extension.

Fix a place of \(F\) above \(\mathfrak q\) via the chosen embedding.
A lift of local Frobenius over \(F\) has eigenvalues on grade \(j\)
given by the \(j\)-th powers of a fixed residue cardinality or its
inverse, according to convention. Only the augmentation grade has
eigenvalue one and it has multiplicity one. Since \(U\) maps onto
that grade, the characteristic polynomial on its realization also
has a simple root at one. The eigenspace maps isomorphically to
the augmentation, because the kernel has no such eigenvalue.
Its normalized generator must therefore be \(v_0\). The span of the global orbit is a subrepresentation by
density and surjects onto the augmentation grade. After passage to an
algebraic closure, transport to the graded fiber by a tensor
isomorphism. Stability under its grading torus forces the span to
contain the empty vector. Minimality of \(U\) proves the lemma.
\end{proof}

Choose \(d\) translates forming a basis over \(\Q_L\). Use the
saturated lattice of \(U_B\) and keep fixed open sets of Galois
elements on which the determinant valuation is bounded by a constant.
These sets can be chosen anew after all fixed auxiliary algebraic
data have been specified, by Lemma~\ref{lem:orbit}. Their measures
are independent of the growing precision.

\section{Comparison rules and lengths}\label{sec:rules}

Sections~\ref{alg:flags}--\ref{alg:length} first derive the
transfer implication from the joint applications of the rules
listed in Assertion~\ref{hyp:comparison}. These applications
are proved in Theorem~\ref{thm:simultaneous}.

The complex flag identities and the algebraic calculations of the
ranks can be checked before addressing this issue.

We state the interface with arithmetic tensor geometry explicitly.
All references to the comparison machinery are to the editions
listed in the bibliography. The terminology for labels, wires,
flags, gates and the two types of comparison is that of
\cite[\S\S7--12]{PS}. We will use the general results of those
sections and examine the additional constructions required here.
The application-specific realization theorem \cite[Theorem~5.1]{PS}
has different hypotheses and will not be invoked. We distinguish
three sorts of statements below. An identity of linear
systems over \(\C\) is checked on a flag step. A size is a real
number associated to a sequence of systems. A comparison of sizes at
different places requires a common prescription of the arithmetic
matrices. In particular an identity of complex flags alone cannot be
specialized as an equality of solution sizes.

\subsection{Lengths and linear systems}
Let the scale \(k\) tend to infinity, with limits of bounded data
understood along the common ultrafilter of \cite[\S8.5]{PS}.
A wire is a sequence of finite abelian \(L\)-groups of bounded
generator rank and logarithmic order \(O(\log k)\). The dual groups
serve as labels. For a fixed lattice we use the band of digits between
two integers, of width \(\nu=O(\log k)\), on each of two real copies,
identifying the band with the lattice modulo \(L^\nu\) after translation.
We write
\[
 \mathcal L(A)=\lim_k\frac{\log\#A_k}{\log k}.
\]
Objects on a wire are the capped states of
\cite[Proposition~7.5 and \S7.6]{PS}, using the wire direction of
arrows and caps normalized to \(0,1\). We recall the consequences used
here. They apply within a simultaneous prescribed collection of systems.
Section~\ref{sec:sampling} treats this qualification for variable directions.

More explicitly, if \(x\) denotes a state on the labels \(A^\vee\)
and \(S\subset A\), the labels project to \(S^\vee\).
Write \(r_S(t)\) for the positive-time reference state obtained by
moving on this quotient from the cold anchor while leaving the
other labels at baseline. Its squared speed is \(\mathcal L(S)\)
in the normalized metric. A reading of the subgroup means the limit
\[
 m_x(S)=-\lim_{t\to\infty}
  \frac{d(x,r_S(t))^2-t^2\mathcal L(S)}{2t},
 \qquad |x|=m_x(A).
\]
In the notation of \cite[(7.9), (7.16)]{PS} this is
\(-h_x(S^\vee)\). The error of taking finite \(t>0\)
is at most \(d(x,r_S(0))^2/(2t)\). The comparison is made at fixed
\(t\) before taking this limit. A map of wires gives an arrow if
the shear on the two label groups by its dual fixes the product of
the two states. Inclusion is the resulting partial order on a single
wire. The cold and hot bounds and the joint permutation conditions
ensuring that this calculus survives passage to subquotients are
those in \cite[\S7.5]{PS}.

\begin{enumerate}[label=(\roman*),leftmargin=*]
\item Objects on the same wire are ordered by inclusion (the identity
is an arrow). Their sizes are strictly increasing under proper
inclusion and lie between zero and the normalized order. Products
on direct sums add sizes. Isomorphisms of wires transport objects.
For a subgroup \(S\) write \(m_H(S)=|\,H\!\vert_S\,|\). Restricting to \(S\) and passing
to the quotient give two objects whose sizes add to \(|H|\).
Grading along a chain is transitive. In particular, for a homomorphism
\(f\), the direct image of a restricted object satisfies
\begin{equation}\label{rule:image}
 m_{(f|_S)_!(H\vert_S)}(T)
   =m_H(S\cap f^{-1}T)-m_H(S\cap\ker f).
\end{equation}
An image on a wire with kernel of bounded order loses zero size.
\item Direct image \(f_!\) and inverse image \(f^!\) are adjoint.
Matching two objects on a common coordinate takes the intersection
of the two corresponding requirements on that coordinate. Precisely,
for objects \(H,H'\) and maps \(f,g\), the size of their product
restricted by \(f(x)=g(x')\) is
\[
 |H|+|H'|-|f_!H\vee g_!H'|.
\]
Its projection to the second wire is \(H'\wedge g^!(f_!H)\).
These are \cite[(7.11)--(7.13)]{PS}.
\item A column with domain \(I\) and output modulo \(O\) is a joint
object projecting onto \(I\) and having exactly \(O\) when its input is
zero. Its rank is the size of its output image minus \(|O|\). The size
of the zero-output restriction is \(|I|\) minus this rank. Independent
columns can be added and a column can be pulled back along an input
arrow. On a shared domain two columns agree precisely when their
difference has rank zero. For an image in two outputs containing
\(O_1\oplus O_2\), equality of its rank with that of its first
projection leaves exactly \(O_2\) in the vertical kernel. It follows that two subobjects \emph{of this same paired image}
containing \(O_1\oplus O_2\) and having equal first images coincide.
Indeed their join has the same first image and the same vertical
kernel, hence the same size. The common ambient image is essential,
as two different graphs on a single domain show. We use \cite[Lemmas~7.6--7.7]{PS} for these statements.
\end{enumerate}
Here \(\vert\) denotes wire restriction throughout.
The size of a solution with its witnesses still present is a single
reading on a product. Performing a projection generally subtracts
a second reading as in \eqref{rule:image}.

\subsection{Flags and the three contributions}
Use the parameters
\[
 0<a_-<a_+<1/1000,\quad a_-<a<a_+,\quad
 1-3a_+<s<1-2a_+,\qquad s_+=1-a_+.
\]
All non-varying algebraic data in our tests have bounded height.
The only use of a growing family of short digit choices will be in
Section~\ref{sec:sampling}. Thus these ranges can be fixed before the
orders of the systems. As in \cite[Proposition~9.1]{PS}, exponents
are chosen generically in the indicated ranges, allowing sequences
tending to them. There are common numbers
\(0<\eta_*(s_+)\le\eta=\eta_s\le\eta_a\le1\).
Crucially the lower bound is independent of all the subsequently
chosen grid ranges and ranks.

A wire coordinate has a marker \(m_i\in\Z\), corresponding to weight
\(2m_i\), and multiplier \(L^{d(m_i)}\asymp k^{-m_i}\).
We can and do use \(d(m)=-m\lfloor\log_L k\rfloor\).
Write \(D_{\rm sc}\) for the diagonal of these multipliers. Norms in
moving coordinates are measured after applying \(D_{\rm sc}^{-1}\).
For a finite descending flag \(F\), let
\(h(F)=\sum_j j\dim(F^j/F^{j+1})\).
On a sufficiently wide band with right endpoint tending to \(J\) in
digit units \(\log L/\log k\), the assignment of three flags
\(F_1,F_2,F_3\) in \cite[Proposition~9.1]{PS} has size
\begin{equation}\label{rule:size}
  2\sum_i(J-m_i)+2\{\eta h(F_1)+(\eta_a-\eta)h(F_2)
                                      +(1-\eta_a)h(F_3)\}.
\end{equation}
The factor two counts the two conjugate orientations. The first slot
is called active, the remaining two together dormant at scale \(s\).
The middle slot is active at scale \(a\). We recall the bounds for a
change of a flag and for simultaneous adapted frames.
\[
\begin{array}{c|c|c}
 &\text{permitted perturbation}&
 \text{bound for a frame and its inverse}\\ \hline
 F_1& e^{-C_0 k}&\exp(O(k^s))\\
 F_2& e^{-c k^s}&\exp(O(k^a))\\
 F_3& e^{-c k^a}&k^{o(1)}
\end{array}
\]
Here \(C_0\) is sufficiently large for the fixed data and \(c>0\)
can be any fixed constant. The exponents \(a,s\) allow \(o(1)\)
changes. Perturbation means the norm of the change of the step
projections. It preserves the ambient object, so one may correct
these flags \emph{before} imposing an equation.

An integral map of subpower size preserving weights and the three
flags gives a wire arrow. For a fixed rational subspace, the assignment
of its induced flags maps into the restriction, hence
\eqref{rule:size} gives a lower bound there. There is equality if
each flag and the subspace admit a simultaneous adapted frame within
the displayed bounds. A frame here exhibits each specified space as
a coordinate span. Lattices for rational subspaces and quotients
are the intersection and quotient lattices with the induced weights.
We use fixed integral bases or saturated lattices. Clearing a fixed
denominator in a map changes the comparison by at most a kernel and
cokernel of bounded order on the corresponding equal-rank lattices.
One can instead use the integral presentation of the path spaces
above. When a moment constraint is imposed, the sum giving the
moment has a split surjection onto its target lattice.

\subsection{The two comparisons}
A common measurement uses an algebraic center at both places.
An arc measurement uses a parameter of modulus
\(\exp(-c_* k^a)\) at infinity, specialized at the finite place
inside its matched disc. Both may use the same variable of
modulus \(\exp(-k^s)\) at infinity, the ramp of \cite[\S8.1]{PS}.
We will use \cite[Theorem~8.1, Propositions~8.5--8.6 and 7.8]{PS}
in the following form.
For the arithmetic expressions satisfying their hypotheses, the
prepared objects at the chosen finite embeddings, called receivers,
have the same full sizes as their archimedean counterparts.
The size of a specified restriction is preserved in a common test
and is at least its archimedean size in an arc test.
Indeed, the two full anchor readings preserve length and the
positive quotient reading gives the last inequality by
\cite[(7.9), (7.16)--(7.17)]{PS}. The same conclusions apply to
products on disjoint copies of the auxiliary registers. Arrows
used on the two sides are tested by their shear displacements.
No assertion of preservation of ranks on the arc follows from these
rules without a separate argument.

In particular we use the ordinary scalar extensions, the auxiliary
scalar input called the guard, and the shared output constructions
of \cite[\S9.3, Proposition~10.4 and \S12]{PS}. We will specify
which of their estimates are needed and how they apply with our
choice of variables. In addition we need extensions with coefficients
in a moving path module. Here a gate is an invertible matrix acting on the label register,
possibly with an auxiliary register. Preparations start from reference
states (templates), apply such matrices and take the products and
geodesic interpolations allowed in \cite[\S8.1]{PS}. A seed is the
part of such an expression before the final transport. The guard is
an additional input for linear combinations involving logarithms.
These names specify operations in the cited comparison theory.
The next sections derive the finite equations
and the contradiction from these rules. Sections~\ref{sec:implementation}
through~\ref{sec:sampling} construct the arithmetic
expressions and the simultaneous control of the markings required
for their use.

\section{Moving flags on a path space}\label{alg:flags}

We continue the argument for Theorem~\ref{thm:short} in the notation of
Section~\ref{sec:setup}. Suppose that $e^*\xi(T_*)=0$ and that $e^*$
does not vanish on $U_{\dR}$. We use a large integer $R\geq 1$,
to be fixed in terms of $W,n,d$ and the lower bound for $\eta=\eta_s$
in Section~\ref{sec:rules}. Put
\[
 D>2W+2R+3,\qquad M=R+D+1,\qquad
 Q=\binom{R+1}{2},\qquad A=\binom{R+2}{3}.
\]
Here $D$ is an integer. The number $Q$ counts the bivariate
monomials of total degree below $R$, and $A$ is the sum of the
corresponding counts for bounds $1,\ldots,R$. The alphabet has at least two letters. Let $E$
be the free associative algebra in the letters, truncated after length
$D$, and let $B$ be its truncation after length $W$. Write $X_0$ for
the residue letter at zero. Then $V=B/BX_0$. Use $E_B$ and
$B_B$ for the corresponding Betti path spaces with full
truncations, before the quotient by initial inertia. The two length
bounds play different roles. We move the endpoints on a space of
length bound $D$ and retain moments only in $V$.

\subsection{Germs and markings}

Use coordinates $y=(T,v)$, with $T=t^{b_0}$. In the common calculation
$T=T_*$, and in the arc calculation $|t|=\exp(-c_* k^a)$. In both
calculations $|v|=\exp(-k^s)$. We take $v=u$ at evaluation, where $u$
is the ramp variable of Section~\ref{sec:implementation}. Thus there
are two independent germ variables $T,v$. At a nonzero center these
may equivalently be replaced by $t,u$. We use bounded angular branches
in the complex estimates. Arithmetic changes of marking will be
treated separately.

As reference take the path space from $v$ to $T$. For integers
$b_i,c_i$ take also the path spaces with endpoints
\begin{equation}\label{alg:shifts}
            v(1+b_i v),\qquad T(1+c_i v).
\end{equation}
Include the pair $(0,0)$. Identify the flat Betti coordinates by the
small endpoint paths. Let $\Phi(y),\Phi_i(y)$ denote comparison from
Betti to de Rham in the reference and the shifted spaces, respectively.
In de Rham coordinates put
\[
 F^j=\Span\{\text{words of length at most }-j\},\qquad
 H_i^j=\Phi_i^{-1}F^j,\qquad \Theta_i=\Phi_i\Phi^{-1}.
\]
Thus $\Theta_i$ is left and right multiplication by the two small
endpoint transports in $E$. Its entries and those of its inverse are
convergent series in $v$ with rational-function coefficients in $T$,
regular at $0$ and $T_*$. The only nonconstant denominators needed in
$T$ are powers of $P(T)$. Indeed, parametrize the end displacement by
$T(1+c_i x)$ with $x$ on the segment from zero to $v$. The singular
form pulls back to $c_i\,dx/(1+c_i x)$, and the other forms have
denominators $P(T(1+c_i x))$. At the start use $v(1+b_i x)$ in the
same way. Expansion followed by iterated integration proves the
assertion, including $\Theta_i^{\pm1}=1+O(v)$ in both charts.

Let $\nabla=d-(d\Phi)\Phi^{-1}$ act on de Rham sections. Its coefficients
are given by left and right multiplication by linear combinations of
the letters, from the two endpoint differentials. The same holds for
$\Phi_i$ in its own frame. In particular
\begin{equation}\label{alg:transverse}
 \nabla(\Theta_i^{-1}F^j)\ \subset\
              \Theta_i^{-1}F^{j-1}\otimes\Omega^1 .
\end{equation}
All raw length kernels are horizontal, where the raw truncation means
the truncation by length alone.

There is a flat rational map $\pi_B:E_B\to
V_B$. First prepend the path from the tangent at zero to $v$,
then truncate and pass to the quotient by initial inertia. Changes of
this local path by winding disappear in the quotient. In the group
ring a generator of the initial inertia gives the relation
$\gamma_0-1$ on the right. In the free word basis of loop differences
this is a saturated quotient, choosing the loop at zero among the
initial generators. In particular these maps may be used on
the integral wires. Write $\Phi_V(T)$ for comparison on the quotient
with tangential start. In de Rham coordinates let the local solution
from the tangent have the form
\[
           \Psi(v)\exp((\log v) X_0),\qquad \Psi(0)=1 .
\]
The regular factor has rational Taylor coefficients by the regular
singular recursion, which uses the inverses of $l-\operatorname{ad} X_0$
for $l\geq 1$. The exponential disappears modulo the rightmost
$X_0$. Consequently the de Rham expression $\pi_y$ for the map is
truncation, right multiplication by $\Psi(v)$, and projection to $V$.
We have
\begin{equation}\label{alg:pi}
       \pi_y\Phi(y)=\Phi_V(T)\pi_B.
\end{equation}
This calculation gives horizontality. We will only use strictness for
the Hodge filtration of the raw truncation, allowing a loss of $W$
indices for the last quotient.

\subsection{A finite set of flags}

Write $\cL$ for the Lie algebra generated by the letters in $E$ and
$\mathcal G=\exp(\cL)$. For $a',b'\in\mathcal G$ let $L_{a'} R_{b'}$
be $x\mapsto a'xb'$ on $E$. Say that an endomorphism has loss at most
$m$ if it takes $F^j$ into $F^{j-m}$ for every $j$.

\begin{lemma}\label{alg:finite}
A fixed finite list of shifts \eqref{alg:shifts} works at both centers,
for all sufficiently large $k$, with the following properties.
\begin{enumerate}[label=(\roman*),font=\normalfont]
\item $\bigcap_i H_i^{1-D}=0$.
\item For each $0\leq m<R$, the conditions on $C\in\End(E)$ that
$\Theta_i C\Theta_i^{-1}$ have loss at most $m$ for every $i$
are equivalent to the same conditions for all $L_{a'}R_{b'}$ in place
of $\Theta_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
For fixed $T=T_*$ and sufficiently small nonzero $v$, allow first
independent complex shifts near zero. The two endpoints then vary in
independent open sets. The corresponding pairs of transports are
Zariski dense in $\mathcal G\times\mathcal G$. Indeed, an identity on
the germs continues to all loop translates. The logarithms of the
loops have linear parts spanning the letters, by residues of the
logarithmic basis. They generate $\cL$, as is seen successively modulo
the length filtration. Integer powers of each loop are dense in its
one-parameter unipotent subgroup in the Zariski topology. This proves
the density claim. In particular all linear conditions in (ii) are
obtained. For (i), left multiplication by group elements spans left
multiplication by the whole algebra. To see this, take products of
exponentials of individual letters and extract polynomial coefficients.
A nonzero component of length $j$ is detected in top degree by left
multiplication by a word of length $D-j$. No other component contributes
to this top degree.

For each of these finitely many rank tests, choose a finite family of
shifts and a maximal-rank minor witnessing the rank at $T_*$. In (i)
one can work after applying $\Phi$ to the common argument. The entries
of each test are then functions of $\Theta_i^{\pm1}$ alone. Each
coefficient in $v$ of the resulting minor is a polynomial in the shifts,
by the expansions above. Some coefficient at $T_*$ is a nonzero
polynomial. The product of one such coefficient for each test is a
nonzero polynomial, so the shifts can be chosen to be integers. Take
the union of the resulting lists.

At $T_*$ the first nonzero coefficient of each minor gives the required
rank for all small nonzero $v$. At the arc use the first coefficient
in $v$ that is nonzero as a rational function of $T$. It has finite
order at $T=0$. Since $s>a$, the next powers of $v$ are negligible
compared with this coefficient, uniformly in the angular parameters.
The reciprocal of each chosen minor in either calculation is
bounded by $\exp(O(k^s))$. The maximal possible ranks already occurred
in the universal tests, which proves the assertion.
\end{proof}

\begin{lemma}\label{alg:scalar}
Suppose $C\in\End(E)$ preserves $\ker(E\to B)$, and all
$(L_{a'}R_{b'})C(L_{a'}R_{b'})^{-1}$ have loss at most $m$,
$0\leq m<R$. Then $C$ induces a scalar on $B$.
\end{lemma}

\begin{proof}
The hypotheses are linear and invariant under conjugation by grading
dilations. Take a homogeneous component of $C$ of degree $\delta$,
still denoted $C$. Degrees $\delta>m$ vanish, and $\delta<-W$ gives
zero on inputs of length at most $W$. For $-W\leq\delta\leq m$ let $Z$
be any homogeneous Lie element of length $l>m-\delta$. Differentiating
the conjugation test by $\exp(xZ)$ on either side shows that $C$
commutes with both $L_Z$ and $R_Z$. In fact the respective commutators
have degree $\delta+l>m$.

If $\delta<0$, take a word $w$ of length $j\leq W$. There is nothing
to check if $j+\delta<0$. Otherwise choose a nonzero Lie element of
length $D-j+1$, possible with at least two letters. This length exceeds
$m-\delta$. We have $Zw=0$, hence $ZC(w)=0$. The latter product has
length at most $D$ before truncation. The free algebra has no zero
divisors, so $C(w)=0$. Here it is essential to use the upper boundary of
the larger truncation.

Suppose $\delta\geq 0$. Take two different letters $X,Y$ and the Lie
elements $\operatorname{ad}_X^m Y,\operatorname{ad}_X^{m+1}Y$. With
$X>Y$ their leading words $X^mY,X^{m+1}Y$ do not commute. A homogeneous
polynomial commuting with both elements, with products in untruncated
degrees, must be constant. Indeed its leading word would commute with
both leading words, and two nonempty commuting words are powers of a
common word. In all applications below the product degrees are at most
$W+2m+2<D$.

Apply this observation to $C(1)$ using left and right commutation.
Subtract the scalar identity if $\delta=0$, so $C(1)=0$. Induct on
$j=|w|\leq W$. For either of the two Lie elements $Z$ we have
$[Z,C(w)]=C([Z,w])$. Expand the latter bracket inside $C$ by the
Leibniz rule. In each summand the bracket of $Z$ with a letter can be
moved to the far left by commuting it past one letter at a time.
Each additional bracket is still a Lie element of length greater than
$m-\delta$. Thus every term is a left multiplication commuting with
$C$ applied to a word of length less than $j$. Induction gives
$C([Z,w])=0$. The centralizer observation gives $C(w)=0$ in positive
degree. This proves the assertion for every component.
\end{proof}

\section{Auxiliary equations and moments}\label{alg:equations}

We describe the linear systems at infinity and the restrictions on
their wires. Their arithmetic realization is proved starting in
Section~\ref{sec:implementation}. Every tensor product with $E$ below
is made on linear systems before taking the flag assignments. We use
only products and residues in the length calculus. In particular the
only columns for which we will need exactness of the input projection
and output kernel at a receiver are scalar ones.

\subsection{Rows of equations}

Here is the scalar construction that will be used in the vector rows.
For independent torus variables $q_j$ write
$\ell_j=(2\pi\mathrm i)^{-1}\log q_j$ and introduce polynomial
variables $Z_j$. A polynomial output of degree $<r$ with offset $i_0$
has basis $(Z-\ell)^\alpha$ of indices $i_0+|\alpha|$.
Lift the scalar input associated with a germ $f$ to the pair consisting
of that input and the negative Taylor polynomial of $f$ in $Z-\ell$
through degree $r-1$. The lift has index $i_0+r$. Thus, on setting
the output to zero, a linear combination of available inputs in step
$h$ must kill exactly the terms of the same combination of the
Taylor polynomials of degrees $<h-i_0$. This is the scalar-input
case of \cite[\S9.3, Lemma~9.3]{PS}. The germs actually realized
also have a common unit factor and a fixed scalar normalization
in each row, specified in Section~\ref{sec:implementation}.

An $E_B$-valued variable is a full input $z$ on the Betti wire. For a list $z_\lambda$, scalar germs $f_\lambda$, shift $i$
and integer $0\leq i_0<M$, use an ordinary scalar extension of order
$r=M-i_0$ with output base index $i_0$. Tensor its linear system with
the shifted path system $E_i$. The scalar input has index $M$ and the
scalar output uses polynomials of degrees $0,\ldots,r-1$ in the
formal logarithms. A degree $l$ term of that output has index
$i_0+l$. Tensoring with the component of word length $j$ subtracts
$j$ from each of these indices. The respective markers are
\begin{equation}\label{alg:markers}
  m_{\rm in}-j,\qquad 200(i_0+l)-j,\qquad m_{\rm in}=200M+E_+ .
\end{equation}
The shift $E_+$ can be increased after the list of equations is fixed.
Use separate copies in the different rows, impose the identical
input diagonals in the flat markings and set all outputs to zero.
In particular the row may also be used with just one input. A fixed
shift of the scalar offset is a Tate twist of the whole scalar system.

On the $s$-active factor, in step $h\leq R+1$ all vector inputs are
available, since $M-D=R+1$. The row imposes
\begin{equation}\label{alg:row}
 \sum_\lambda (\partial^\gamma f_\lambda)(y)\,z_\lambda
               \ \in\ H_i^{\,h-i_0-|\gamma|}
             \qquad\text{for all multi-indices }\gamma .
\end{equation}
Indeed, express every input in the basis $\Phi_i^{-1}e_j$, where the
$e_j$ here range over homogeneous words. In a component of length $j$
the contact condition of \cite[Lemma~9.3]{PS} requires vanishing
through orders strictly below $h-i_0+j\leq r$. This gives
\eqref{alg:row}. Nonpositive orders of vanishing impose no conditions.
All components see the same unit multiplying the germs of the row.
Multiplying or dividing by it is triangular and invertible on each
of these jet spaces. This permits the ramp multiplier, common factors
clearing denominators, and the use of $T,v$ in place of normalized
logarithmic coordinates at the nonzero centers. For ordinary rows
the prescribed germs are independent of the other variables. In
particular the derivatives in $v$ include the dependence of the germ
on the final ramp $u=v$. The tensor factor $E_i$ in this calculation
is the fixed linear space at the chosen center with its own flag.

Include for each vector variable a row with $f=1$ and $i_0=M-1$
for every shift $i$. These rows impose nothing through $h=R$, and
at $h=R+1$ they require $z\in\bigcap_i H_i^{1-D}=0$. We call them
the caps. By nesting, all vector variables are zero at higher steps
as well. A different use of Lemma~\ref{alg:finite}(i) is to take
$i_0=D$ in \eqref{alg:row} for all $i$. The result for $h\leq R$
is strict vector vanishing of every derivative of order below $h$,
with no conditions on higher derivatives. Indeed for $|\gamma|<h$
the index on the right is at least $1-D$, and otherwise it is at
most $-D$.

\subsection{A differential operator from the equations}

Let $Y=(Y_1,Y_2)$ denote the formal variables corresponding to $T,v$,
and let $X=(X_1,X_2)$ denote a variable center near $y$. We write
\[
  \mathcal T_{<R,X}f(Y)=
     \sum_{|\alpha|<R}\frac{(\partial^\alpha f)(X)}{\alpha!}(Y-X)^\alpha
\]
and take its coefficients in the uncentered monomials $Y^\alpha$.
For word indices we now write $e_j$ for the word and $|j|$ for its
length. The symbol $1$ in a word slot denotes the empty word. Let $I$ index the allowed words of $V$, lifted as the same
words in $E$. Take a separate family of variables for each $l\in I$.
We suppress this family index temporarily.
\begin{enumerate}[label=(\arabic*),font=\normalfont]
\item Introduce $z_{Y^\alpha e_j}$ for every word of $E$ and every
$|\alpha|<R$. If $|j|>W$ impose on this variable the wire restriction
that its raw projection to $B_B$ vanish. Add variables
$z_{Y^\beta e_j}$ for $|\beta|=R$, without this restriction.
\item For each $i,j$ put $a_{ij}(Y)=\Theta_i(Y)^{-1}e_j$. Introduce
$z_{Y^\alpha a_{ij}}$ for every $|\alpha|<R$. Give these separate
names even when the sections in question happen to agree with one
another or with the monomials in (1). Give every variable in (1)
and (2) its caps.
\item For every extra variable $z_f$, meaning the degree-$R$ variables
in (1) and all variables in (2), require strict vector vanishing to
order $h$ at $X=y$ of
\begin{equation}\label{alg:reverse}
     z_f-\sum_{|\alpha|<R,\,j}
     [Y^\alpha e_j]\mathcal T_{<R,X}f(Y)\ z_{Y^\alpha e_j}.
\end{equation}
This is the row with $i_0=D$ for all $i$ just described. The single
system supplies these conditions as $h$ varies.
\item For each $i,j$ and $|\alpha|<R$ use the row
\[
      \sum_{\gamma\leq\alpha}
             [Y^\gamma](Y-X)^\alpha\,z_{Y^\gamma a_{ij}}
\]
with just flag $i$ and $i_0=R+|j|-|\alpha|$. This offset lies between
$1$ and $M-1$. We abbreviate the value of this row at $X=y$ as
$z_{(Y-y)^\alpha a_{ij}}$. Derivatives in $X$ merely lower $\alpha$,
giving conditions already imposed by rows for smaller multi-indices.
Writing $m=R-h$, we have exactly
\begin{equation}\label{alg:loss}
   z_{(Y-y)^\alpha a_{ij}}\in H_i^{-|j|+|\alpha|-m}.
\end{equation}
\end{enumerate}

\begin{lemma}\label{alg:operator}
At an active step $1\leq h\leq R$, put $m=R-h$. The families above
are parametrized separately for each $l\in I$ by differential operators
$\cD_l$ of order at most $m$ at $y$ from de Rham sections to the flat
Betti space. Their form is
\begin{equation}\label{alg:covariant}
    \Phi(y)\cD_l(f)=
       \sum_{|\alpha|\leq m} C_{l,\alpha}(\nabla^\alpha f)(y).
\end{equation}
Each $C_{l,\alpha}$ preserves the raw kernel, and each of its
left-right conjugates as in Lemma~\ref{alg:scalar} has loss at most
$m-|\alpha|$. These conditions are sufficient as well. The operator on $B$
induced by each $C_{l,\alpha}$ is an arbitrary scalar,
independently for all $l,\alpha$. The kernel dimensions of passage
to these scalars are the same at the two centers.
\end{lemma}

\begin{proof}
Assign the values of a linear operator first on the vector polynomials
of degree below $R$ using (1). In \eqref{alg:reverse} the Taylor
polynomial for $Y^\beta e_j$ of degree $R$ is
$(Y^\beta-(Y-X)^\beta)e_j$. Its derivatives in $X$ of orders $1$
through $h-1$ force vanishing of the operator on the centered
monomials of degrees $R-1$ down to $R-h+1=m+1$. For any one of
these monomials, increase its first exponent to reach degree $R$
and then differentiate in that coordinate. The coefficient obtained
is nonzero. The operator therefore factors through jets of order
at most $m$. The value equation in \eqref{alg:reverse} gives its
values on all the extra variables. Conversely a derivative of
positive order $q<h$ in $X$, at $y$, of $\mathcal T_{<R,X}f(Y)$
belongs to the $(R-q)$-th power of the centered ideal. This follows
by differentiating the Taylor remainder, since $f(Y)$ itself is
independent of $X$. Thus every operator of order at most $m$
satisfies all these derivative equations.

Flatness gives a unique expansion \eqref{alg:covariant}, by triangular
change from ordinary derivatives. The raw kernel is horizontal, and
the monomials with $|j|>W$ span all jets of sections in this kernel.
Consequently the wire conditions in (1) are precisely preservation
of that kernel by the coefficients.

To check \eqref{alg:loss}, start at the highest order $q$ still
present in \eqref{alg:covariant}. Test
$(Y-y)^\alpha\Theta_i(Y)^{-1}e_j$ with $|\alpha|=q$. All lower
derivatives vanish, leaving $\alpha! C_{l,\alpha}\Theta_i(y)^{-1}e_j$
in de Rham coordinates. Thus $\Theta_i C_{l,\alpha}\Theta_i^{-1}$
has loss at most $m-q$. Conversely a term of order $q$ with this
loss satisfies every test \eqref{alg:loss}. At least $|\alpha|$
derivatives must hit the centered power to give a nonzero value, and
the remaining derivatives lower the moving flag by at most one each
by \eqref{alg:transverse}. Subtract the terms of order $q$ and descend.
Lemma~\ref{alg:finite}(ii) replaces the finite list by the universal
conditions. These are fixed linear conditions on the coefficients,
independent of $y$. Lemma~\ref{alg:scalar} applies, and a scalar
multiple of the identity on $E$ realizes each requested scalar.
\end{proof}

For $h\leq 0$ on the active factor, \eqref{alg:reverse} imposes
nothing. The conditions \eqref{alg:loss} still act on (2), but the
binomial change to centered monomials is invertible separately for
each $i,j$. Hence the dimensions involved depend only on the Hodge
multiplicities. These conditions leave all variables in (1) free
subject to their raw wire restrictions, including the variables
of degree $R$ in (1).

\subsection{The moment map and the scalar inputs}\label{alg:moments}

Restore the family index $l\in I$. Use the wire coordinates
\begin{align}
 c_\beta&=\sum_{l\in I}\pi_B z_{l,Y^\beta e_l}
                 \quad (|\beta|<R), \label{alg:moment}\\
 w_{l,\alpha}&=\aug z_{l,Y^\alpha 1}
                 \quad(l\in I,\ |\alpha|<R).\label{alg:augmentation}
\end{align}
The $c_\beta$ are the coordinates of the map to the retained wires
$V_B^{\,Q}$. Each $w_{l,\alpha}$ has its own explicit
ordinary scalar domain, the Tate input of index $M$ and marker
$m_{\rm in}$. Include this factor, identify its copies in all the
scalar rows and impose \eqref{alg:augmentation} on wires. Keep the
$w$ and every $z$ throughout the scalar argument. Augmentation and
the repetitions here preserve the markers.

At step $h=R-m$ with $0\leq m<R$, let $P_l$ denote the scalar
differential functional with coefficients the scalars induced on $B$
in \eqref{alg:covariant}. Write
\[
       Q_l(Y)=\Phi_V(Y_1)^{-1}\pi_Y e_l .
\]
The matrix with these columns is invertible at the center. Indeed
right multiplication by $\Psi$ followed by projection on the allowed
words gives a triangular matrix with diagonal one on the chosen lifts.
By \eqref{alg:pi}, horizontal differentiation in flat coordinates
is ordinary differentiation. Thus
\begin{equation}\label{alg:momentscalar}
    c_\beta=\sum_l P_l(Y^\beta Q_l),\qquad
    w_{l,\alpha}=P_l(Y^\alpha).
\end{equation}
In the second identity we used horizontality of augmentation.

Replace $Y^\beta$ in the first formula by $(Y-y)^\beta$, a simultaneous
invertible change of the moment coordinates preserving membership of
all moments in any given subspace. Centered moments with $|\beta|>m$
vanish. Those with $|\beta|\leq m$ are arbitrary in $V_B$
after extension to $\C$. In order $m$ the diagonal block from the coefficients of
$\partial^\beta$ to the centered moment at $\beta$ is $\beta!$ times the matrix with columns $Q_l(y)$. Descending in
$|\beta|$, the contributions coming from higher derivatives are
already specified and the same diagonal blocks occur. In particular
the dimension of the common kernel of the moments agrees at the two
centers, by Lemma~\ref{alg:operator}.

\subsection{Replacing one scalar equation by a local one}
For the Hermite interpolation and division method see
\cite[Lemmas~4.1--4.2]{Dav}. Here one has to separate the
conjugates inside the disc from those outside it.

Let $G\in\Z[T]$ be the primitive minimal polynomial of $T_*$.
Choose $N_{\rm jet}\geq M+R+2$. By Hermite interpolation choose a rational
polynomial row $e(T)$ with $e(T_*)=e^*$ which is horizontal to order
$N_{\rm jet}-1$ at $T_*$ and its conjugates for the dual connection on $V$.
More precisely we prescribe through degree $N_{\rm jet}-1$ the Taylor polynomial
of the unique local horizontal section with the specified value.
Its coefficients belong to $K$, since the connection is regular at
these points. Prescribing conjugate Taylor polynomials gives rational
coefficients by uniqueness in degree below $N_{\rm jet}[K:\Q]$.
Put
\begin{equation}\label{alg:correction}
  h_0(T)=e(T)\xi(T),\qquad e'(T)=e(T)-h_0(T)\aug .
\end{equation}
Here the prime denotes the changed row. The roots of \(G\) inside the
open unit disc at the chosen embedding are exactly the translates of
\(T_*\) by its decomposition group. Indeed, for \(\sigma\in\Gal(K/\Q)\),
\[
   \ord_{\mathfrak q}(\sigma T_*)
     =\ord_{\sigma^{-1}\mathfrak q}(T_*).
\]
By \eqref{disc:normal}, all the other roots are outside the closed disc.
Each interior conjugate is obtained by a continuous automorphism of
\(K_{\mathfrak q}/\Q_p\). The coefficients of \(\xi\) are rational,
so \eqref{eq:putative} and its conjugates give zeros at these roots.
The section \(\xi\) is horizontal there, and the horizontal jet of
\(e\) pairs with it to the constant jet. Hence \(h_0\) vanishes to
order at least \(N_{\rm jet}\) at every interior root. Hermite
interpolation was performed at \emph{all} roots for rationality,
whereas this last evaluation uses only the interior roots.

On the complex common chart the row $H(T)=e(T)\Phi_V(T)$ is constant
through degree $N_{\rm jet}-1$ at $T_*$. On the complex arc the row
$H'(T)=e'(T)\Phi_V(T)$ kills the local Betti unit class identically.
Indeed the comparison on that class is the regular series $\xi(T)$
on this chart and $\aug\xi(T)=1$. Write $\ell_{\rm arc}$ for the
corresponding Betti line. It is rational in the marking based at
the coincident tangents, where the local path is the identity.
We use the local branch at zero in this calculation and the common comparison on the subobject $U$ at $T_*$.

Set $b_l(Y)=e(Y_1)\pi_Ye_l$ and define $b'_l$ with $e'$ in place of
$e$. Since right multiplication by $\Psi$ preserves augmentation, the
difference is $-h_0(Y_1)$ for the empty word and zero for all the
other words. For $|\beta|,|\alpha|<R$ define
\begin{equation}\label{alg:scalarrow}
 f_{\beta l\alpha}(X)=
       X_1^R [Y^\alpha]\mathcal T_{<R,X}(Y^\beta b_l(Y)).
\end{equation}
Define $f'_{\beta l\alpha}$ likewise. The factor $X_1^R$ clears
possible shifts of denominators under differentiation and is a unit
at both centers. We use the germs $f_{\beta l\alpha}$ in the scalar
rows on $w$, with output index zero and order $M$, one output for
each $\beta$. We will achieve the primed version on the arc using
guarded inputs. The differences of the two lists are divisible
analytically at $p$ by $G(X_1)^M$, since the formula contains at most
$R-1$ derivatives of $h_0$.

Here is the step calculation for either list with ordinary inputs, or
with those inputs rescaled by a common nonzero constant. At $1\leq
h\leq R$, the formula \eqref{alg:momentscalar} turns the vanishing
of the order-below-$h$ jets of the scalar rows into
\begin{equation}\label{alg:scalarfunctional}
                \sum_l P_l(Y^\beta b_l)=0\qquad(|\beta|<R)
\end{equation}
or its primed version. This is the same Taylor remainder computation
as for \eqref{alg:reverse}. Evaluation of the polynomial at the
operator gives \eqref{alg:scalarfunctional}, and positive derivatives
of the Taylor polynomial through order $h-1$ are killed by every
$P_l$. Since $b_l=H Q_l$, the equations use only the moments. For
example, in centered coordinates the left side at $\beta$ is
\[
       \sum_{|\rho|\leq m-|\beta|}
            \frac{(\partial^\rho H)(y)}{\rho!}\, c'_{\beta+\rho},
\]
where $c'_\gamma$ here denotes the centered moment and $H$ depends
only on the first variable. This also proves that the common kernel
of the moments satisfies all scalar equations.

At the common center the conditions are exactly $H(T_*)c_\beta=0$.
The restriction of this row to $U_B$ is nonzero, by
$\Phi_V(T_*)U_{B,\C}=U_{\dR,\C}$ and the assumption on $e^*$.
On the arc all derivatives of $H'$ kill $\ell_{\rm arc}$, so the
primed conditions hold on arbitrary tuples of moments in that line.
For $h\leq0$ scalar rows of output index zero impose no conditions.
For $h>R$ all the original variables vanish by the caps and
\eqref{alg:augmentation}.

\section{Matching the scalar equations at a receiver}\label{alg:guard}

We give the matching argument since a lower bound on a restriction
along an arc need not pass to a projection without a separate
calculation of the kernel. We use \cite[Lemmas~7.6--7.7,
Proposition~10.4 and \S12]{PS} on scalar systems. Their jet parameter
is $M$ here. The coding of the scalar germs, including the use of
$v=u$ and the case of several output components, is dealt with in
Section~\ref{sec:implementation}. All the ordinary columns used on
both charts have the same preparations at a receiver after the
indicated changes of marking. Use one common output polynomial space
of sufficiently high degree and one common scalar coding multiplier.
Write $O$ for the ordinary output object on one component. Each
component of a vector output has its own copy of $O$.

\subsection{Rank calculations}

Denote the ordinary column of germ $f$ by $[f]$, with ordinary
scalar domain $D_w$ of index $M$. Denote the column on the guard
by $\langle f\rangle$. Here $f$ may be vector-valued, with all
components on a single input. Values are taken modulo the product
of the appropriate output objects. In concrete restrictions on
the full systems we always impose actual zero output. The equivalence
uses the exactness of the columns, as in \cite[Lemma~7.7]{PS}.

For clarity let $Q_{\rm cl}$ bound the logarithmic degree of the
corrections and put
\[
     D_g=M+Q_{\rm cl},\qquad m_g=200D_g+E_+ .
\]
The guard $U_g$ is the top coordinate of the log polynomial system
in $1+g$ of degree $Q_{\rm cl}$ and offset $M$, in the marking based
at $1$. Its indices on the three factors are $M,M,D_g$. Its length
at infinity and at each receiver is
\begin{equation}\label{alg:guardsize}
 |U_g|=2(J-m_g)+2\bigl(\eta_a M+(1-\eta_a)D_g\bigr).
\end{equation}
For a monomial of clock logarithms of degree $j$, the designated
input is that monomial in the log polynomial block of offset $D_g-j$
and degree bound $j$. Its marker is $m_g$ and its Tate index is $D_g$.
The coordinate maps out of $U_g$ are simultaneous arrows by
\cite[Lemma~12.4]{PS}. On the $s$-active factor, through index $M$,
the ordinary and guarded input effects in a jet ring are respectively
\[
     (2\pi i)^{-M}\,\mathcal M_k u f,\qquad
     (2\pi i)^{-D_g}\,\mathcal M_k u f ,
\]
where $\mathcal M_k$ denotes the common coding multiplier. This is
\cite[(12.7)]{PS}. Both effects split off on the other two factors.
The ratio of the displayed nonzero prefactors is constant, independent
of the component. All terms of the guarded sum acquire the same power
of $2\pi i$ because the order $D_g-j$ of the multiplier is supplemented
by $j$ normalized logarithms.

We recall precisely the rank consequences used below. With $j_h$
denoting the jet of orders below $h$, the rank of a joint list of
columns with independent inputs at a receiver is at most
\begin{equation}\label{alg:arcrank}
          2\eta\sum_{h=1}^M
                    \dim_\C\Span\{j_h f_\lambda\}_\lambda
\end{equation}
computed on the arc. The germs in this formula are the prescribed
jets in the independent variables, after the clock corrections.
We spell out the variation of \cite[Proposition~12.5]{PS} in
which the ramp is itself one of the variables of the prescribed jets.
At step $1\le h\le M$ the active coefficient of an available input is
unrestricted. Its output condition is the corresponding column of
jets in the local ring modulo the $h$th power of the maximal ideal.
The scalar $u$ can be removed from the entire matrix by the inverse
of multiplication by $u$. For example, writing $u_c\ne0$ for the
center, this inverse is multiplication by
\[
 u_c^{-1}\sum_{i=0}^{h-1}(-1)^i\big((u-u_c)/u_c\big)^i.
\]
Thus the codimension on this step is the dimension of the $h$th
span in \eqref{alg:arcrank}. The ramp occupies one coordinate of the
local ring. Introducing another, independent coordinate for $v$ would
change that span. At nonpositive steps there is no jet condition.
On higher steps there is no input, and on the dormant factors the
extensions split. Taking the size of the induced flags gives a lower
bound for the zero-output restriction, since the induced flags map
into the actual restriction. The domain sizes are preserved and
the output kernels are exact by Section~\ref{sec:implementation}.
Subtracting therefore gives the stated upper bound for rank. The
same argument applies to a difference on a single guard by using
the positive and negative coordinate maps from that guard. For ordinary columns in the
common calculation equality holds if the jet entries and the inverses
of the nonzero minors needed for the ranks are $\exp(O(k^s))$ in size, by
the simultaneous-frame proof of \cite[Lemma~12.2]{PS}. In particular
\begin{equation}\label{alg:unit}
                  \rk [1]=\rk\langle1\rangle=2\eta M .
\end{equation}
The guarded equality uses the separate common comparison for the
unit in \cite[Proposition~12.5]{PS}. Its code involves only the
digit base and the ramp. It can be chosen identically for every
occurrence of the unit. Both comparisons take place at the same
receiver.

The next calculation and the retention of the witnesses below
follow the unit and multiplication-graph argument of
\cite[\S10.1 and Lemma~10.1]{Dav}. We give the details since
the output objects here also occur in the moving equations.
\begin{lemma}\label{alg:paired}
At each receiver the following assertions hold.
\begin{enumerate}[label=(\roman*),font=\normalfont]
\item For an ordinary vector germ $f$ used on both charts the images
of the paired columns $[1,f]$ and $\langle 1,f\rangle$ coincide.
Their common rank modulo the output objects is the rank of the
first projection modulo its output object.
\item For fixed $l,\alpha$, write $f_{l\alpha}$ and $f'_{l\alpha}$
for the vectors in \eqref{alg:scalarrow} indexed by $\beta$.
Then $\langle f_{l\alpha}\rangle=\langle f'_{l\alpha}\rangle$ as
columns on $U_g$.
\end{enumerate}
\end{lemma}

\begin{proof}
The joint rank of the two images in (i) is at most $2\eta M$ by
\eqref{alg:arcrank}, since the two germ vectors are identical. Both
first projections have this rank by \eqref{alg:unit}.
Let \(P\) and \(P'\) be the two images and take their join.
Each rank is at least that of its first projection, so
\[
 2\eta M\le \rk P,\rk P'\le\rk(P\vee P')\le 2\eta M .
\]
All three objects contain the same output objects. Equality
of sizes in each inclusion gives \(P=P\vee P'=P'\), proving (i).

For (ii) it suffices to treat a single component. Write
$m_0(T)=G(T)^M$ and $q=(f'-f)/m_0$. Only the arc needs the series
for $q$. Use all ordinary pairs
\[
      [P_0,m_0 P_0],\qquad
      P_0=T^a v^b,\quad a,b\geq0,\quad a+b<M .
\]
At the common point the second components have rank zero. The first
ones span the jet space in $T,v$ through each order below $M$. In
fact changing to centered monomials is invertible by binomial
expansion. The coordinate changes to logarithms and $t$ cost at
most fixed powers of the inverse coordinates. Thus the common
rank, also at the receiver, is exactly
$2\eta\sum_{h=1}^M\binom{h+1}{2}$. At the arc the jets of the pairs
lie in the graph of multiplication by $m_0$ on the same two-variable
jet space, including when regarded inside the larger jet space of
the independent clock and digit coordinates. This remains true
after adjoining the guarded pair $\langle q,m_0q\rangle$, since
its prescribed jets are independent of the extra coordinates.
By \eqref{alg:arcrank} the enlarged rank is at most the previous
rank. Thus the second projection of the new pair has rank zero.
On the shared guard subtraction is subtraction of the prescribed
germs by \cite[Proposition~12.5]{PS}, proving (ii).
\end{proof}

\subsection{The retained variables}

For every index $\lambda=(l,\alpha)$ introduce a guard coordinate
$w'_\lambda$ with domain $U_g$. Keep all the original vector
equations, the domains of the $w_\lambda$ and
\eqref{alg:augmentation}. Replace the ordinary scalar condition
$\sum_\lambda [f_\lambda]w_\lambda=0$ by
\begin{align}
 [1]w_\lambda-\langle1\rangle w'_\lambda&=0
                   &&\text{for each }\lambda, \label{alg:unitmatch}\\
 \sum_\lambda\langle f'_\lambda\rangle w'_\lambda&=0 .
                    \label{alg:guardsum}
\end{align}
Each unit condition has a separate output. Use the full joint
extension for a sum and retain its inputs with the designated
diagonals and zero outputs. All other copies on the guard are fixed
by its coordinate maps. Thus they introduce no further variables
when a guard is set to zero.

\begin{lemma}\label{alg:forget}
At a receiver, forgetting the guarded variables from this new
solution gives the original solution on all $z,w$, including after
any of the prescribed restrictions on moments. The length lost
under this projection is
\begin{equation}\label{alg:surplus}
      \sum_{\lambda} \bigl(|U_g|-2\eta M\bigr).
\end{equation}
\end{lemma}

\begin{proof}
We first use the full ordinary domain of one $w$. By
Lemma~\ref{alg:paired}(i), matching the outputs of the paired
columns on $w,w'$ projects fully onto the ordinary domain. This is
the matching rule of \cite[Lemma~7.6]{PS} on the common image,
followed by forgetting outputs. Every such match is a unit match.
Conversely, on the object of unit matches the other components of
the two columns agree modulo their output objects. Indeed, subtract
the two paired effects after pulling back to that object. Their
difference takes values in the common paired image, and its first
projection has rank zero. The restriction of the paired image to
first coordinate zero has precisely the remaining output objects,
by equality of the two ranks in (i) and rank--nullity. Equivalently
one can apply \cite[Lemma~7.7(4)]{PS}, with the remaining components
grouped together. This proves the assertion about the other
components.

Take the product of these unit matches. It projects fully onto the
product of the $D_w$. Impose now all vector equations and the
augmentation identifications with the explicit $D_w$ factors,
retaining all witnesses. Projection from this object to the
ordinary domains is an arrow because the domains are factors of
the original product. Matching along that projection still projects
fully to the object on $z,w$ by \cite[(7.12)--(7.13)]{PS}.
The same holds with any of the listed restrictions on $c$. On this
match the sum of ordinary effects pulled back from $w$ equals the
sum of guarded effects on $w'$ by the preceding paragraph and
Lemma~\ref{alg:paired}(ii). Restricting to its kernel therefore
projects precisely onto the ordinary kernel, by the rule for
retained inputs following \cite[Lemma~7.6]{PS}. This argument uses
only scalar column exactness.

When all $z,w$ are zero, \eqref{alg:unitmatch} places each $w'$
in the kernel of its guarded unit. The remaining effects then
vanish modulo their output objects by the paired-image property,
so \eqref{alg:guardsum} gives no further loss. Each such kernel has
length $|U_g|-2\eta M$ by \eqref{alg:unit} and \cite[(7.15)]{PS}.
This proves \eqref{alg:surplus}.
\end{proof}

The same number occurs as a surplus in the induced flag calculation
at the arc. Indeed, for $h\leq0$ all guards are free on the active
factor. For $1\leq h\leq M$ the zeroth jet of
\eqref{alg:unitmatch} identifies $w'$ with a fixed nonzero rescaling
of $w$. The higher unit jets impose nothing further and
\eqref{alg:guardsum} has exactly the primed effect of
\eqref{alg:scalarfunctional}. Above $M$ a guard vanishes. On the
two dormant factors the extension entries split off, so each guard
has its original index there. Its extra contribution is therefore
\eqref{alg:guardsize} with its active index reduced from $M$ to
zero. This is \eqref{alg:surplus}, which can be subtracted after the
arc comparison.

\section{Length estimates and the use of independent directions}
\label{alg:length}

Let $Z_U$ and $Z_0$ denote the ordinary solutions, including all $z,w$
and their witnesses, with all moments in $U_B$ and all
moments zero, respectively. These are restrictions on the full product
of the original systems. The scalar equations in both are unprimed.
In the arc calculation restrict all moments to $\ell_{\rm arc}$ and
use \eqref{alg:unitmatch}--\eqref{alg:guardsum}. We compare the
length of this last solution from below. At a receiver the local
line is read in the common marking as a translate of $v_0$ in
$U_B\otimes\Z_L$, as proved in the marking argument below.
We use the saturated lattice on $U_B$.

\subsection{Simultaneous frames at the common point}\label{alg:frames}

We justify exact length calculations for $Z_U$ and $Z_0$. The
ambient extensions can first be corrected as in \cite[Lemma~12.1]{PS}.
For the vector rows this follows also by writing the scalar frame
tensored with $\Phi_i^{-1}$. The latter and its inverse have at most
polynomial size. At zero the regular singular expansions involve fixed
powers of logarithms of $v,T$ and bounded analytic coefficients in
the endpoint charts. Changing to moving coordinates only introduces
fixed powers of $k$. Consequently changes $\exp(-Ck)$ on the scalar
side with sufficiently large fixed $C$ are still within the active
tolerance. On the two dormant factors the scalar off-diagonal entries
are $O(\exp(-c k^s))$ for some $c>0$ and may be deleted. On the
guarded arc a correction to the sum of the lifts on the designated
diagonal is made on the constant clock monomial as in
\cite[proof of Proposition~12.5]{PS}. All these changes take place
before imposing the wire restrictions. In particular they do not
require stability of an intersection with a nearly parallel subspace.

Write $S$ for the fixed subspace imposing the wire equations,
including the zero outputs, raw kernels, diagonals,
\eqref{alg:augmentation} and the condition on the moments. For the
active flag $\mathcal F$ on the ambient space $\mathcal H$ at the
common center it suffices that each map
\[
                  S\longrightarrow\mathcal H/\mathcal F^h
\]
have a right inverse on its image bounded by $\exp(O(k^s))$ in an
adapted frame with the same bounds. This is the criterion preceding
\cite[Lemma~12.2]{PS}. Indeed, choose orthonormal bases of the
successive orthogonal differences of the steps on $S$. Their
projections to the corresponding grades have lower norm bounds
from these inverses. Complete within each grade by orthonormal
complements and lift the added vectors by the ambient frame.
The resulting matrix is triangular by grades with diagonal blocks
and their inverses bounded as required. The number of grades is fixed.

For $h\leq R+1$ the quotient maps on the original inputs in $S$
are the contact matrices used above, since the entire input space
is available at those steps. For each output word component use the
length-homogeneous de Rham basis, and perform the jet coordinate
changes of \eqref{alg:row}, including multiplication by the inverse
common unit only through the order required on that component.
The analogous operations on the scalar output through $h=R+1$
are allowed since $R+1\leq M$. Their norms and inverse norms are
$\exp(O(k^s))$. In fact $u^{-1}$ has this size, all coordinate
changes use bounded jet orders, and the coding multiplier and the
common denominator factors of Section~\ref{sec:implementation}
and their inverses have logarithmic size $o(k^s)$ at this center.
Terms independent of the extra coordinates can be read in their
two-variable subspace. All these operations can be applied in the
ambient quotient, before solving on $S$.

The transformed matrices are fixed finite matrices of germs in $v$
at $T=T_*$, each meromorphic at zero up to polynomial dependence
on $\log v$. This includes the shifted comparisons, the scalar rows
with the unprimed polynomial $e$, and the fixed rational subspace
conditions. For a nonzero minor take its lowest power of $v$ with a
nonzero polynomial in $\log v$ as coefficient. On a bounded angular
branch the real part of $\log v$ is $-k^s$, so this term dominates
and the inverse minor has size $\exp(O(k^s))$. Solving on a maximal
nonzero minor gives the required right inverse. At $h=R+1$ the
caps already detect every $z$, and the $w$ are determined by
\eqref{alg:augmentation}. For higher $h$ the quotient map dominates
this injective map by projection in the adapted frame. This proves
the criterion on the active factor.

On both dormant factors we may replace the shifted flags by the
reference flag because $\Theta_i^{\pm1}=1+O(v)$. In the flat
marking the full comparison to $T_*$ from $v$ has the form
\[
    x\longmapsto \Phi_{\rm lim}(x)
                     \exp(-(\log v)X_0)\Psi(v)^{-1},
\]
where $\Phi_{\rm lim}$ is the fixed comparison from the tangent
before the inertia quotient. This follows by prepending the local
path as in \eqref{alg:pi}. Drop $\Psi(v)^{-1}=1+O(v)$ by the same
stability rule. The remaining exponential on the right preserves
the raw kernels and augmentation, and induces the identity modulo
the rightmost $X_0$. It and its inverse are bounded in moving
coordinates. Each added letter costs a factor $O(k^{-1})$ from
the markers, and $|\log v|=O(k^s)$ with $s<1$. The fixed comparison
$\Phi_{\rm lim}$ is triangular in length with invertible diagonal
blocks, and has the same boundedness with its inverse. Apply this
change on every repeated variable. In the resulting coordinates
the raw kernels, augmentation and repeated-input equations are
homogeneous by length. The restrictions on the moments are also
homogeneous, since at the common point
$\Phi_V(T_*)U_{B,\C}=U_{\dR,\C}$ is graded, as is zero.
More explicitly, the length-\(j\) part of a moment in this frame
uses only inputs of marker \(m_{\rm in}-j\). The right inertia
exponential is invisible after projection, and the comparison at
\(T_*\) identifies the constraint with the degree-\(j\) part of
\(U_{\dR}\) or with zero. Choose a basis adapted to the
constraints separately in each marker. This is a simultaneous frame. Split output factors can be handled independently.
In particular the last factor has a frame and inverse bounded by
$k^{o(1)}$, as required. This proves exactness in
\eqref{rule:size} for the two common restrictions. For the arc
we only use the general lower bound for induced flags.

\subsection{Counting the steps}

Write $\mathcal K_\infty$ for the image of $Z_U$ on the moment wires
at the common complex point and $\mathcal K_i$ for the corresponding
image at receiver $i$. Write $\ell_i$ for the local line of receiver $i$
in the common marking and use $\ell_i^Q$ on the $Q$ copies. By \eqref{rule:image}
\begin{equation}\label{alg:subtract}
 |\mathcal K_\infty|=|Z_U|_\infty-|Z_0|_\infty,\qquad
 |\mathcal K_i\vert_{\ell_i^Q}|=|Z_{\ell_i}|_i-|Z_0|_i ,
\end{equation}
where $Z_{\ell_i}$ is the ordinary solution with moments on this
line. The common comparison gives $|Z_0|_i=|Z_0|_\infty$.
For $|Z_{\ell_i}|_i$ we take the arc lower bound on the full
guarded solution and subtract \eqref{alg:surplus} by
Lemma~\ref{alg:forget}. We have already accounted for exactly this
surplus on the arc flags. Thus in the following computation we may
use the primed equations there and omit the guard contribution.
We never subtract the length of a kernel known only by an arc lower
bound.

First consider the marker term in \eqref{rule:size}. After removing
repeated coordinates and using \eqref{alg:augmentation}, the
original vector inputs have just their raw kernel restrictions
before imposing the moments. Outputs are zero. The moment map is
surjective on the associated weight quotients. Indeed for each
$\beta$ the single variable $z_{l,Y^\beta 1}$ with $l$ the empty
word already maps onto $V$ by the strict weight quotient. These
variables are distinct for different $\beta$. The simultaneous
surjection on weight grades gives the induced marker filtration on
the moment image. In particular its restriction to a subspace of
moments is still strict for the induced filtration, by lifting each
filtered vector at its given grade. Consequently the
markers left after subtraction of the zero-moment kernel lie in
$[m_{\rm in}-W,m_{\rm in}]$, with multiplicities totaling $dQ$ on
the common restriction and $Q$ on the arc line. All original
witnesses cancel from the marker count outside this interval.
The guard equalities use equal markers on their designated copies,
so each additional guard counted in \eqref{alg:surplus} has only
one marker.

Recall that the sum of the indices of a decreasing flag $F$ on $S$
is
\[
           \sum_{h>0}\dim F^h-\sum_{h\leq0}\codim_S F^h .
\]
On the active factor for $h\leq0$ the rank computation after
Lemma~\ref{alg:operator} leaves all the raw variables in (1)
available. The extra variables in (2) have the same step
dimensions at the two centers. Thus the gains over the zero-moment
step are exactly $dQ$ at the common point and $Q$ on the arc line.
These equal the gains in total dimension, so the codimension
differences are zero.

For $1\leq h\leq R$ the zero-moment step has the same dimension
at both centers by Lemma~\ref{alg:operator} and
\eqref{alg:momentscalar}. At $h=R-m$ the gain over it is
\[
        (d-1)\binom{m+2}{2}\quad\text{at the common point},
        \qquad \binom{m+2}{2}\quad\text{on the arc line}.
\]
Indeed there are $\binom{m+2}{2}$ free centered moments and the
common row cuts one dimension on $U$. The primed row kills the
line identically. All original variables vanish above $R$.
Summing the binomial coefficients gives $A$.

On both dormant factors the scalar extensions split, and the
shifted flags can be replaced by the reference flag at each center.
The unrestricted input step dimensions agree at the two centers
because raw truncations are strict and the repeated variables have
identical flags. Also the augmentation equalities cost no additional
step dimensions, since augmentation has target index $M$. Through
step $M-W$ the map onto $V$ is surjective on the input step.
Indeed the raw map already reaches all of $B$ and then one takes
its quotient. This also disposes of all nonpositive steps. For
$M-W<h\leq M$ the difference of the arc line step from the common
zero-moment step is bounded below by $-nQ$. This follows by
comparison to the unrestricted steps of equal dimensions, since
the moment equations have at most $nQ$ components. At the common
point the gain over the zero-moment step is at most $dQ$ at every
positive step. All original inputs vanish above $M$.

Combining these counts with \eqref{rule:size} and
\eqref{alg:subtract}, including both conjugate orientations, gives
\begin{align}
 |\mathcal K_\infty|
   &\leq 2dQ(J-m_{\rm in}+W)+2\eta(d-1)A
                        +2(1-\eta)MdQ, \label{alg:upper}\\
 |\mathcal K_i\vert_{\ell_i^Q}|
   &\geq 2Q(J-m_{\rm in})+2\eta A
                        +2(1-\eta)Q(M-W-nW). \label{alg:lower}
\end{align}

\subsection{The digit intervals}\label{alg:digits}
We adapt the short-interval argument of \cite[Lemma~12.1]{Dav}
to \(Q\) copies of a line, using restrictions of the solution
object throughout.

Here we specify the simultaneous readings required of
Section~\ref{sec:sampling}. We use the common comparison for ordinary
products, and its length calculus on a single common product for the
different direction tests. At a given $k$ choose $d$ receivers as
there, one in each of the open sets from Section~\ref{sec:setup},
with the inversion convention of the marking calculation. In the
common marking their lines have primitive generators with determinant
of bounded $L$-adic valuation in the lattice of $U_B$.
A common change of basis by a lattice automorphism preserves this
bound. Use the same change on all copies and both real orientations.

Write $C$ for the band of $U_B^{\,Q}$ including both copies,
with the digit positions translated to $[0,\nu)$, and set
$C_j=L^j C$. Cut the interval into consecutive intervals $[j,j')$
of width at most $\lfloor\eps\log_L k\rfloor$ for a fixed small
$\eps>0$, taking full widths except possibly at the last interval.
Their number is bounded since $\nu=O(\log k)$. For an object
$\mathcal K$ on $C$ let $\mathcal K[j,j')$ be the residue on
$C_j/C_{j'}$, obtained by restriction to $C_j$ and then quotient.
For each $i$ write $P_i=\ell_i^Q\subset C$ and
\[
    P_i[j,j')=((P_i\cap C_j)+C_{j'})/C_{j'}.
\]
These give a free line on each copy of the digit quotient, since
each generator is primitive. In particular
the condition $c\in C_j$ with $c\bmod C_{j'}$ in $P_i[j,j')$
requires only the first $j'-j$ digits of the direction, by division
by $L^j$. No full-precision common line reading is used.

On the full product defining $Z_U$, prescribe the readings with
$c\in C_{j'}$ and with $c\in (P_i\cap C_j)+C_{j'}$. The latter size
minus the former is exactly
\[
              |\mathcal K[j,j')\vert_{P_i[j,j')}|
\]
by \eqref{rule:image} applied to projection to the interval. In
particular the original witness kernels cancel. The interval
readings agree between the common point and the indicated receiver.
At the receiver the interval residue of the line restriction maps
into this restriction of the interval residue. Indeed the inclusion
$P_i\cap C_j\to C_j$ induces an injection modulo $P_i\cap C_{j'}$
into $C_j/C_{j'}$, and grading the inclusion of the corresponding
restrictions gives the arrow on residues. Its image lies in
$P_i[j,j')$. Hence
\begin{align}
 |(\mathcal K_i\vert_{P_i})[j,j')|
 &\leq |\mathcal K_i[j,j')\vert_{P_i[j,j')}| \notag\\
 &=|\mathcal K_\infty[j,j')\vert_{P_i[j,j')}| .
 \label{alg:interval}
\end{align}
Here on the left we grade by the intersections of $P_i$ with the
$C_j$. The corresponding line at the common point on the right
is in the transported common coordinates.

For each interval, add the $d$ restricted objects on the last side
of \eqref{alg:interval} into the \emph{same} common interval object.
Addition is an arrow by the row rule, since every inclusion is an
arrow. Its kernel on the direct sum of these line wires has bounded
order. Indeed if the determinant valuation is at most $b$, elementary
divisors bound the kernel on each copy by $L^b$ at every precision.
There are $2Q$ copies. The kernel has zero normalized length, so
\[
  \sum_{i=1}^d|\mathcal K_\infty[j,j')\vert_{P_i[j,j')}|
                              \leq |\mathcal K_\infty[j,j')| .
\]
This step requires only the length rules for the common product and
its restrictions. No exact flag computation for the varying digit
subgroups has been made.

Sum over intervals. For the common object the interval lengths are
$|\mathcal K_\infty\vert_{C_j}|-
|\mathcal K_\infty\vert_{C_{j'}}|$. For each receiver the left side
of \eqref{alg:interval} is the corresponding difference along
$P_i\cap C_j$. Both sums telescope, since $C_0=C$ and $C_\nu=0$.
We obtain
\begin{equation}\label{alg:sum}
           \sum_{i=1}^d|\mathcal K_i\vert_{\ell_i^Q}|
                                  \leq |\mathcal K_\infty| .
\end{equation}
Substitution of \eqref{alg:upper} and \eqref{alg:lower} cancels the
band location $J-m_{\rm in}$ and the terms proportional to $MdQ$,
leaving
\begin{equation}\label{alg:contradiction}
             \eta A\leq dQ\bigl(W+(1-\eta)W(1+n)\bigr).
\end{equation}
This fails as soon as $\eta_*(s_+)(R+2)/3>dW(2+n)$, since
$A/Q=(R+2)/3$. The choice can be made before fixing the larger
word bound, the list of shifts, the coding parameters and the band.
\subsection{The required comparisons}
\begin{assertion}[Simultaneous comparison for the path systems]
\label{hyp:comparison}
For a normalized datum and a row satisfying
\eqref{eq:putative}, fix the orbit space \(U_B\),
its dimension \(d\) and the exponent ranges of Section~\ref{sec:rules}.
There is a lower bound \(\eta_*(s_+)>0\) independent of the
auxiliary orders. For arbitrarily large \(R\), choose the subsequent
orders, shifts and band as in
Sections~\ref{alg:flags}--\ref{alg:length}. For each such \(R\),
choose the open sets for the \(d\) directions of
Lemma~\ref{lem:orbit} over the resulting fixed ground field.
Their determinant bound may depend on \(R\) and the subsequent
fixed choices but is independent of \(k\). The following comparisons
are available on a common product and \(d\) receiving products with
a single choice of parameters. Shared factors, restrictions and maps
are identified throughout the list. The equalities and lower
bounds below refer to the lengths of the indicated restrictions,
with the comparison direction of Section~\ref{sec:rules}.
\begin{enumerate}[label=(\alph*),font=\normalfont,leftmargin=*]
\item At the common point we need equality for the unguarded
restrictions defining $Z_U,Z_0$ and the two restrictions used for
each interval in \eqref{alg:interval}. At the arc we need a lower
bound for the guarded restriction with its fixed line.
\item For the scalar products we need the exact input and
zero-input objects, the coordinate arrows of the guard, the arc
upper bound \eqref{alg:arcrank} and the common equalities used in
\eqref{alg:unit} and Lemma~\ref{alg:paired}.
\item At a given receiver we need the two unguarded products
to agree under a permutation carrying their tests as in
\eqref{alg:subtract}. The full line is used here. Only the common
readings in (a) depend on a varying direction, and those require
only short precision.
\end{enumerate}
All these objects must satisfy the length rules in
Section~\ref{sec:rules} for the indicated operations. In particular
one must justify the use of those rules in (c) even for controls
involving an entire finite marking. All the comparisons are required
for the same limiting exponents, with \(\eta\ge\eta_*(s_+)\).
\end{assertion}

\begin{theorem}[Reduction to simultaneous comparison]\label{thm:conditional}
Suppose Assertion~\ref{hyp:comparison} holds for the normalized
systems at \(p\) of order at most \(N\), with the auxiliary orders
chosen as in that assertion. Then \(\ST_p(N)\) holds.
Under this assumption the bounded conclusions of
Theorem~\ref{thm:main} hold. For each fixed \(F,r,L\) as in
Corollary~\ref{cor:finite} they imply \eqref{eq:sch-loc} and
\eqref{eq:sch-van} when \(rm_F\le N\).
\end{theorem}
\begin{proof}
Shuffle reduces a proposed counterexample to a single row
\(e^*\) satisfying \eqref{eq:putative} and nonzero on the
motivic orbit span. This step only bounds the initial order of
\(V\), placing no bound on the later auxiliary truncations.
The constant case is immediate. For positive initial order,
fix the exponent ranges and choose an available \(R\) so large that
\[
             \eta_*(s_+)(R+2)>3dW(2+n).
\]
Of the orbit data, only \(d\) enters this choice. After fixing the auxiliary
algebraic data for this \(R\), take the \(d\) open sets supplied
by Lemma~\ref{lem:orbit} over the enlarged ground field.

With the remaining parameters of Assertion~\ref{hyp:comparison},
the common upper bound \eqref{alg:upper}, the \(d\) lower
bounds \eqref{alg:lower} and the interval estimate \eqref{alg:sum}
hold for the very same lengths. Their combination gives
\eqref{alg:contradiction}, contrary to the displayed inequality.
This proves the transfer assertion. The other conclusions follow
from the two cited results of Part~I.
\end{proof}

\clearpage
\part{Arithmetic realization of the comparisons}
\label{part:realization}

\noindent
We prove
Assertion~\ref{hyp:comparison} using the comparison results
listed in Section~\ref{sec:rules}. There are three distinct checks.
First the two scalar prescriptions must agree at each receiving
place, including the effects of all the conjugate centers.
Next the change of path frame must respect both endpoint actions
with the stated loss of precision. Finally the estimates for
the whole finite list must hold for one choice of markings and
parameters. We keep the order of the limits explicit in the
last check.

\section{Arithmetic realization of the scalar equations}\label{sec:implementation}

We now justify the measurements used above. We need algebraic matrices
with the same values in the two descriptions at the receiving place.
We also need the analytic flags at infinity with sufficient accuracy
\emph{before} intersecting with the auxiliary linear equations.
We give the parameter choices and bounds, since a gate which works
with a fixed number of Taylor coefficients need not work as this
number grows.

\subsection{Scales and comparison hypotheses}
Use \cite[(8.1)--(8.5)]{PS}. While \(M\) bounds the active orders in
the auxiliary equations, \(D_*\) below counts coefficients in a
Taylor transport matrix and grows even at fixed \(k\).
With replica number \(n_*\) and cloud index \(B_{\rm cl}\), put
\[
 r_*=\log k,\qquad R_*=k\sqrt{\log k},\qquad
 \lambda=(n_* B_{\rm cl})^{-1/2},\qquad \lambda_p=k^a\lambda.
\]
We take the limit in \(B_{\rm cl}\) at fixed \(k,n_*\), with the
bounds after that limit uniform in \(n_*\). The complex radii are
\(\exp(-S_z)\) with
\[
 S_u=k^s,\quad S_{u_0}=C_{\rm deep} k,\quad
 S_t=c_* k^a,\quad S_g=k^a H_k,\quad S_{w_c}=C_{\rm cusp}k .
\]
Here \(u\) is the final ramp coordinate and equals \(v\) in
\eqref{alg:shifts}, \(u_0\) is the deep starting value for scalar
extensions, \(g\) is the separate guard parameter and \(w_c\) is a
private cusp parameter. We can take \(H_k=(1+\log k)^3\). A bounded
number of separate copies are allowed. In the common calculation
\(t=t_*\) is fixed algebraic with \(t_*^{b_0}=T_*\).
On the arc choose \(0<c_*<\Delta_*=-\log|t_*|_p\). At the receiver
the matched depths are \(S_z/k^a\) for the comparison at \(\lambda_p\),
up to the rounding of \cite[\S8.1]{PS}, and on the arc \(t\) is
specialized to \(t_*\). Use identical determinations of all shared
variables and roots. The second comparison at parameter
\(\lambda\) uses the original depths.

Here is the arithmetic test for a matrix and its inverse. Write
\(\sum_I C_I Z^I\) on fixed Puiseux meshes at fixed \(k\) and choose
pole bounds \(m_z\), offsets \(b_w\), slopes \(h_{z,w}\) at places
\(w\) and normalized local degrees \(n_w\). Use the Euclidean
operator norm at infinity and the maximum norm at finite places.
We need
\begin{align}
 I_z&\ge-m_z,\quad
 \log^+\|C_I\|_w \le b_w+\sum_z h_{z,w}(I_z+m_z),
 & \lambda\sum_z S_zm_z&=O(R_*),\label{imp:poles}\\
 \delta&=\sum_w n_w\left(\frac{\lambda b_w}{R_*}
       +\sum_z\frac{h_{z,w}+{\bf1}_{w\mid\infty}}{S_z}\right)=o(1).
 &&\label{imp:delta}
\end{align}
For common measurements we require the stronger bound
\(D_{\rm prob} k^a(k^{-1}+\delta)=o(1)\) with the probability
loss specified in Section~\ref{sec:sampling}. Before the final gates
the seeds must satisfy the stronger common bound even in an arc
calculation. At the specified places over \(p\) on the arc we need
\[
 \frac{\lambda_p b_w}{R_*}=o(1),\qquad
 \frac{k^a h_{z,w}}{S_z}=o(1)\ (z\ne t),\quad
 h_{t,w}\le\Delta_*-c_*,\qquad
 \frac{\lambda_p m_t\Delta_*}{R_*}=o(1).
\]
There are no error coordinates here. At the actual evaluations the
absolute log determinant divided by dimension and multiplied by the
local parameter over \(R_*\) must tend to zero, allowing exceptional
sets of vanishing probability. The rules following
\cite[(8.5)]{PS} permit a bounded composition. One adds pole orders
and offsets, takes maximum slopes, and pays a bounded increase in the
archimedean slopes and an offset depending on the meshes at fixed \(k\).

\subsection{The germs to be prescribed}
We distinguish the scalar multipliers of the moving equations
from the numerical rows on the separate scalar inputs. In either case
the extension for offset \(i_0\) is the scalar-to-polynomial
construction of \cite[\S9.3]{PS}, twisted by \(i_0\), with order
\(r=M-i_0\). In the moving equations it acts on copies of the path
lattice. The guard uses its own orders as in \cite[\S12.4]{PS}.
The independent logarithmic coordinates are those of \(t,u\), a
digit variable evaluated at the fixed integer \(b_{\rm dig}\ge2\)
prime to \(p\), and the clocks \(\xi_j=1-t^j\) used below. Treat
these coordinates as independent in every Taylor expansion.

Set \(K_0=\lfloor k^{4a_+}\rfloor\).
For the moving equations expand in \(v\) through \(K_0\) after all
fixed differentiations. At \(v\)-degree \(l\) the entries of
\(\Theta_i^{\pm1}\) are rational functions of \(T\) with possible
denominator \(P(T)^{O(l+1)}\) and with numerator degree \(O(l+1)\).
Indeed the small endpoint paths use \(d\log(1+b_i v z)\) and
\(d\log(1+c_i v z)\) at the zero letter, for a displacement parameter
\(z\) going from zero to one. The regular forms expand by geometric
series on \(v(1+b_i v z)\) and \(T(1+c_i v z)\), respectively.
Each additional coefficient in \(v\) costs a bounded additional
power of \(P(T)\) and a bounded increase in polynomial degree.
Integration in \(z\) divides by integers of size \(O(l+1)\) at
each of a bounded number of stages.
The regular factor \(\Psi(v)\) for the start has denominators bounded
by a fixed power of \(l!\) through degree \(l\), by the recursion
inverting \(j-\operatorname{ad} X_0\) at \(j\ge1\).
The adjoint is nilpotent at fixed word length. These estimates
persist under the fixed differentiations and reverse Taylor expansions.

For each row that requires clearing, multiply the entire row by
\(P(T)^{C(K_0+1)}\) with a sufficiently large fixed \(C\).
This is a unit at both centers. It and its inverse, with the required
derivatives, cost \(\exp(O(K_0+\log k))\) there. For the resulting
truncated polynomials both the common log denominator and the log
sizes after clearing are \(O(K_0\log(2K_0))\).
One can use a fixed power of \((C'(K_0+1))!\) times a fixed integer
to a power \(O(K_0+1)\). For the analytic error take fixed small
complex neighborhoods of \(0,T_*\) on which the shifted expansions
are regular in \(v\) with a common positive radius. Cauchy estimates,
including the fixed derivatives, bound the discarded terms by
\(\exp(-K_0 k^s/2)\) for large \(k\), also after clearing.
Since \(4a_++s>1\), this suffices for any fixed \(C_0\) in the
active stability estimate. For \eqref{alg:scalarrow} the only analytic
coefficients apart from the arc correction come from \(\Psi(v)\).
Thus they can be truncated without using \(P(T)\) to clear a
denominator. Use the same truncated terms at the two places.

\subsection{Division of the correction}
The constant term of \(G(T)\) is
a signed power of \(p\). To see this, form the reciprocal polynomial
\(T^{[K:\Q]}G(1/T)\), whose roots are integral away from \(p\)
by \eqref{disc:normal}. If a prime \(q\ne p\) divided the leading
coefficient of this primitive polynomial, all the other coefficients
would be divisible by \(q\) as well, by the elementary symmetric
function formulas.
The numerical correction in each row is a finite sum of powers of
\(v\) times rational series in \(T\) obtained from
\(h_0(T)=e(T)\xi(T)\). We also require their quotients by \(G(T)^M\).
The zeros needed for the divisions at the interior roots were
established after \eqref{alg:correction}. No zero is required at
a root exterior to the disc. The factor
\(T^R\) cancels any loss of degree from derivatives of order less
than \(R\). Before division no term of degree \(n'\) needs a
coefficient of \(\xi\) of degree greater than \(n'\).
Indeed the difference occurs only on the empty-word input, and is
obtained by applying the Taylor formula in \eqref{alg:scalarrow}
to \(-Y^\beta h_0(Y_1)\). A derivative of order at most \(R-1\)
can lower the \(T\)-degree by at most \(R-1\). Expansion in
uncentered monomials adds only nonnegative powers of \(T\).

After a fixed common scaling, each series \(\sum a_jT^j\) in this
list, including the divided ones, satisfies for some fixed \(C\)
\begin{equation}\label{imp:coeff}
 \log^+|a_j|\ll 1+j,\qquad
 v_q(a_j)\ge-C\lfloor\log_q\max(1,j)\rfloor
      \quad\text{for every rational prime }q .
\end{equation}
A fixed scaling is absorbed into the common coding denominator.
At \(q\ne p\) the reciprocal of \(G\) has integral expansion, so the
assertion follows from the lcm bound. At \(p\) a single division by
\(T-\beta\), for an interior root \(\beta\), has coefficient in degree \(j\)
equal to
\[
                    \sum_{l\ge j+1} a_l\beta^{l-1-j}.
\]
This follows by subtracting the zero value at \(\beta\).
For \(l=j+1+i\) the loss in the bound for \(v_p(a_l)\) compared to
degree \(j\) is \(O(1+\log(2+i))\). The gain \(i v_p(\beta)\)
dominates it up to a fixed additive constant. The quotient again
converges on the open unit disc. Iterate this argument over
the interior factors. For an exterior root \(\beta\), expand
\((1-T/\beta)^{-1}=\sum_{i\ge0}\beta^{-i}T^i\). The coefficients
are integral at the chosen place and convolution with them preserves
the lower bound in \eqref{imp:coeff}, up to the fixed loss already
incurred. The residual scalar from factoring \(G^M\) is fixed.
Clear one fixed power of \(p\) for the entire list.
The archimedean bound follows by convergence on a small
disc about zero and \(G(0)\ne0\).

Apply \cite[Proposition~11.8 and the proof of Corollary~11.9]{PS}
with exponent \(a_-/4\), taking \(b_0\) at least its \(b_{\min}\)
and substituting \(T=t^{b_0}\). In particular the coefficient of
\(t^j\) is integral at \(q\) for \(j<b_{\min}q\) by \eqref{imp:coeff}.
Choose \(t_*\) and \(c_*\) after this fixed dilation. The resulting
finite set of clocks and their total log-degree bound \(Q_{\rm cl}\)
are independent of \(k\). For jets through order \(M\), replace
\(\log(1-t^j)\) by
\[
     \log \xi_j+
        \sum_{i=1}^M\frac{(-1)^{i+1}}{i}
          \left(\frac{1-t^j}{\xi_j}-1\right)^i.
\]
This is the independent-variable correction of \cite[(11.9)]{PS}.
It gives the required jets even in the clock variables before
setting \(\xi_j=1-t^j\). The common log denominator is
\(O(k^{a_-/4})\). The log numerator bound in \(t\)-degree \(j\)
is \(O(k^{a_-/4}+j k^{a_-/3})\). The powers of clocks outside
their logarithms are bounded. The tail beyond \(t\)-degree
\(\lfloor k\rfloor\) costs \(O(\exp(-C'k))\) for every fixed
\(C'>0\) on the arc with the required derivatives. Indeed one can
estimate on \(|t|=\exp(-c_* k^a/2)\) and then evaluate at the
square of that radius as in the cited corollary. The same bounds
hold upon multiplication by fixed polynomials in the proof,
including \(G(t^{b_0})^M\). We apply this calculation only to the
corrections and their quotients on the arc.

\subsection{Simultaneous realization by polylogarithms}
The cutoff and the direct use of the digit expansion follow
\cite[\S\S14.2--14.3 and Lemma~14.1]{Dav}.
We give the modification of \cite[\S11.4]{PS} required by our
coefficient sizes. Take one denominator \(D_k\) for all the
polynomials just described, also divisible by the fixed lattice
multipliers needed for all orders. It satisfies
\[
   \log D_k=O(K_0\log(2K_0)+k^{a_-/4}+\log k).
\]
This is larger than the input allowed in
\cite[Proposition~11.7]{PS}. Use Lemma~11.5 of that paper directly
with the common cutoff \(K_0\), the indicated digit base, and
maximum order \(M+Q_{\rm cl}\). To ensure lattice divisibility one
can clear the rational coefficients first and multiply the entire
integer output of that lemma by a common fixed factorial. Write
\(B_{\rm dig}\) for the variable with prescribed value \(b_{\rm dig}\).
For one term \(c v^l t^j\xi^f\) put
\[
                 Z=u^{l+1}t^j\xi^f .
\]
The lemma prescribes the jet of a common integer multiple of
\(c Z\) by an integral linear combination of
\(\operatorname{Li}_r(Z^i B_{\rm dig}^{\,b})\), \(1\le i\le K_0\),
modulo \(Z^{K_0+1}\) and
\((B_{\rm dig}-b_{\rm dig})^r\). Here \(f\) is a fixed bounded
multi-index of signed exponents. The new scalar multiplier,
denoted \(\mathcal M_k\), is independent of the row, order and
choice of flags, and
\[
          \log\mathcal M_k=O(K_0\log(2K_0)+k^{a_-/4}+\log k)
                           =o(k^{5a_+}).
\]
Every entry thus has the common germ factor \(u\mathcal M_k\)
apart from the normalization \((2\pi i)^{-r}\) and the explicitly
cleared row units. Use identical expressions whenever the same
unit column occurs. The powers of normalized clock logarithms
are supplied by the designated input monomials of
\cite[(12.6)--(12.7)]{PS}. In particular the order for a term of
log degree \(h\) is \(M+Q_{\rm cl}-h\), so that the total
normalizing power is \(M+Q_{\rm cl}\) and all required digit jets
are flat through order \(M-1\).

The coefficient and support bounds in \cite[Lemma~11.5]{PS} give
polynomial list lengths and polynomial bounds on all integer
coefficients and exponents. For clarity let \(l'=i(l+1)\),
\(j'=ij\) be the ramp and \(t\)-degrees of the polylogarithm
argument. Then
\begin{equation}\label{imp:digits}
 \begin{split}
 l'&\ge1,\qquad j'\ge0,\qquad |if|=O(l'),\\
 |b|&\ll l'k^{6a_+}+j' k^{a_-/2}.
 \end{split}
\end{equation}
More explicitly, Lemma~11.5 of \cite{PS} gives
\[
 |b|\ll i\bigl(\log(2+|a_0|)+K_0\log(2K_0)\bigr)
\]
for input integer \(a_0\). After clearing the denominators the
logarithm in this bound is
\(O(K_0\log(2K_0)+k^{a_-/4}+j k^{a_-/3})\).
Here it matters that \(i\) multiplies the entire bound. Since
\(i\le l'\), \(ij=j'\) and \(K_0\log(2K_0)=o(k^{5a_+})\),
the two terms in \eqref{imp:digits} absorb these costs separately.
In common expressions only the first term in the bound for \(b\)
is needed, and \(j'=O(l'K_0)\). In particular the log modulus of
each argument is at most \(-l' k^s/2\) at infinity for large \(k\).
On the arc its positive \(t\)-degree absorbs the second term in
\eqref{imp:digits}. At the deep starting value use
\(-l' C_{\rm deep} k/2\) instead. At the finite evaluation all
arguments have modulus less than one.

To check the remainder after digit cancellation, expand the \(i\)-th
polylogarithm in powers indexed by \(h'\ge1\). Remaining terms have
\(ih'>K_0\). Their moduli are bounded by
\(\exp(-ih' k^s/2)\) up to polynomial factors in \(k,ih'\), even
with the fixed logarithmic derivatives. Summing gives
\(O(\exp(-K_0 k^s/3))\). The terms of total degree in \(Z\) at
most \(K_0\) have exactly the prescribed digit jets. Errors from
the other truncations still have arbitrary exponential accuracy
in \(k\) after multiplication by the common scalar. We correct
the ambient lifts as in \cite[Lemma~12.1]{PS}. For the guard,
correct the sum on the diagonal on the degree-zero clock input
as in the proof of \cite[Proposition~12.5]{PS}. At the tested
steps a common unit can now be removed in the local jet ring.
Since \(u\) is a germ variable here, this removal must be made
in the ring, before testing individual derivatives. The coordinate
change from \(t,u\) to \(T,v\) is invertible at each center.

\subsection{Arithmetic bounds and scalar exactness}
We use the frames in \cite[Lemmas~10.1--10.2]{PS} and the same
Taylor transport with \(L\)-power mode count
\(\lambda D_*\asymp R_*k^{-9}\) as in (9.13) there.
There is one enlargement of the common range in (10.4) of that paper.
The bound here is \(j'/l'=O(K_0)\) instead of \(k^{o(1)}\).
In the proof of its (10.5) a fixed algebraic value \(t_*\)
contributes at most
\((j'/l')|\log|t_*|_w|\) to the local ramp slope.
The sum is \(O(K_0)\) since \(t_*\) has fixed height. This is
absorbed in \(O(k^{6a_+})\). The archimedean cost in the argument
bounds is absorbed in precisely the same way. At the specified
place \(t_*\) has norm less than one. On the arc all \(t\)-degrees
of the arguments are nonnegative and \eqref{imp:digits} is already
the required bound. The variable \(u\) itself supplies the power
\(v^l\) of a germ, so no extra clock, root or other coefficient is
introduced by this identification. The ramp Taylor matrix
differentiates the full argument, including this power.

Consequently the proof of \cite[Lemma~10.3]{PS} gives the summed
slopes \(O(k^{6a_+}+(1+\log k)^C)\) for \(u,u_0\),
\(O(k^{a_-/2}+(1+\log k)^C)\) for the arc variable \(t\),
and \(O(1+\log k)\) for the guard. The pole bounds are \(O(D_*)\)
and the offsets contribute at most
\(O(k^{-9}(k^{6a_+}+(1+\log k)^C))\) to \eqref{imp:delta}
after the cloud limit. At \(p\) the arc substitutions have integral
coefficients after the poles are cleared. Indeed the digit base
is a unit, the clock units are based at one, and the root mesh
denominators are \(L\)-powers. Thus the proofs of the individual
and determinant bounds there apply unchanged. For a common test
without the guard, \(k^a(k^{-1}+\delta)\) decays at least as fast
as \(k^{-1+10a_++o(1)}\). For a test with the guard we need only
bounded probability loss. Its additional term is
\(O((1+\log k)/H_k)\).

For the scalar columns, take the full output through degree
\(M+Q_{\rm cl}-1\). The proof of \cite[Proposition~10.4]{PS}
now applies. The deep starting value gives the split extension by
active stability. The output reading is preserved by the scalar
monodromy on the ramp, so its displacement tends to zero at
infinity and then at the receiver. The input projection and output
kernel are therefore exact, also on the arc. All inclusions and
projections in the proof of \cite[\S12.1]{PS} use the same codes
on repeated input and output blocks. Hence pairing and summing
the columns agree with the operations on the scalar expressions.
The argument for \eqref{alg:unit} uses only the smaller output in
\(u,B_{\rm dig}\) before including it in the full output, as in
\cite[Proposition~12.5]{PS}. No direction or choice of receiver
enters this calculation. In particular this is a common test with
bounded probability loss. It is possible to use a common multiplier
\(\mathfrak m=\mathcal M_k\) because all lists, scalar orders and
denominator bounds were fixed together. These observations justify
the scalar operations and the use of the guard in
Section~\ref{alg:guard}.

\section{Transport of a mixed path module}\label{sec:mixed}

The remaining task is to realize the rows \eqref{alg:row} on the
moving path spaces, with the identifications used in
\eqref{alg:moment}--\eqref{alg:augmentation}. We explain which parts
of the scalar construction require a change. First the initial
object need not be split. Second the marker drop across a letter of
a path is one. Finally the two endpoint transports must be compatible
with the arithmetic labels used for both the scalar operations and
the Galois orbit. These issues concern the full linear representations
before the length operations.

\subsection{Preparing a fixed path space}
Choose distinct nonzero rational ordinary points \(o,r\) of \(X\)
away from all final endpoint centers. At these fixed endpoints the
Betti, Hodge, de Rham and \(L\)-adic realizations of the truncated
path module have a compatible cohomological presentation in the
sense of \cite[\S8.1]{MP}. Here are the details of the inputs.
For distinct endpoints, the relative pair of
\cite[Proposition~3.2]{OZ} gives the dual path module. Its calculation
uses the face maps on products of the affine line with its punctures
removed, the endpoint faces and the adjacent diagonals. The proof
with the logarithmic de Rham basis applies to our finite puncture set
after splitting it. The suspension of \cite[Lemma~3.3]{OZ} gives
ordinary smooth affine cohomology. The compatibility with the
arithmetic path module is on these complexes, prior to taking
cohomology, by \cite[Lemma~3.1 and Appendix~A]{OZ}.
To take the dual using the operations of \cite[\S8.1]{MP},
let \(C\) be this cohomological path object of rank \(b\).
As in the paragraph following Lemma~3.3 of \cite{OZ}, use
\[
 C^\vee\simeq\bigwedge^{b-1}C\otimes(\det C)^\vee .
\]
After splitting the punctures each length quotient is a sum
of Tate lines, compatibly in the realizations. Taking the determinant
along the length filtration therefore identifies \(\det C\) with a
Tate line. The exterior power is the image of the rational
alternating projector on a tensor power. We may now apply
\cite[Lemma~8.1 and Proposition~8.2]{MP} to this presentation
and its fixed Tate twists. At finite level use the saturated
lattices in the rational images, never the reduction of the
alternating projector at a prime dividing its denominator.
This argument is
made only for \(o,r\). The moving endpoint calculation uses the
ordinary path local system even at equality of the two endpoints.
Its transports on the two factors are right and left path
multiplication, so it is defined over \(X\times X\).

We specify how the single-flag arithmetic preparation of
\cite[Proposition~9.2]{PS} extends here. By
\cite[Proposition~8.2]{MP} over a point, after a fixed finite
extension one has a polarized weight-zero block on a punctured line
and a chain \(U_0\subset U_1\) of rational subspaces in the limit.
We use the full definition preceding that proposition. The
marked sections are disjoint, the monodromy at zero is
unipotent and the integral Hodge vectors and covectors at
one have translates spanning the rational fiber and its
dual. The vectors have compatible arithmetic sections.
These properties enter the loop construction below.
Both subspaces are sub-mixed Hodge structures, the quotient is the prescribed
module and inertia on it is trivial. The chain and the comparison
with the prescribed module are arithmetic. Take saturated intersections in the block lattice and then the
quotient lattice. The resulting exact sequences remain exact
modulo every \(L^\nu\), since the quotients are free. In particular
the two subspaces specify arithmetic instructions in the Puiseux
fiber, using a common determination of \(\log w_c\) on the blocks.
A turn acts trivially on the quotient. The geometric part of
\cite[Theorem~5.4 and \S9.3]{MP} identifies the resulting residue
at \(|w_c|=\exp(-C_{\rm cusp}k)\) with the limiting Hodge flag at
its natural weights, up to vanishing distance uniformly in the
phase and continuation. It requires precisely the invariant
substructures and trivial quotient inertia above.

Here is an explicit change to the required lattice. Clear a fixed
denominator in the compatible rational isomorphism to obtain a map
\(f\) to the twisted group-ring lattice. On both real copies together,
the kernel and cokernel on a band have orders at most
\(L^{2v_L(\det f)}\) each by elementary divisors. Push forward by
taking the quotient along \([f,1]\) on the product with a cold
target. By \cite[\S5.1 and \S5.2, Lattices and change of basis]{MP}
this gives the desired flag in the limiting order. The finite
instruction uses no inverse to \(f\). The exact arithmetic identity
before reduction is
\[
 f\rho_{\rm quot}(\sigma)
   =\chi(\sigma)^{-i}\rho_E(\sigma)f ,
\]
where \(\rho_E\) acts on the untwisted path lattice, \(i\) is the scalar
index and \(\chi\) is the \(L\)-adic cyclotomic character.
The scalar component of Hodge index \(i\) is the twist
\(\Q(-i)\), explaining the negative exponent. Thus the target is marked by the full
mixed action. On both real copies the dual action on labels
is \(\chi^i(\rho_E(\sigma)^{-1})^{\mathsf t}\). Indeed the
pairing in \cite[\S9.1]{PS} is the real part of a product,
with matrix \(\operatorname{diag}(1,-1)\) on two copies.
The action on wires is the same on both and so commutes with
this matrix. The change
from natural marker \(i-j\) in length \(j\) to \(200i-j\),
with the additional \(E_+\) on inputs, translates the preimage
band by \(d(m_{\rm desired})-d(m_{\rm natural})\) digits as in
\cite[\S9.2]{PS}. This is independent of \(j\) by additivity.
It therefore commutes with the entire action. For example,
a block from length \(j\) to length \(j+1\) retains the same
ratio of its diagonal multipliers after translation. The
argument applies to every off-diagonal block. Choose a band
containing all preimages. Products and successive residues reduce
to one residue by \cite[\S10.1]{MP}.

Use \cite[Proposition~10.4 and Lemma~11.1]{MP} on the constant
base, adjoining \(\mathrm i\) to the fixed field. All lifts of its
chosen embedding form a packet of fixed positive mass. For the
auxiliary radius \(\exp(-k^\beta)\), \(7/10<\beta<1\), any
height exponent in \((0,2\beta-1)\) suffices. The constant disc
at a capped representative of the limiting flag has zero
oscillation and the uniform boundary estimate just proved.
The auxiliary variable disappears since all data are constant in it.

For the cusp preparations write \(\theta_{\rm seed}\) for the
dyadic amplitude. The dyadic mode count \(D_*\) is chosen by
\[
 \theta_{\rm seed}\sqrt{\log k}\le\lambda D_*<
                         2\theta_{\rm seed}\sqrt{\log k}.
\]
This dyadic convention also applies at \(L=5\).

At the matched
finite radius the pole cost has the same scale as at infinity.
Indeed, up to the negligible rounding error,
\[
 \frac{\lambda_p m_{w_c}}{R_*}\frac{C_{\rm cusp} k}{k^a}
   =\frac{\lambda m_{w_c} C_{\rm cusp} k}{R_*}
   =O(\theta_{\rm seed})+o_{B_{\rm cl}}(1)
\]
for the pole bound \(m_{w_c}=O(D_*)+O_k(1)\) below.

At \(p=2\) we record the changes required for \(L=5\). In the
arithmetic specialization in \cite[proof of Proposition~8.2]{MP},
take the full finite direct images with coefficients \(\Z/5^\nu\).
Power pullback kills the finite inertia image at that level.
The extension and the central specialization map use proper base
change in characteristic zero and commute with further power
pullbacks, exactly as for \(2^\nu\). Take the inverse limit, invert
five and only then apply the rational projections. The subquotient
lattice is handled by saturation and the bounded extra digits above.
All constructions of the compatible diagrams use these same
coefficient maps. In the pencil construction of
\cite[proof of Proposition~8.2]{MP} the cycles give compatible
sections also at \(5\), and the pairing gives the covectors.
The rational spanning conditions persist by scalar extension.
For the geometric grid, anchor calculations and
mode calibration use \cite[Appendix~A.2--A.4]{PS}. In particular
one first fixes the finite level killing the residual monodromy in
the local cusp calculation. The remaining congruence groups are
\(5\)-groups with logarithmic order \(O(1+\log k)\) in fixed rank.
Each central quotient costs at most a factor \(|25|_w\) in radius
by \cite[Lemma~A.1]{PS}. The losses from a full-rank integral
change on a fixed lattice are bounded by its elementary divisors.
For example, if the nondegenerate integral block of an
external shear is \(H\) and \(b=v_5(\det H)\), the adjugate
identity gives \(5^b(\Z/5^\nu\Z)^d\subseteq\im H\) in rank
\(d\). Conditional on the old external label the new one is
uniform on a coset of this image. Its digits above the first
\(b\) are therefore uniform and independent of the old label.
Dropping the first \(\min(b,\nu)\) digits changes the reading
by \(O((\log k)^{-1/2})\) in signal distance. This proves the
needed independence estimate for each fixed block.
The two real copies, the geometric auxiliary level and dyadic
replica choices in that appendix are unchanged. These changes
concern the initial block and its integral maps, so they apply
before extracting our mixed subquotient.

Finally the private cusp gates have the estimates at the end of the
proof of \cite[Proposition~9.2]{PS}. In fact they are the block
gates of \cite[Proposition~11.2]{MP} with fixed algebraic centers.
The mesh has log denominator \(O(1+\log k)\), pole orders
\(O(D_*)+O_k(1)\) and summed slopes \(O(1+\log k)\), also
individually at the specified places over \(p\).
Their determinant has absolute value one. With
\(\lambda D_*\asymp\theta_{\rm seed}\sqrt{\log k}\) for slowly
vanishing dyadic \(\theta_{\rm seed}\), their normalized pole term
is bounded and their contribution to \eqref{imp:delta} is
\(O((1+\log k)/k)+o_{B_{\rm cl}}(1)\). This is sufficient even for
the stronger common tests. All such preparations precede the endpoint
and scalar transports.

\begin{lemma}[One representative for all seed tests]\label{lem:joint-seeds}
Consider the finite family of initial assignments at \(o,r\) above,
including the indicated twists, input shifts and ordinary Tate
factors. Index the family by \(i\). For each fixed accuracy
\(\delta_0>0\) and sufficiently large fixed recentering interval,
there are seed expressions \(A_i\) prescribed before sampling.
Their format and the distances of their ancillary templates \(P_i\)
from the origin are bounded independently of \(k\), the replica
number and the dyadic amplitude.

More precisely, fix a grid and the nonprivate parameters after
sampling. Write \(Y_i(k)\) for an exactly capped representative
of the specified single-flag state in the stabilization, and
\(\mathcal R\) for recentering. At each \(k\) one may adjoin
any finite list of the pre-gate distance and transport-energy
tests of \cite[\S11.4]{MP}, at any prescribed positive tolerances,
using \(\mathcal R Y_i(k)\) as shared factors. For a sufficiently
slowly vanishing dyadic seed amplitude and at every sufficiently
high dyadic replica level, these tests and the seed tests can be
realized together. In the cloud limit at that level one has
\[
 \left(\int d\big(A_i(w),\widehat Y_i\otimes P_i\big)^2
                       \,d\mu_k(w)\right)^{1/2}
             \le \delta_0+o_k(1)
\]
simultaneously for the family. Here \(\widehat Y_i\) is the
realization of \(\mathcal R Y_i(k)\), common to all occurrences
and independent of the private phase \(w\), and \(\mu_k\) is
uniform measure on the common root cover of that phase.
Common passive factors are understood on the two sides.
The expressions have the continuity of \cite[Lemma~11.3]{MP}.
\end{lemma}

\begin{proof}
We give the application of the constant-disc argument at the end
of \cite[\S11.7]{MP} in detail. The polarized blocks providing
the seeds may vary with the phase even though the target of
each residue is constant.

\emph{The targets.}
The equality of single-flag assignments in
\cite[Proposition~9.1]{PS} identifies the unsplit assignment
of \cite[Theorem~5.4]{MP} with the one used here.
The standard capped representatives exist by the flag
construction. If a natural scalar index \(h\) on a twisted copy
is marked by \(m\), the label band \([b,c)\) is obtained from
\[
                 [b+d(m-h),c+d(m-h))
\]
for the natural markers. Indeed the additional wire exponent at
word length \(j\) is \(d(m-j)-d(h-j)=d(m-h)\), and labels transform
contragrediently. Thus the whole mixed copy undergoes a single
translation. On the flag the two diagonal multipliers satisfy
\(D'=L^{d(m-h)}D\) on that copy. Thus \((D')^{-1}F=D^{-1}F\)
for the flag as a collection of subspaces. No splitting of the extension on the finite labels
is required. Use a sufficiently wide band first and grade down
to this translated band. The saturated chains, the cleared map
with its cold summand and the final identification of labels
are a bounded sequence of the operations of \cite[\S10.1]{MP}.
On the dual labels a wire quotient is a subgroup and a wire
subgroup gives a quotient. Consequently the chain can be
supplied as a residue on one product. The arithmetic label
instructions are fixed in the Puiseux fibers before sampling.
For scalar Tate factors use \cite[Proposition~9.2]{PS}, with the
same choice of cusp variable.

By cusp extraction the sample for each residue is within
\(o_k(1)\) of \(Y_i(k)\) in signal distance, uniformly over
phases and continuations. Indeed every turn preserves the
saturated chain and acts trivially on its quotient. This
assertion concerns the output of the residue, with the cleared
map, and imposes no invariance on the ambient polarized block.
With the constant base above the specializing disc can therefore
be taken constant at \(Y_i(k)\). Its auxiliary disc variable can
be omitted from the arithmetic expressions by choosing the
block frames over the point.

\emph{Prescriptions.}
Apply \cite[Proposition~10.4]{MP} to the product before each
residue with error allowance less than \(\delta_0/4\).
This gives a finite expression using templates, label
permutations, products and geodesic interpolation. Its
permutations may use the prescribed finite labels. The
temperatures in units of \(k\), interpolation fractions and
operation counts are fixed by the bounds of the diagrams and
the accuracy. The choice of cyclic sections introduces the
vanishing carry error of \cite[Lemma~10.3]{MP}.
Use common depth and width for the finite family. Allocate
a fresh external register and modes to each leaf occurrence
of an original polarized block, with the same additional
templates on the other branches. The identical expression
and auxiliary layout can be reused on all copies of a named
input. Label permutations in different uses are applied to its
finite-bottom wires.

We recall the replacement of such a leaf from
\cite[\S\S11.5--11.7]{MP}. Denote the external reading by \(E\),
its distance from the origin by \(a_0\), the loop operator by
\(U\), and the extension of the reading by a factor \(Z\ge2\)
by \(E(Z)\). The reading uses two fixed temperatures according
to the signs of the digit positions. Its distance is uniformly
bounded by the band bounds. Replace the leaf with
\([UE,E(Z)]_{1/Z}\), the point at fraction \(1/Z\) on the indicated
segment. Choose \(Z\) before sampling so that the sum of the
upper bounds on \(a_0/Z\) over all occurrences is below
\(\delta_0/4\). This defines the expressions \(A_i\).
The ancillary factors consist of prescribed templates and
mode origins. Their distance bound follows from the same
band and temperature bounds. The logarithm of the dimension
of every mode register is \(o_{B_{\rm cl}}(B_{\rm cl})\)
at fixed \(k,n_*\). These are seed expressions of
\cite[\S8.1]{PS}. All arithmetic bounds above hold for the
whole family, before the choice of amplitude.

\emph{A single geometric list.}
After the grids have been chosen, take
\(\epsilon_k\to0\) bounding twice the raw energy per sheet
divided by \(k\log k\) for all seed holes, uniformly over
the phases by \cite[\S11.5]{MP}. One can enlarge
\(\epsilon_k\) to be positive. If the retained amplitudes are
\(2^{-j}\), \(0\le j\le J_k\), \(J_k\to\infty\), take the
smallest retained amplitude at least \(\sqrt{\epsilon_k}\).
It tends to zero and \(\epsilon_k/\theta_{\rm seed}\to0\).
At fixed \(k\), use \cite[Lemma~11.3]{MP} on the compact
common root cover to choose a finite net on which approximating
a phase by its nearest net point changes each
\(d_*(w)^2=d(E,U(w)E)^2\) and each \(A_i\) by at most \(1/k\),
in absolute value and distance respectively. The modulus is
uniform in replica number after the cloud limit. The same
lemma gives continuity through convergent cloud sequences.
Taking products and geodesics preserves this property.

At all net points include the comparisons of
\cite[\S11.5]{MP} for the original polarized blocks and the
distances of the geometric residue expressions to
\(\mathcal RY_i(k)\) with their ancillary factors. Use one
vertex for \(\mathcal RY_i(k)\) throughout the net. Append
the further geometric comparisons to this very list, identifying
all occurrences of these vertices. Only the original geometric
states and their comparisons enter this list, never the
replica-dependent loop matrices. By \cite[\S11.4 and the final
paragraph of \S11.7]{MP} and \cite[\S H4c]{AC}, it has a joint
realization at every sufficiently high dyadic level. Require
the signal distances to accuracy \(1/k\), or smaller as needed,
and the raw seed energies per sheet to accuracy
\(\epsilon_k k\log k/2\). Smaller tolerances on other energy
tests are allowed at this fixed \(k\). The number of net
points and the further tests affect the replica threshold.
They do not increase the number of arithmetic leaf occurrences.

\emph{Recovery.}
Construct the loop matrices at the selected level. For
\(\theta_{\rm seed}\sqrt{\log k}\le\lambda D_*<
2\theta_{\rm seed}\sqrt{\log k}\) their calibration error in
normalized leak per step is
\(O(\epsilon_k/\theta_{\rm seed}+\theta_{\rm seed})\)
by \cite[Lemma~11.4]{MP}. For the corresponding realized leaf
\(P\) with its external reading, the two estimates of
\cite[\S11.6]{MP} are
\[
 \int |d_*^2-2a_0^2|\,d\mu_k=o_k(1),\qquad
 d(P,[UE,E(Z)]_{1/Z})^2
       \le a_0^2/Z^2+|2a_0^2-d_*^2|+o_k(1)
\]
where the second estimate is at the net points. These estimates
involve the full polarized block before taking the residue.
The first follows from the arithmetic diagonal estimate
of \cite[\S11.6]{MP}, with the adjustment to the integral
shear at \(L=5\) in \cite[Appendix~A.4]{PS}. Thus the first
estimate also holds for the nearest-point law by the net bound,
without a sum over net points. The normalized measure on a
common root cover projects to the uniform measure on each
individual cover. No independence between different occurrences
is needed.

Replace one leaf at a time. The other factors preserve distance
and geodesic interpolation is convex. The triangle inequality
in \(L^2(\mu_k)\) bounds the replacement error by the sum of
\(a_0/Z+o_k(1)\) over the fixed occurrences. Add the residue
error, the uniform cusp error and the realization tolerances.
Passing from the net to all phases costs at most another \(1/k\)
per expression because the target \(\widehat Y_i\) is the
same point throughout. This proves the bound before any clipping
or interpolation of the constant disc.
\end{proof}

\subsection{The energy estimate with a marker drop of one}
For related estimates see \cite[Lemma~9.5]{PS} and
\cite[Lemma~15.1 and \S\S15.2--15.3]{Dav}. Here successive
marker levels have ratio \(k^{-1}\). We use holes of radius
\(e^{-C_2k}\) and need an energy error \(O(1/(k\log k))\)
in signal units.
Consider a single motion of one endpoint with the other held fixed.
In flat Betti coordinates let \(g_E=\Phi^{-1}\) take the homogeneous
word basis to the adapted columns. On the end motion the connection
acts by left multiplication by letters times their forms. On the
start motion it acts by negative right multiplication. Thus
\(g_E^{-1}dg_E=-(d\Phi)\Phi^{-1}\) has only entries decreasing
the index by one. They are constant linear combinations of the
fixed logarithmic forms. The transition matrices between flat
markings are integral and real. This is the connection property
needed for the energy calculation in \cite[\S9.4.1]{PS}.

Choose local determinations with bounded angular parts at the endpoints.
Their logarithms are \(O(1+k^s+k^a)\), including in the shifted charts.
The comparisons and inverses are triangular by length, with fixed
invertible diagonal blocks. The ordinary regular-singular expansions
show that a component gaining \(h\) letters costs at most
\(O((1+k^s+k^a)^h)\), by expanding the two exponentials at zero and
their regular factors. This also follows by successive logarithmic
integration along fixed contours and then along the small radial parts.
Movement of the other endpoint simply multiplies on the opposite side.
Thus \(D_{\rm sc}^{-1}g_E D_{\rm sc}\) and its inverse are bounded
at both ends of the motion, since each added letter contributes
\(O(k^{-1})\). Other finite-level root markings will be accounted
for by isometric permutations.

We provide the energy bound with this smaller marker difference.
For the fixed puncture set \(\mathcal P=\{0,\infty\}\cup\Sigma\)
write \(d(z)=\max_{\alpha\in\mathcal P}(-\log[z,\alpha])\)
with chordal distance. Put
\[
    f(z)=\left(1+\frac{(d(z)-C_1k)_+}{k}\right)^{-1}.
\]
Modify the column multipliers by \(f^i\) on index \(i\), writing
\(\widetilde D\) for the result. Every lowering entry gains a factor
\(f\). On the doubled endpoint holes of radius \(2e^{-C_2 k}\)
the modification is trivial for large \(k\), since the depths of the
endpoints are \(o(k)\). The distinct centers of an individual
transport are separated by a fixed positive amount by the choice
of \(o,r\). Distances between centers belonging to different
transports are irrelevant.

To specify the representatives in this estimate, take the nodes
\(W_{j,-N_0}\) of \cite[\S9.4.1]{PS} on the columns of flag
index \(j\) in the frame \(g_E\widetilde D\). Here \(-N_0\) is
the common lower grid index of that construction. Use its conjugate
on the second orientation. Both fields transform by the same
integral matrices. The higher comparison of the two fields has
energy at most the sum of their energies by
\cite[Theorem~E.15]{AC}. At either endpoint the two fields give
the single flag in all three slots by the two-orientation calculation
of \cite[\S9.2c]{MP} and the additional splitting in
\cite[Proposition~9.1]{PS}.
This uses the boundedness of the endpoint frame in moving
coordinates and the agreement \(\widetilde D=D_{\rm sc}\) there.
Constant dilations of these representatives have vanishing effect
in signal distance.

The bound (9.12) of \cite{PS} uses the sum of the squares of the
norms of
\[
 \widetilde D^{-1}(g_E^{-1}dg_E)\widetilde D,\qquad
                   \widetilde D^{-1}d\widetilde D .
\]
Indeed its proof uses the adjacent holomorphic entry bound for the
Hodge grid, the dilation estimate for the diagonal and the triangle
inequality in fixed rank. The holomorphic parts here are
logarithmic forms times adjacent matrix units. Their shear estimate
is independent of the puncture set, since the coefficient of each
matrix unit enters only as its squared modulus. A fixed change of
basis within a grade normalizes its diagonal block if necessary.

For the spherical integrals, on the region where one center gives
the maximum use its log-radius coordinate. Summing over the fixed
set of centers gives
\[
 \int |d\log f|^2=O\left(\int_0^\infty(k+x)^{-2}\,dx\right)=O(k^{-1}).
\]
A logarithmic form has poles at most at its finite puncture and
infinity. At each of these bound \(f\) from above by the cutoff
for that center alone. Then
\[
 \int f^2|d\log(z-\alpha)|^2
      \ll 1+C_1k+\int_0^\infty(1+x/k)^{-2}\,dx=O(k).
\]
The extra factor \(k^{-2}\) for the squared lowering entries gives
a total of \(O(k^{-1})\) before signal normalization. The cusp
condition of \cite[\S E9]{AC} holds at fixed \(k\), since the
cutoff compensates the at most linear growth in cusp depth.
To impose constant boundary data on the holes, collapse each inner
disc radially as in \cite[proof of Lemma~9.5]{PS}. The local
Lipschitz bound is \(\exp(C k+O(k^s+k^a))\) by the full orbit
estimate of \cite[Theorem~G.9]{AC} and the endpoint distances.
The area cost with the square of this bound is exponentially small
for a sufficiently large fixed \(C_2\).
Restrict to the band, extend over the cusps on the finite cover with
arbitrarily small extra energy at fixed \(k\), and recenter as in
\cite[Theorem~E.15 and Lemma~H.2]{AC}. Lifted energy is divided by
the degree of the cover. Conversion to squared signal units divides
the preceding bound by a constant times \(\log k\). In these units
the transport energy is \(O(1/(k\log k))\), hence the raw energy
\(J_{\rm raw}\) is \(O(k)\).

\subsection{Calibrating the Taylor transfer}
For these endpoint motions, take \(D_*\) an \(L\)-power with
\(1\le\lambda D_*<L\). This choice applies only to the path gates.
Let \(F\) be the equivariant matrix frame on the finite cover
constructed below. For a polynomial vector \(P_0\) of degree less
than \(D_*\), let \(U_x P_0\) be the first \(D_*\) Taylor
coefficients of \(FP_0\) in \((z-x)/x\), on the chosen sheet at
\(x\). No finite endpoint in this calculation is zero. The gate
from \(x\) to \(y\) is \(U_y U_x^{-1}\).
We verify the change in \cite[Proposition~9.6]{PS}.
In the principal-parts estimate \cite[Theorem~C.29]{AC} use
\((z-x)^{-D_*}F(z)P_0(z)\) and the holes above.
In fact, write \(V_j=(U_xP_0)_j\), \(\rho=e^{-C_2k}\)
and \(w=(z-x)/\rho\). On the given sheet the principal part is
\[
   \sum_{0\le j<D_*}\rho^{\,j-D_*}x^{-j}V_j w^{j-D_*}.
\]
The principal parts on its translates are prescribed by equivariance.
The scalar quotient \(P_0(z)/(z-x)^{D_*}\) vanishes at infinity
because \(\deg P_0<D_*\). Thus away from the fiber at \(x\)
the order of every pole is bounded by the fixed polar divisor
of the frame at this level.
The Taylor translation, rescaling by the radii, and division or
multiplication by \((z-x)^{D_*}\) at \(y\) cost in log norm
\[
                   O(C_2 k D_*)+O_k(1)+O(\log(2D_*)).
\]
This follows from the ordinary and negative binomial coefficients
through order \(D_*\), the bound on the two logarithms and the
separation of the endpoints. The other poles are on a fixed divisor
at fixed \(k\). The local Cauchy bounds for \(F^{\pm1}\) are uniform
in the multiplicities as shown below. At fixed \(k,n_*\) the scaled
mode counts are in a compact subinterval of the positive axis
through the cloud limit. Using cloud parameter \(B_{\rm cl}^{-1/2}\)
in that estimate instead of \(\lambda\) multiplies the mode lengths
by the fixed \(\sqrt{n_*}\). In the normalization of
\cite[(9.16)]{PS}, the two error terms after the inner limit are
\[
 \frac{J_{\rm raw}}{\lambda D_* R_*}
          +\frac{\lambda C_2 k D_*}{R_*}
       =O\bigl((\log k)^{-1/2}\bigr).
\]
The constants in this bound after normalization are independent
of the replica number.

Here are the normalizations and the passage from the two
zero-threshold increments to distance. Write \(\lambda_0=B_{\rm cl}^{-1/2}\)
and let \(f_0\) denote the amplified dimension, excluding the modes
and sheets. If \(\mathcal L_0\) is the total leak for the map of
principal parts, \cite[Theorem~C.29]{AC} gives in the inner limit
\[
 \frac{\mathcal L_0}{f_0D_*\sqrt{n_*}R_*}
 =\frac{\lambda_0\mathcal L_0/f_0}{n_*\lambda D_*R_*}
 \ \le\ \frac{J_{\rm raw}}{2\pi\lambda D_*R_*}.
\]
The estimate uses the energy per sheet and includes \(n_*\)
copies before dividing by the replica count. Apply it in both
directions, undoing the mode changes by subadditivity of leak.
For the gate \(T\) itself,
\(\lambda\log^+\|T^{\pm1}\|/R_*=O(1/\sqrt{\log k})+o_{B_{\rm cl}}(1)\).
The absolute mean log determinant has the same scaled bound.
Thus in the tail estimate alone we may divide the gate by the
geometric mean of its singular values at distance cost \(o(1)\)
by \cite[\S B5]{AC}. This normalization is not used in any
arithmetic matrix series.

Use the notation \(I_h\) of \cite[proof of Proposition~9.6]{PS}
for the integral of the two increments above threshold \(h\)
in signal units. If \(x,y\) represent the endpoints and \(c\)
is the bottom anchor, the three-link inequality there gives
\[
 I_h(Tx,y)\le 3\bigl(I_{h/3}(x,c)+I_{h/3}(Tc,c)+I_{h/3}(c,y)\bigr).
\]
The first and last terms have uniformly small tails by the
signed-swap argument there, using the exact endpoint caps.
The middle term uses \cite[Lemma~H.3]{AC} after the determinant
normalization. There are \(O(\log k)\) digits per label and the
mode dimension is polynomial in \(B_{\rm cl}\) at fixed \(k,n_*\).
For any prescribed tolerance, fix the number of auxiliary copies
and then \(h\) for these tails. On \([0,h]\) the integral is
\(O(h/\sqrt{\log k})\) by monotonicity and the two zero-threshold
bounds. Since the squared distance is \(4I_0\), this proves the
required convergence without a power saving in \(k\). The finite comparisons can be realized to
arbitrarily small prescribed tolerance at fixed \(k\), including
the energy bound for the holes. This proves calibration with the new
choice of modes.

\subsection{Frames on the finite covers}
Fix the band width \(\nu\). With one endpoint moving, consider the
geometric orbit of an integral frame of the source fiber modulo
\(L^\nu\) under parallel transport. It is a connected component
of the frame torsor of the finite local system. Use an abstract
constant free module \(W_\nu\) to mark that source. A point of the
cover over \(x\) is an isomorphism
\(j_x:W_\nu\to E_x\bmod L^\nu\). Its right deck group is denoted
by \(\Gamma\). Both endpoint representations on the truncated
group ring are unitriangular in the word filtration, with identity
on each grade, so \(\Gamma\) is an \(L\)-group of order
\(L^{O(\nu)}\). The representations on multiple copies use the
same group acting diagonally. The finite covers are algebraic by
the finite \'etale path description, and all choices at fixed
level are defined over a number field.

Use the construction in \cite[\S H4a]{AC}. In the group algebra
take an invertible regular frame satisfying
\[
           F_*(jg)=g^{-1}F_*(j),\qquad g\in\Gamma.
\]
Indeed after extending the constants to split the finite group
algebra, for each simple representation use the associated vector
bundle on the punctured affine line. It is free since the base
ring is a localization of a polynomial ring in one variable.
Pulling a basis back gives an invertible equivariant matrix for
this block. Take the trivial block equal to one. The inverse is
also regular away from the deleted points. On the label register
apply the permutation representation \(\Pi\) associated to the
contragredient action on the two real copies of the wire labels.
Thus
\[
           F(jg)=\Pi_g^{-1}F(j).
\]
This is the required direction of equivariance. In a lifted
integral marking the comparison has columns \(\Phi j\).
Replacing the marking by \(jg\) right-multiplies that comparison
by \(g\), so its inverse adapted frame transforms on the left
by \(g^{-1}\). Reduction on the wire and passage to the
contragredient labels give \(\Pi_g^{-1}\).
The matrices for every amplification come by applying its
representation to the same group-algebra coefficients. At infinity
each group element acts isometrically. The sum of the absolute
values of the scalar coefficients therefore bounds the norm,
regardless of multiplicities. At nonarchimedean places use the
maximum instead. This applies also to \(F^{-1}\). In particular
the Cauchy bounds on compact sets and the pole divisor in the
calibration argument are uniform at fixed \(k\).

\subsection{Radius and coefficient estimates for the endpoint gates}
The charts are the fixed ordinary sources, the ordinary common
center \(T_*\) and the cusp at zero. At a finite place use discs
of radius at most one missing the other punctures. At a point over the cusp on the
normalized compactification, write \(T=q^e a(q)\) in a local
uniformizer with \(a(0)\ne0\). The inertia order \(e\) is an
\(L\)-power. After choosing a root of \(a(0)\), the binomial
series for the root of \(a(q)\) and the inverse function theorem
give the required Kummer chart on a sufficiently small disc. The log costs for the initial
radii are bounded in sum over the places since the points are fixed
and distinct. The marking extends by \cite[Lemma~H.13]{AC} or
\cite[Lemma~A.1]{PS}, with inertia trivial at an ordinary center.
In the latter case one can puncture the disc at its center and
use the initially split marking there. The radius is reduced by
at most \(|L^2|_w^{\log_L|\Gamma|}\), so the added summed log cost
is \(O(1+\log k)\). At \(p\) the full open disc about zero of
radius one works. This is why it is useful that the path
punctures other than zero have integral inverses.

For precision concerning offsets, each scalar coefficient of the
frame and its inverse is integral over the localized coordinate ring
over the field of constants, since the cover there is finite. Take a
monic equation and clear the local pole orders by a power of the
local parameter. The other factors in the denominators of the
equation are bounded away from zero on the open discs just chosen
at finite places. The nonarchimedean root bound gives a bound for
the analytic coefficient with its pole cleared, including on the
full open unit disc at \(p\). Thus Cauchy estimates have slope
given by the reciprocal radius, in the original exponent units.
For all but finitely many places at fixed \(k\) the cleared equations
are integral on these charts, with no positive offset. At infinity
use fixed smaller radii and compact sectors in the root charts.
This gives a summable offset depending on \(k\) but independent of
\(n_*,B_{\rm cl}\). In particular the coefficient slope in the
terminal arc coordinate at \(p\) is zero. No uniform estimate for
the unscaled height of the chosen basis of the bundle is needed.

We detail the passage to Taylor matrices because the \(O_k(1)\)
offsets cannot be charged once per mode. In relative coordinates
a monomial \(x^\gamma\) acquires the factor \(\binom{\gamma}{i}\)
at Taylor order \(i<D_*\). The denominator of \(\gamma\) is an
\(L\)-power with logarithm \(O(1+\log k)\). At \(L\) the log loss
is \(O(i(1+\log k))\) by the factorial bound. At other finite
places the binomial is integral. At infinity one can use the
circle of relative radius \(1/2\), giving log cost
\(O(i+|\gamma|+1)\). Absorb the part linear in positive exponent
in a fixed slope increase. At an ordinary center Taylor coefficients
of order \(i\) consume \(i\) powers of the reciprocal radius, as
is seen by differentiating the series in the displacement using
divided derivatives. In either case the initial frame bound occurs
only once. Inverting a Taylor multiplication matrix uses the
coefficients of the inverse frame.

For the two shifted endpoints substitute
\(v(1+b_i v)\) and \(T(1+c_i v)\), with the root of each unit
based at one. At \(T_*\) use the ordinary displacement \(T_*c_i v\).
At the arc use \(T=t^{b_0}\), with \(b_0\) fixed. At finite places
the unit binomials cost at most the preceding slopes, after fixed
costs for the centers. At infinity the log cost is linear in the
absolute exponent on a fixed small disc, hence is absorbed by the
slopes and the cleared pole bound. The polynomial translation between
the two ends \(x,y\) of each motion has entries
\[
             \binom{j}{i}\left(\frac{y-x}{x}\right)^{j-i}
                  (y/x)^i,\qquad 0\le i\le j<D_*.
\]
It introduces only Laurent powers of order \(O(D_*)\) in endpoint
coordinates. There is no denominator \(y-x\). Apply these estimates
also in reverse for the inverse gate. A bounded composition thus has
poles \(m_u,m_t=O(D_*)+O_k(1)\) in the variables present, with
mesh denominators of log size \(O(1+\log k)\), and
\begin{align*}
 \sum_w n_w b_w &\le C_k+O(D_*(1+\log k))+O(\log(2D_*)),\\
 \sum_w n_w(h_{u,w}+h_{t,w})&=O(1+\log k).
\end{align*}
In this display \(C_k\) is independent of all multiplicities.
The logarithmic cost of summing over modes is from a bounded number
of ordinary matrix products. The individual estimates at the
specified places over \(p\) obey these same bounds, with
\(h_{t,w}=0\) on the arc. In particular using the original affine
coordinate has caused no pole elsewhere on the arc disc.

With \(\lambda D_*\asymp1\), the offset in \eqref{imp:delta}
is \(O((1+\log k)/R_*)\) after the inner limit and the normalized
pole term is \(O((k^s+k^a)/R_*)\). The common slope term is
\(O((1+\log k)/k^s)\), with an additional
\(O((1+\log k)/k^a)\) on the arc. At its actual \(p\)-value the
terminal pole contributes \(O(k^a/R_*)\), and the other individual
bounds follow at once. For the determinant test sum the series for
the gate and inverse after clearing their poles. At good places the
slope is strictly less than the depth, so the archimedean geometric
sum costs at most a fixed-mesh offset and the finite maximum costs
nothing extra. The normalized log cost of restoring the poles tends
to zero as just computed. For the common calculation the places
where a slope costs more than half the matched depth have probability
bounded by twice the corresponding weighted slope ratio times the
sampling loss. These bounds tend to zero by the common estimates.
The operator norm estimates in both directions imply the required
determinant bound.

\section{Markings and compatibility of the two evaluations}\label{sec:marks}

We verify the identifications at finite level. A change of marking
on wires acts by inverse transpose on the labels. In particular
all comparisons will be of the full prepared states with their
reading partitions. We will require strict preservation of a
partition during a transport only in the scalar exactness argument
above.

\subsection{Conjugating the geometric frame}
At each level the source \(W_\nu\) of our frames is a
\emph{constant} module. Use a reference embedding to choose all
the Betti identifications and the corresponding finite \'etale
markings. After a change of embedding over the fixed ground field
write
\[
              \sigma j_a=j_a S,\qquad \sigma j_x=j_x S_x
\]
at the source \(a\) and endpoint center \(x\) of one motion.
For a cusp use its tangential fiber. For a nearby point use
continuation of the marking on the chosen root chart. A different
root determination just changes the lift by a deck element.
If \(\mathcal C\) is the reference component then
\(\sigma\mathcal C=\mathcal C S\), with
\(S_x S^{-1}\in\Gamma\). On \(\mathcal C\) define
\[
             \widetilde F(j)=\Pi_S F^\sigma(j S)\Pi_S^{-1}.
\]
This is a frame in the original represented group algebra,
since \(S\) conjugates the deck group of \(\sigma\mathcal C\)
onto \(\Gamma\). The identity \(jgS=jS(S^{-1}gS)\) gives
equivariance. Moreover
\[
    \widetilde F(j_x)=\Pi_{S_x} F^\sigma(\sigma j_x)\Pi_S^{-1}.
\]
Indeed \(S_x^{-1}S\) belongs to the conjugated deck group.
The multipliers are constant on the local charts. The common
right factor cancels between the two Taylor matrices and the
source left factor is \(\Pi_S\). Hence the Taylor gate computed from this geometric frame is
\(\Pi_{S_x}\mathcal T^\sigma\Pi_S^{-1}\), where
\(\mathcal T^\sigma\) is the embedded arithmetic gate.
The same formula holds in every Taylor order. For a fixed level
the compact bounds for the coefficient data may be maximized over
all their finitely many conjugates. The energy calculation uses
bounded angular branches independently of how much winding would
produce the embedded roots.

\paragraph{Two motions and one source marking.}
Here is a check that the two separate cover calculations use
compatible markings even when neither cover contains the other.
At fixed level write \(j\) for the frame at \((o,r)\). Use paths
\(\delta\) from \(r\) to the terminal center and \(\alpha\)
from \(o\) to the initial center. The endpoint centers may be
tangential. In the convention of Section~\ref{sec:maps} the
frames at the other three corners of this rectangle are
\[
       \delta j,\qquad j\alpha^{-1},\qquad
                           \delta j\alpha^{-1}.
\]
Here composition with a path acts on every column. The formulas
are integral on the truncated path lattice. For example, with
\(S=j^{-1}\sigma j\), write \(d_T=S_T S^{-1}\) and
\(d_v=S_v S^{-1}\) in the source frame. These are the actions
transported by \(j\) of
\[
     z\longmapsto(\delta^{-1}\sigma\delta)z,\qquad
     z\longmapsto z((\sigma\alpha)^{-1}\alpha),
\]
respectively. Hence \(d_T\in\Gamma_T\) and \(d_v\in\Gamma_v\),
where the two finite geometric groups are the terminal and
initial images in the automorphisms of the same source module.
Left and right multiplication commute before reduction and
after it. The combined target change equals
\begin{equation}\label{mark:product}
       S_{T,v}=d_Td_v S
            =(S_T S^{-1})(S_v S^{-1})S .
\end{equation}
The map \((a,b)\mapsto ab\) from
\(\Gamma_T\times\Gamma_v\) to the automorphisms need not be
injective. We only use its permutation representation. The
changes \(d_T,d_v\) for one embedding come from that embedding.
We do not prescribe them as two independent Galois conditions.

At the second step, transport along the fixed terminal path
identifies the initial local system with that at terminal point
\(r\). Its finite monodromy is unchanged in the transported
coordinates. On the de Rham side the identification multiplies
on the left by a matrix constant in the initial variable.
It commutes with the right logarithmic connection and cancels
from its calculation. For the metric estimate we use the actual
field with the final terminal endpoint, whose endpoint frame
bounds were checked in Section~\ref{sec:mixed}.

Take distinct mode registers for the two gates and extend each
gate by the identity on the other modes. The matrix
\(\mathcal T_v^\sigma\) belongs to the represented group algebra
of \(S^{-1}\Gamma_v S\) with coefficients on its mode register.
In fact both multiplication by the frame and multiplication by
its inverse do, and the changes of polynomial basis are scalar
on the labels. Therefore \(\Pi_{S^{-1}S_T}\), from the commuting
group \(S^{-1}\Gamma_T S\), commutes with this matrix. The two
geometric gates compose as
\[
 (\Pi_{S_v}\mathcal T_v^\sigma\Pi_S^{-1})
 (\Pi_{S_T}\mathcal T_T^\sigma\Pi_S^{-1})
   =\Pi_{S_{T,v}}\,\mathcal T_v^\sigma
                 \mathcal T_T^\sigma\Pi_S^{-1}.
\]
Here the contragredient label action is a homomorphism.
This explains why there is one change of source coordinates,
including in products with an intermediate state.

\subsection{Composing with the scalar operations}
For each scalar index use the same underlying \(E\) lattice,
with the corresponding Tate twist. First perform the path motions
at the \emph{final} values of their endpoints. During the logarithmic
transports and the scalar extension transport from \(u_0\) to \(u\),
keep these path modules fixed. In taking Taylor matrices for this
last transport only the scalar coordinate varies. The identification
of the final \(v\) with \(u\) is made on the resulting matrix
functions. The prescribed jet coefficients in \eqref{alg:row}
differentiate the scalar germs, which include the dependence on
\(v\) specified there. They do not differentiate the basis of the
coefficient module at the point.

The energy estimate for the scalar part can be checked before
passing to labels. Let \(g_{\rm s}\) and \(g_E\) denote the scalar
and path frames at this stage, with column multipliers \(D_{\rm s}\)
and \(D_E\), respectively. The additional shift \(E_+\) on the
input belongs to \(D_{\rm s}\). Since \(d(m)\) is additive, the
multiplier on the combined frame is \(D_{\rm s}\otimes D_E\).
Along the scalar motion \(d g_E=0\), whence
\[
 (g_{\rm s}\otimes g_E)^{-1}d(g_{\rm s}\otimes g_E)
     =(g_{\rm s}^{-1}d g_{\rm s})\otimes 1_E .
\]
Conjugating by the multipliers leaves the path factor equal to the
identity. Consequently each squared entry bound for the connection
is repeated a fixed number of times. Each scalar step has
marker drop \(200\), and the input-to-output term has the extra
\(E_+\), exactly as in \cite[(9.11)]{PS}. The weight bounds on the
fixed path frame were checked above. Thus \cite[Lemma~9.5 and
Proposition~9.6]{PS} apply with their original mode counts for this
part of the transport. Take \(E_+\) sufficiently large for all the
fixed polynomial bounds in the coding. The full lifted frame at the
deep endpoint differs from the split one by \(O(k^C e^{-C_{\rm deep}k/2})\).
Choose \(C_{\rm deep}\) after the stability constant. All the
ordinary scalar bases and path bases for the split system have
already been prepared. This proves the asserted endpoint description
including the common lift changes made before restriction.

For arithmetic control of this tensorization use the integral
translations and shears of \cite[(9.8)--(9.10)]{PS} tensored by
the identity on the path lattice, and then their actual permutation
action on the enlarged dual label group. The proof of
\cite[Lemma~10.1]{PS} uses their orders, conjugation relations and
Fourier projectors. The orders still divide the same level,
the conjugations hold on the enlarged lattice, and the cyclic
difference calculation of Lemma~10.2 there acts on the same
polynomial expressions entry by entry. All projector norm estimates
there are uniform in multiplicities. At the entrance of a scalar
gate the change of coordinates has a common factor \(H_E\) on the
path lattice and the Tate action \(S_\chi\) on the scalar blocks.
The permutation induced by \(H_E\) commutes with the translations,
the shears and hence the full frames and jets. The remaining
changes of roots and Tate generators cancel at intermediate
endpoints by \cite[(10.2)]{PS}. This reasoning is on integral
representations. No tensor operation on the objects of the receiving
length calculus is being assumed.

\paragraph{Repeated and twisted copies.}
For a single mixed row all copies of the path module have the
same shift of endpoints. Over the scalar polynomial basis
the path change is consequently the same operator on every
copy. On a copy of index \(i\) the additional factor
\(\chi^{-i}\) is central for the path action. Thus the changes
factor on wires as the common path operator and the diagonal
scalar marking. The former commutes with the scalar translations
and shears tensored with the identity on the path lattice,
and hence with all their Fourier projectors and Taylor matrices
on the labels. The latter is retained in the scalar marking
calculation. At a repeated input the index is always \(M\).
Different endpoint shifts meet only through the stated wire
constraints, which use the small-path identifications.
This applies as well when several factors use the same
private seed phase. The phase affects the approximation of a
source state, not either of the two endpoint actions.

\subsection{Meeting at the finite place}
Use the same algebraic frame in the two expansions of each gate.
With a common \(p\)-adic embedding, let \(j_1\) mark the terminal
fiber at \(T_*\), \(j_0\) the terminal tangential fiber at zero,
and \(\tau_p\) the continuation on the root chart from zero to
\(T_*\). On an \(e\)-th root chart take the chosen root
of \(t_*\) on the common mesh and raise it to \(b_0\).
This fixes an \(e\)-th root of \(T_*\) since \(t_*^{b_0}=T_*\).
Changing the choice multiplies the lift by terminal inertia.
We write \(\sigma\) for the Galois element relative to
our fixed \(p\)-adic embedding. In the arithmetic expressions the
relative deck element from the arc to the common labeling is
\begin{equation}\label{mark:relative}
                     (\sigma j_1)^{-1}\tau_p(\sigma j_0).
\end{equation}
Indeed these are the two lifts of the same point after specialization.
Write \(g\) for \eqref{mark:relative}. In the embedded
component, the lift continued from the arc is the common lift
multiplied on the right by \(g\). The two lifts agree in this
description on a neighborhood, by uniqueness of a lift based at
one point. Thus their frame germs satisfy
\[
        F_{\rm arc}=\Pi_g^{-1}F_{\rm com}.
\]
Every Taylor coefficient at the target satisfies the same identity
since the multiplier is constant. The source matrix is shared,
so the relative permutation is the same on the Taylor gate.
The order of operations matters. We apply \(\sigma\) first
to the finite algebraic markings and then continue in the \(p\)-adic
chart. We never interchange an arbitrary Galois element with a
convergent local sum. If \(\rho_1,\rho_0\) denote the two arithmetic
actions, transporting \eqref{mark:relative} to the reference fibers
gives
\[
 j_1\bigl[(\sigma j_1)^{-1}\tau_p(\sigma j_0)\bigr]j_0^{-1}
                 =\rho_1(\sigma)^{-1}\tau_p\rho_0(\sigma).
\]
The start gate is identical in the two calculations. It commutes
with the relative terminal deck change. This identity descends to
paths starting at the initial tangent and then to the initial
inertia quotient. For an explicit check, prepend the chosen path
\(\beta\) from the tangent to \(o\), writing \(\gamma\beta\)
for the new path. The right multiplication by \(\sigma\beta\)
commutes with terminal continuation. It cancels with the same
choice under the inverse action, leaving the formula for the
tangentially based path. On the constant path at the coincident
tangents, \(\rho_0\) is trivial. Extra terminal inertia there acts
trivially on its class modulo initial inertia. The arc line
in the common coordinates is therefore generated by
\begin{equation}\label{mark:direction}
                            \rho_1(\sigma)^{-1}v_0 .
\end{equation}

This change is simultaneous on the shifted copies. For the shift
\((b_i,c_i)\) write the local identification as
\(\gamma\mapsto\beta_i\gamma\alpha_i^{-1}\) where the small paths
start at \(v,T\), respectively, for \(\alpha_i,\beta_i\).
The fractional powers of \(1+b_i v\) and \(1+c_i v\) have constant
term one. They are the unique such lifts in the two charts and
converge at the specified \(p\)-adic values. More explicitly,
on an \(L^b\)-th root coordinate the multiplier for the terminal
motion is the unique solution near one of
\(z^{L^b}=1+c_i v\), by Hensel's lemma since \(p\nmid L\).
Continuation of the root of \(T\) followed by this multiplication
gives the root of \(T(1+c_i v)\) with the same determination.
The initial multiplier uses \(1+b_i v\) in exactly this way.
Their coefficients are rational and the choice at one is fixed,
so both small identifications agree at the meeting point. Taylor
coefficients are taken in the original coordinate before the
substitution on each side. Thus the two endpoint changes cancel
on every repeated-input diagonal. The fixed truncations and the
augmentation commute with these changes. In particular the
augmentation in \eqref{alg:augmentation} has the scalar Tate index
\(M\) and the common marker \(m_{\rm in}\).

At the two scalar ramp endpoints all monomials have \(p\)-adic
modulus less than one. The clocks use the roots at one. The
last part of \cite[Proposition~10.4]{PS} thus applies with the same
roots including \(t_*\), the same private variables, functional
choices and auxiliary placements. The scalar translations preserve
zero output and act trivially on the ordinary scalar input.
The common Tate factor acts by a unit, which preserves a line and
its divisibility tests. On a repeated input it is the same unit in
each copy, since their indices agree. In a moment the scalar unit
can be pulled through the sum for the same reason. This identifies the original unguarded
products exactly up to the indicated active permutations before
taking metric limits. These are identities of the convergent
specialized germs for every compatible tuple of units in the
generic-phase calculation. At infinity the corresponding relabeling
preserves \(U_B\) in common arithmetic coordinates and preserves
the constant-path line in the arc coordinates. Thus the exact
calculations for the fixed common subspaces and the lower bound
for the fixed arc line are in the desired geometric bases.

\paragraph{Choice of root near one.}
In particular when \(p=2\) take \(L=5\). On the finite band
each triangular path image lies in a unitriangular group
over \(\Z/5^\nu\Z\), since the two translations act trivially
on the length quotients. Its order is a power of five of
logarithm \(O(\nu)\). At the receiver the loss in radius of
\cite[Lemma~A.1]{PS} is zero since \(|25|_2=1\).
The inertia exponents are powers of five. For any such exponent
\(e\) the series \((1+z)^{1/e}\) has coefficients in \(\Z_2\)
and is the unique root congruent to one on \(|z|_2<1\).
Indeed \(1/e\in\Z_2\), and the derivative of \(X^e-(1+z)\)
at one is a unit. For odd \(p\) the same facts hold with
\(e\) a power of two. Consequently all shifted copies can
be continued from a single root of \(T\) and a single root of
\(v\) on a common multiple of the root meshes. Changing either
root multiplies the lifts by the corresponding inertia elements,
the same on the copies under the local identifications. A
change of the initial root acts trivially after the initial
inertia quotient. Terminal inertia at the coincident tangents
fixes the constant class in that quotient. These are the only
invariance assertions about inertia needed for the line.

\section{Simultaneous comparisons and conclusion}\label{sec:sampling}

We give the selection argument, including an additional point about
controls for the length calculus. There are two different issues.
A direction tested in a common \emph{reading} is known only to short
precision at the time of that comparison. In contrast, some group
operations used to deduce inequalities \emph{within} a receiver
may refer to the entire change of marking. We handle these separately.

\subsection{Choice of embeddings and short readings}
Fix the ground number field for the presentations, ordinary points,
punctures, \(t_*\) and all other fixed algebraic data. Do not fix the
growing finite-level markings. At infinity condition on the chosen
embedding of the ground field. At \(p\) use the \(d\) open sets of
Lemma~\ref{lem:orbit}, with inverse actions as in
\eqref{mark:direction}. Sample one embedding in each of these
sets with normalized Haar measure. This is a bounded density
change independent of \(k\). The auxiliary field need not have a
unique place over \(p\). The distinguished-place conditions enter only in the
interpolation and division steps.

To quantify this point, use fixed lattice coordinates for
the independent directions of Lemma~\ref{lem:orbit}. If the
valuation of their determinant in the saturated lattice is \(b\),
fixing their reductions modulo \(L^{b+1}\) preserves that valuation.
Shrink each specified open set to a cylinder for one fixed finite
Galois extension containing the ground field and trivializing the
action on the indicated reductions.
A cylinder for a single embedding has relative mass the reciprocal
of the corresponding extension degree in the space of lifts.
All further lifts of this cylinder are allowed. In particular this density has no factor involving the
mesh degree. The two real copies use the same embedding.

The construction of \cite[\S8.5]{PS} needs only the probability
bounds on the sampled embeddings for the fixed matrix rows, in
addition to their arithmetic estimates. In the present case there
is no algebraic approximation step. The analogue of its Common 1
calculation consists of the unguarded comparisons. Common 2 consists
of the tests involving the independent guard and its unit column.
For any fixed choice of the short directions all common matrix
rows without guards satisfy
\[
                k^a(k^{-1}+\delta)\ll k^{-\gamma}
\]
for some \(\gamma>0\) independent of the choices, by the preceding
bounds, decreasing \(\gamma\) if necessary. For Common 2 the
same expression is \(o(1)\) with no power required.
The arc tests use the constant path at the coincident tangents and
the original charts. In particular their expressions do not depend
on the chosen directions.

To prescribe the readings of Section~\ref{alg:digits}, use the
first \(m_k=\lfloor\eps\log_L k\rfloor\) digits of a primitive
generator for each line in its saturated lattice. All intervals
use these same initial digits. At most
\(L^{d^2m_k}\le k^{d^2\eps}\) tuples occur. For any row depending
on the chosen tuple, bound its probability of failure by summing
the bounds for the same row with deterministic choices over this
finite set. Choose \(d^2\eps<\gamma/2\). This proves the needed
Common 1 estimate even for the selected tuple. One includes a
bounded number of actual intervals and tests for each realization.
Neither a guard comparison nor an arc row pays this factor.
The common calculation at infinity uses one basis change on all
these directions, by \eqref{mark:product}. Its determinant is a
unit, so the elementary divisor bound in the interval argument
remains valid.

\subsection{Controls involving the entire marking}
The order of restriction and grading matters here.
For example let \(A=\Z/L^{2m}\Z\), let \(U'=Ae_1\subset A^2\)
and \(K'=A(e_1+L^m e_2)\). On each of the intervals
\([0,m)\), \([m,2m)\) the associated subgroups of \(K'\)
and \(U'\) coincide, whereas \(K'\cap U'=L^m K'\) has only
\(L^m\) elements. This discrepancy persists in normalized order
if \(m\) grows proportionally to \(\log k\).
In \eqref{alg:interval} we first impose the full common restriction
to \(U_B\), then take intervals and only then bound the contribution
of the individual lines from above. In the arc marking the inverse
image of \(U_B\) can depend on the entire finite marking.

We give a separate elementary selection lemma to justify simultaneous
use of \cite[Proposition~7.5]{PS}. It is important that the comparison
needed here is a vanishing displacement of a permutation.

\begin{lemma}[Controls with an arbitrary finite marking]\label{lem:controls}
Fix a product of the original unguarded preparations in common
arithmetic labels, with the auxiliary anchors required in the length
calculus. The lower and upper controls of \cite[\S7.5]{PS} on this
product can be imposed even when their indices depend on the entire
finite marking. For each fixed product and anchor format the limiting
displacement is zero uniformly over the indices. A countable collection
of product and anchor formats can be included in the slow exhaustion
of \cite[Proposition~8.5]{PS}.
\end{lemma}
\begin{proof}
We keep the operands fixed and vary only the control. We will test
the fraction of failing indices in the probability argument and recover
every displacement by the triangle inequality.

For a lower test let \(G_k\) be the group of all functions from the
joint controlling label to permutations of the fresh cold label,
with pointwise composition. For an upper test take the functions
from the fresh hot label to translations of one original label.
Upper controls into products follow componentwise. Include all the
partners in the product \(x\) being tested. The index changes the
permutation of the active labels, extended by the identity on
all modes and auxiliary slots. As in \cite[\S7.4]{PS}, the permutation acts entrywise on strings of length
\(n_*B_{\rm cl}\). The index belongs to a group on the single
label, independent of those two indices. The group neither enlarges the
registers nor changes the coefficient field. The anchor cardinalities
can be fixed before the markings are known. Indeed a label of order
\(L^j\) with variable \(j\le j_*=O(\log k)\) can be padded by an
independent anchor at the same temperature of order \(L^{j_*-j}\).
Their product is the full anchor of the resulting cardinality, fixed
by all bijections of its labels \cite[Proposition~7.3]{PS}. Ignore
the padding in a controller and leave it unchanged in a target.
Product isometry then removes it. An upper test into an anchor is
already given by the anchor rule.

Fix the depth, accuracy and one finite packet of approximations to
the distance \(d(x,hx)\), including both orientations, thresholds and
the requisite row presentations of \cite[\S8.4]{PS}. Prescribe it
for every deterministic \(h\in G_k\), using identical expressions and
placements for \(x\). The new matrix is a permutation times the
old final gate. The same norm, inverse norm, absolute determinant,
slope and pole bounds apply, and the same clipping and mesh sizes
suffice. Indeed the middle link in the chain through the origin
uses only the singular values or elementary divisors, and the
other links are carried by isometries. In the elimination of
\cite[\S8.4]{PS} the pivot minors are scalar and independent
of the gate values. The other blocks involve products of a
bounded number of gates and inverses, with the same majorants
after enlarging the fixed constants. The number of rows per
index is therefore bounded at fixed accuracy. In the notation of
\cite[Propositions~8.2 and~8.5]{PS}, for a fixed tolerance
\(\tau>0\) the probability of failure of the packet at an individual
index, including the private phase in this probability, is bounded
by
\[
 b_k(\tau)+o_{B_{\rm cl}}(1),\qquad
 b_k(\tau)\ll_\tau k^a(k^{-1}+\delta)=o(1).
\]
The fixed densities of the embeddings and the finite packet size are
included. Any preliminary good-place or template conditions
independent of the index can be imposed separately, with their
own vanishing failure probabilities. The packet estimate uses
the bound at infinity as well as that at the
receiver. The cloud limit is at each fixed \(k\) and replica level.
The cloud errors can be maximized over \(G_k\) there, since it is
finite at that \(k\). The bound after that limit is uniform in the
level.

At each cloud index form the random fraction
\[
 Z=\frac{1}{\#G_k}\sum_{h\in G_k}
                   {\bf1}_{\{\text{packet at }h\text{ fails}\}} .
\]
By averaging and Markov's inequality,
\(\Pr(Z\ge1/4)\le4b_k(\tau)+o_{B_{\rm cl}}(1)\).
Use \(Z<1/4\) as one success condition for this product and packet
in the proof of \cite[Proposition~8.5]{PS}. Sum over the fixed
finite list of products and parameter choices, then use Markov's
inequality over the private angles as there. This changes only a
constant in the fixed-list failure bound. In particular the
cardinality of \(G_k\) never multiplies that bound. There is no
requirement of independence between failures at different indices.

After the choice of replica level and of the private phases, take
the cloud limit. At fixed \(k\) the good subset of \(G_k\) is
constant on a member of the cloud ultrafilter, since its power set
is finite. Denote this subset by \(G_k^{\rm good}\). It has more than three
quarters of the indices. For any \(g\in G_k\), even one selected at
this point, choose \(h\in G_k^{\rm good}\cap G_k^{\rm good}g^{-1}\). Thus \(h\) and \(hg\)
both passed the entire packet. Use the packet containing all retained
precisions for this product, so the same two indices work at every
one of them.

In the chosen archimedean coordinates a change of finite
marking is a group isomorphism on each original label. It
conjugates a control of the indicated type into another of that
type. At infinity every such control fixes the ideal recentered
product at each \(k\) by the finite permutation argument in the
proof of \cite[Proposition~7.8]{PS}. Its displacement on the
approximating product is at most twice the approximation error,
uniformly over the indices. These assertions use the same
geometric factors throughout, with no approximation of a word in
generators. At finite realization accuracy the additional distance
error is at most \(1/k\) by Lemma~\ref{disc:criterion}\textup{(ii)}
applied to all the displacements. The proof of that geometric
lemma uses just the list of permutations here, independently
of the selection argument. To pass to the receiver, use the deterministic
row-to-distance argument of \cite[\S8.4]{PS} on these two packets.
Indeed at any fixed precision the required rows at the two indices
are eventually in their packets with tolerances tending to zero.
The finite interpolation error, threshold mesh error and integrated
tail bound are uniform in the index. Letting the fixed precision
improve after the \(k\) limit thus gives the common distance
comparison for these two displacements. The geometric error then
tends to zero in the outer limit. This argument makes no sampling
claim about an index chosen after seeing the sampled data. Permutation isometry at the receiver gives
\[
 d(x,gx)=d(hx,hgx)\le d(x,hx)+d(x,hgx).
\]
Here \(x\) is the same arithmetic operand in all three distances.
Applying the argument to a maximizing \(g\) proves uniformity.
All arguments concerned the original product. Controls on its
graded factors follow by the joint-control argument in the proof
of \cite[Proposition~7.5]{PS}.
\end{proof}

\subsection{Realizing the list and ordering the limits}
We give the ordering and the scope of the simultaneous choices.
First fix the orbit space, the two exponent ranges and the uniform lower
bound \(\eta_*(s_+)\). Choose \(R\) as after
\eqref{alg:contradiction}, then \(D,M\), the shifts, the clocks
and the polynomial bounds for the scalar formulas. Take \(E_+\)
large for all these bounds. Enlarge the band to accommodate the fixed
markers, intermediate maps and lattices, and fix the grid range and the
uniform endpoint stability constants. The depths \(C_{\rm deep},C_{\rm cusp}\)
may be increased for these constants. Over the resulting fixed
ground field choose the \(d\) open sets as above. The powers in the estimates
for the common tests allow the subsequent choice of \(\eps\).
The bound for the number of intervals now depends on these fixed
choices. The finite lists for sampling include dyadic seed amplitudes
and pairs from dense sets of exponents as in \cite[\S8.5 and Appendix~B]{PS}
on the indicated ranges. The normalized arithmetic bounds for selection
hold uniformly throughout those ranges. The flag splitting is
used along sequences approaching generic exponents. In particular the finite list of shifts works even when
the centers depend on the selected exponents.

Include the following tests and their required products, with
disjoint auxiliary registers on different factors.
\begin{enumerate}[leftmargin=*]
\item Use full anchors, self-shears, controls, the component arrows
for scalar inputs and outputs, and the tests of the unit and paired
columns. Include the full products with repeated inputs, the zero
outputs and the equations on augmentations. No column on a path
factor needs to be identified by a rank calculation at a receiver.
For \eqref{alg:unit}, include the smaller scalar output in
\(u,B_{\rm dig}\), the restriction of the full output to this
subspace and both inclusions from the small to the full systems,
for outputs and for extensions. Use the unrestricted scalar input
for the extension inclusion. Only then impose the guard in the
smaller system \cite[Proposition~12.5 and \S12.5]{PS}.
\item In the arc use the fixed constant-path line, including the
solutions with guards. All scalar matched-image assertions in
Section~\ref{alg:guard} are used in arc labels. In the common
calculation use the fixed space \(U_B\), the zero moment,
divisibilities and the short readings above. Include all the
products retaining the witnesses for these restrictions.
\item For the comparison between the two, the only full-precision
line that has to be used in common labels at a receiver is on the
original \emph{unguarded} solution. Its size there is obtained by
permutation isometry from the arc after
Lemma~\ref{alg:forget}. More explicitly, the size with the
witnesses is a subgroup reading on the original product, and
projection to the moments subtracts the reading at moment zero.
The subgroup partitions on the labels correspond under the
contragredient permutation by \eqref{mark:relative}. Equation (7.9)
of \cite{PS} computes the two sizes intrinsically. This uses
neither a full-line comparison at infinity nor an identification
of two independently chosen graded representatives at \(p\).
\end{enumerate}

In the last item one needs the length calculus at that receiver
on the common product with the additional line filtration.
For precision about this requirement, the propagation in
\cite[proof of Proposition~7.5]{PS} through grading and products
uses the self-tests on the original factors and lower and upper
controls on products of those factors and auxiliary anchors.
The grading maps on the wires and hence the requisite control
indices can be specified from the finite group data. Apply
Lemma~\ref{lem:controls} to these additional controls. The grading
on the line and on the digit intervals can therefore take place
in one calculus there. At infinity the original caps give this
calculus directly. The argument for the guarded product uses
only its own arc markings throughout.

\subsection{Joint approximation at the infinite place}\label{disc:finitebridge}

There are two finite lists in this construction. At fixed accuracy the
\emph{arithmetic} list describes each operand by a bounded number of
operations before \(k\) grows. Its matrix entries may be sums with a
growing number of terms. The \emph{geometric} list at fixed \(k\)
contains, among other things, all lifts of certain holes and a mesh of
private phases. Its size can affect the threshold on the replica
number after the arithmetic selection. In particular we do not make
one arithmetic request for each point of the phase mesh.

The following list records where the sizes of the finite
families enter. Here a packet means all the retained row
approximations of one prescribed distance test.
\begin{center}
\small
\renewcommand{\arraystretch}{1.14}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.245\linewidth}
 >{\raggedright\arraybackslash}p{.31\linewidth}
 >{\raggedright\arraybackslash}p{.4\linewidth}@{}}
\toprule
Family & Arithmetic selection & Geometric realization at fixed \(k\)\\
\midrule
Initial factors &
Fixed expressions at the chosen accuracy &
One target on the entire private phase net\\
Endpoint motions &
Fixed gate formulas &
Two boundary values and all lifts on its own cover\\
Scalar outputs &
Joint and separate column tests &
Constant lifted template for each reading transported\\
Interval directions &
At most \(k^{d^2\eps}\) possible tuples &
Distances for the selected tuple with all witnesses\\
Controls &
Fraction of failing packets &
All displacements on one product\\
\bottomrule
\end{tabular}
\end{center}
In the last row the fraction is a single random variable
for each product and anchor type. Only the geometry requires
uniform success over the whole group at a finite scale.

\begin{lemma}[Joint approximation of the mixed systems]
\label{disc:criterion}
Fix the normalized datum, the auxiliary orders and the band as above.
For each fixed finite list of tests of this section and each
\(\delta_0>0\), choose a sufficiently large fixed recentering interval.
Use one grid and one set of geometric states at each \(k\) throughout
the comparisons. The preparations of
Sections~\ref{sec:implementation}--\ref{sec:marks} have the following
properties.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item Each initial factor has a seed expression prescribed before
sampling, with bounded format and known ancillary templates at
bounded signal distance from the origin. In one realization the
root mean square error over the private phases is at most
\(\delta_0+o_k(1)\) per factor. The geometric target of each seed
is the same for all these phases, with the same representative. The continuity statement of
\cite[Lemma~11.3]{MP} holds, including for convergent sequences
of phases through the cloud limit.
\item In this realization the energy per sheet for the lifted
boundary values of every endpoint and scalar transport can be
approximated to \(k^{-20}\) in squared signal units. The same
realization gives the prescribed distances to \(1/k\) in signal
units. They include the cap and tail tests, changes of marking,
distances between successive endpoint representatives, and
comparisons with readings. The constant boundary values for the
scalar output readings are allowed. Every occurrence of a given
point uses its one representative, with identical passive factors
on the two sides of a comparison.
\item Fix the transport angles and finite markings as in the
selection below. For dyadic seed amplitudes tending to zero
sufficiently slowly, the assertions hold on a set of \(k\)'s
in the scale ultrafilter, in the cloud limit at \emph{every}
sufficiently high dyadic replica level at each such \(k\).
The threshold may depend on the geometric data. The preassigned
arithmetic bounds are uniform after the cloud limit.
The final transport gates have no private phase variables.
\end{enumerate}
The energy and distance errors in \textup{(ii)} are relative to
the recentered geometric data. The energy tests use the actual
boundary values before replacing any factor by its arithmetic
approximation.
\end{lemma}

\begin{proof}
We give the underlying finite diagram. It is important to specify
its points before including any matrix which depends on the
replica number. In particular the realization concerns energies
of boundary data. We estimate the action of each Taylor matrix
after choosing the finite representatives.

\emph{The points on the diagram.}
On a lattice \(\Lambda\) of band width \(\nu\) use two copies of
the label group \((\Lambda/L^\nu\Lambda)^\vee\).
An ordered direct sum of lattices gives a product of label groups.
Use one named capped representative for each distinct initial
factor \(Y_i(k)\), the same one as in the constant-disc
construction. Products have disjoint copies of their factors,
including copies of a repeated \(Y_i(k)\). A change of marker made
by translating a whole band uses the identification of equal-width
bands before the test. No isomorphism of groups of different
orders is needed.

Make a separate entry for the actual field value at either end of
each motion. These points have exact caps at fixed \(k\).
Indeed the two grid products in the adapted frames and their higher
comparison are pad points. Linear changes preserve the pad, and
canonical restriction of a pad point is capped
\cite[after Definition~E.1, Theorem~E.6 and \S E9]{AC}.
This applies also to the scalar motions with the path factor held
fixed. In that case the label group is the dual of the reduction
of the lattice of the tensor product, with the two real copies as
above. In a scalar basis it is a product of copies of the path
label group. The integral scalar monodromy tensored with the
identity acts on this whole group by inverse transpose.
Taking the product decomposition at the split end uses this same
group. The small difference between the field value at the deep
end and the split product is kept as a distance test.

Here the grid is based on a single weight-one path. Where the
adjacent-index energy estimate calls for the normalized comparison
in the lower grid recursion, take the representatives of
\cite[proof of Lemma~9.5]{PS} for the moving field. The
ordinary grid representatives used for the seeds can differ
from them. Their agreement in macroscopic order, proved there,
allows us to include a distance comparison between the two.

More generally retain as two points any successive boundary
values identified only in macroscopic order, and include their
distance after the specified change of labels. Do this also
between each initial product and the first field value and at
the final flag used for testing. The comparison of representatives
in \cite[proof of Lemma~9.5]{PS}, the endpoint calculations of
Section~\ref{sec:mixed}, and stability in \cite[Proposition~9.1]{PS}
give \(o_k(1)\) for these distances in signal units. This equality
of limiting objects gives no rate for the energy on the next cover.
We never replace a field value in that energy by its neighbor.

\emph{A tuple for each cover.}
Let \(e\) index one motion and \(x_e,y_e\) its actual field values,
expressed on the same group after the local choices of lift.
For the connected frame cover with deck group \(\Gamma_e\), put
\[
 \mathcal H_e=
  \big((\Pi_g^{-1}x_e)_{g\in\Gamma_e},
       (\Pi_g^{-1}y_e)_{g\in\Gamma_e}\big),\qquad
       \mathcal J_e=|\Gamma_e|^{-1}J_{\widetilde X_e}(\mathcal H_e).
\]
Here the lifts are numbered by right multiplication from each chosen
lift, as in Section~\ref{sec:mixed}, and \(J_{\widetilde X_e}\)
is the energy of the hole data on the compactified cover. Equivalently,
for any finite trivializing cover use its labelled lifts and divide
by its degree. For a scalar motion use the corresponding permutations
of \cite[\S9.3]{PS}. In each case the entire tuple is obtained from
two points by group isomorphisms. Each lift uses the image of the
representative of its point. It requires no additional choice of
representative. The frames and the lift choices here are those at
infinity. A different lift at an endpoint permutes its entries with
the corresponding coordinate change.

For a terminal motion followed by an initial motion, keep one such
tuple on each of the two covers. Passing the terminal coordinate
change through the second action is legitimate by
\eqref{mark:product}. This is a group isomorphism on the band.
The two hole problems need no simultaneous extension of fields to
a surface with two varying coordinates. Their only common data
are labelled points and the intervening distance tests.
If a logarithmic step is split at an auxiliary point, use its
same lift on both steps as in \cite[after Proposition~9.6]{PS}.

Choose one enlarged cap interval containing the original caps,
all fixed reading times and the cap and residue temperatures
used before recentering. Translate and recenter with this interval.
The recovery template \(E(Z)\) of \cite[\S11.7]{MP} is chosen
afterwards on the finite-bottom registers. Its temperature is
not required to lie in the recentering interval.
Lemma~H.2 of \cite{AC} preserves distances on these capped points,
intertwines each group isomorphism on the active registers, and
does not increase \(\mathcal J_e\). Thus we may use the same tuple
formula in the recentered system with the permutations acting only
on the finite-bottom labels. Include the two cap comparisons, the
signed swaps with fresh anchors and the distances of the finite
geodesic means used to bound the tails in
\cite[proof of Proposition~9.6]{PS}. These involve only products,
permutations, distances and geodesic interpolation. All tests of
cap invariance are prescribed on the ideal representatives. Their
displacements in a finite realization need only approximate zero.

There is no passage from an asymptotic self-shear to an exact
cap in this assertion. The original caps are exact in the
stabilization at each \(k\), prior to passing to signal order.
The canonical restrictions are capped by
\cite[\S E1, after Definition~E.1]{AC} and the residue
operations preserve caps by \cite[\S D6]{AC}. The cap
interval may be enlarged. For example a fresh anchor at a
lower temperature is controlled by the old lower anchor.
A commutator of the addition into a fresh old lower anchor
with its addition into that colder target gives the required
addition, and product isometry removes the fresh old anchor.
The upper cap follows by the reverse chain of additions.
Thus we can take common temperatures \([-M_*,U_*-M_*]\)
containing the fixed cap intervals and the finitely many
reading temperatures. For the quotient reading keep both the
recentered reading and its replacement by the cyclic-section
template in the diagram, together with their distance. The
\(1/k\) realization error applies to this distance as well.
The separate error for the change of subtraction law will
be estimated in Section~\ref{sec:scope}.

\emph{Readings and arrows.}
A homomorphism \(f\) of the wires is tested by the label
isomorphism
\((\xi,\upsilon)\mapsto(\xi-f^{\mathsf t}\upsilon,\upsilon)\)
on their product. A simultaneous system of homogeneous equations
on a product wire \(A\) specifies a subgroup \(H\subset A\).
Use the quotient \(A^\vee\to H^\vee\) for the reading, retaining
all witnesses. For example, if \(P\) is the map to the full moment
wire and \(H_0\) imposes the other equations, take
\(H_0\cap P^{-1}(D)\) on the original wire and
\(H_0\cap\ker P\) for the subtracted reading. Here \(D\) may
specify the full restriction to \(U_B^Q\) followed by either
interval test of Section~\ref{alg:digits}. Thus the projection
to the initial inertia quotient, the repeated-input diagonal,
augmentation, the guard constraints and the zero-output equations
require no transformation of a transport field by a noninvertible
map. Use a single named product for every test of that product,
in particular for all the control permutations in
Lemma~\ref{lem:controls}. Nonlinear permutations act after
recentering. The full change of a line at a receiver is an identity
of the specialized arithmetic operands in Section~\ref{sec:marks}
and requires no extra estimate of the archimedean displacement
of that change.

There is a separate choice for a positive-time scalar output
reading used as transport data. On the finite-bottom labels use
the exact template of \cite[proof of Proposition~9.6, Transport of
the readings]{PS}. The dual shear preserves the output label
and the other changes permute the output labels and act within
the fibers. By the common tap rule of \cite[\S B6]{AC}, the
template is invariant under these permutations. Its tuple is
constant and has energy zero. Use that template, with the same
passive references, for both occurrences of the reading in a
distance comparison and in its transport. If section coordinates
are needed for another quotient reading, the change of subtraction
law in \cite[Lemma~10.3]{MP} and \cite[paragraph preceding
Proposition~8.6]{PS} is made only in a distance test. In particular
the carry error is never an allowance in a transport energy.

\emph{One finite realization.}
Adjoin the points, lifted tuples and tests above to the finite
phase nets for the seed preparations. All covers, including
the covers used by those nets, are fixed at this step. Their
number and degrees may depend on \(k\). The additional geometric
tests are permitted by \cite[end of \S11.7]{MP}. More precisely,
\cite[\S H4c]{AC} and \cite[\S11.4]{MP} realize the union by
the following procedure.

Choose a common finite ray time \(s_*\) in recentering.
After translation the old reference on an alphabet \(X\)
has temperature \(U_*-s_*\). Use a single identification of
the old spectator alphabet on a joint register and decompose
it on products as needed. Different identifications differ
by an old spectator permutation, trivial on the recentered
capped point by \cite[proof of Lemma~H.2]{AC}. Use disjoint
extra spectator sets on factors occurring together, with
the unused reference factors padded on other occurrences.
This is possible by \cite[\S D1]{AC}. A finite spectator
set may be moved away from a reserved finite set by a
permutation fixing the point in the stabilization.

All comparisons have identical passive references on the two
sides. A joint representative need not split off its spectators.
Extend all active operations by the identity on them and include
their dimension in \cite[Theorem~C.29]{AC}. This changes neither
the frame bounds nor the cover degree. After comparison with
geometric points, identical passive factors cancel between
arithmetic operands by \cite[\S B5]{AC}. The old bottom
temperature and these spectator counts are thus absent from
the prescribed arithmetic scores and wire counts.

Approximate in the spectator and replica completions at one
dyadic level \(n_0\), still with centered points. Repetition to
any dyadic \(n_*\ge n_0\) preserves the tests in replica units.
Indeed the center cross term of \cite[Theorem~B.12]{AC} vanishes.
The squared distances and transport energies multiply by the
replication factor before normalization, and the repeated
permutations and geodesic operations commute with repetition
\cite[\S D1 and \S H4c]{AC}. At the chosen level take a common
sufficiently low old bottom temperature and fresh finite
representatives, one per named point. The common bottom lets
the old references on \(X\) and \(X'\) give the reference on
\(X\times X'\) by the equal-tap rule. Templates on the active
registers are exact. For a repeated point use copies of this
representative in the prescribed slots.

The transport functionals are continuous on the finite tuples of
lifts, also under the preceding changes of space
\cite[\S C6]{AC}. At fixed \(k\) there are finitely many such
functionals. Choose the intermediate accuracies for the entire
list so that each degree-normalized energy in squared signal units
has error at most \(k^{-20}\) and every specified signal distance
has error at most \(1/k\), decreasing the accuracies further for
the seed tests if needed. These bounds compare with the
\emph{recentered} energies and distances. When the distance itself tends to
zero, the realized distance therefore tends to zero. At fixed
\(k\) the geometric diagram may have many entries. No estimate uniform
in the number of lifts is used. The dependence on that number
is confined to the geometric threshold for \(n_*\) and to the
choice of representatives. The matrices with mode counts depending
on \(n_*,B_{\rm cl}\) are built only afterwards.
For radix five the same argument uses
\cite[Appendix~A.1--A.4]{PS}, with the replica number still
dyadic.

\emph{Simultaneity and tolerances.}
For clarity, consider one occurrence of a shifted row with polynomial
output basis indexed by \(\alpha\). At the logarithmic identity its
output has one initial copy of the path space for each \(\alpha\),
twisted by \(i_0+|\alpha|\), and the input has a copy twisted by
\(M\) for each input variable. Move each copy by the terminal and
initial actions, keeping a pair of boundary tuples for each copy.
After the two motions the direct sum of the output copies is the
coefficient space of the polynomial block. In its fixed monomial
basis, an integral monodromy translation matrix \(B_1\) acts by \(B_1\otimes 1_E\).
The entry in position \((\alpha,\beta)\) is the integral scalar
\((B_1)_{\alpha\beta}\) times the identity of the very same path
lattice. The same observation applies to an input-to-output
shear, now on the joint space. Hence the next boundary tuples
use permutations of precisely the product label set already
specified. In particular a different Taylor order or a change of
scalar variable introduces no map from a representative on one
label group to an unrelated representative on another. A repeated
input in a different row is a new factor, with equality imposed
on the wires. More precisely the name of an initial state includes
its lattice, band, twist and assigned marker. Equal names specify
identical choices of geometric point and arithmetic preparation.
Two different twists can have the same underlying path lattice
without having the same initial state. No equality between the two shifted Hodge flags
has been assumed.

For each prescribed expression use the finite net in the proof
of Lemma~\ref{lem:joint-seeds}, with its one target \(Y_i(k)\)
at every sample. Add the preceding tuples, including the
distance between each copy of this target and the first
boundary value. Under the simultaneous realization just given,
the net argument of that lemma uses exactly the same geometric
distances as before, to within the chosen tolerances. In
particular it proves \textup{(i)} in the realization of
\textup{(ii)}. The bound on a sum of leaf errors involves the
number of occurrences in one prescribed expression, independently
of the size of the net.

At a fixed accuracy take the maximum of the finitely many
normalized seed energy bounds \(\epsilon_k\) of
Lemma~\ref{lem:joint-seeds}. If the list of retained dyadic
amplitudes ends at \(2^{-J_k}\), choose the smallest retained
amplitude at least \(\sqrt{\epsilon_k}\), for \(k\) with
\(\epsilon_k\le 1\). It is bounded by
\(2\max(2^{-J_k},\sqrt{\epsilon_k})\). Thus as \(J_k\to\infty\)
the seed leak tends to zero. This argument is along the chosen
scale ultrafilter. The tolerance for each lifted energy is chosen
at fixed \(k\), before the final replica level. One may further
decrease all intermediate tolerances to meet the finite lists
of the seed construction. None of these choices changes any
of the arithmetic gates as functions of the parameters. In
particular the pole, slope, determinant and format bounds of
Sections~\ref{sec:implementation}--\ref{sec:mixed} still hold
uniformly in the replica level after the cloud limit. This gives
\textup{(iii)}.
\end{proof}

\subsection{Simultaneous comparison at all receiving places}\label{sec:scope}

\begin{theorem}[Comparison for the mixed path systems]\label{thm:simultaneous}
For the normalized data of Section~\ref{sec:transfer}, the
comparisons in Assertion~\ref{hyp:comparison} hold with the
uniform lower bound of \cite[Proposition~9.1]{PS}. One can use any
fixed auxiliary order \(R\) with the subsequent choices made as
in Sections~\ref{alg:flags}--\ref{sec:sampling}.
\end{theorem}
\begin{proof}
We apply \cite[Propositions~8.5--8.6 and~7.8]{PS}. We specify
the requests, the choice of representatives and the passage from
the compared operands to the three parts of
Assertion~\ref{hyp:comparison}.
Throughout this proof (i)--(iii) refer to
Lemma~\ref{disc:criterion}. All distances use signal units.

\emph{Prescribing the comparisons.}
For each fixed stage include both full anchor rays, all subgroup
readings at the indicated finitely many times, the controls, and
distances between two placements of each operand in disjoint
auxiliary registers. The last tests will remove the auxiliary
registers. Each prescribed reading on labels $X\to Q$ can use a
section on cyclic generators. If $Q$ has $m$ such generators, the
change from the original subtraction law to the product law has at
most $2^m$ possible carries in either direction. For a recentering
interval of width $U_*$, the error on the reading is at most
\[
       2U_*\sqrt{m\log 2/\log k}+o_k(1)
\]
by \cite[before Proposition~8.6]{PS}. Here $m$ is bounded. This
replacement is made on the reading alone. Keep $U_*$ fixed until
after the limit in $k$.

For a scalar extension also include its starting product $S$, the
ramp gate $T$, the output reading $R'$ and the pairs
\[
       (S,R'),\qquad (TS,R'),\qquad (TR',R').
\]
Use exactly the same preparation of $S$ in the first two pairs,
with origins on the additional modes. These tests are required
even when the arc comparison is only one-sided.

\emph{Rows and signs.}
For each ordered pair take both orientations and a dense countable
set of normalized thresholds, exhausted in finite lists. At each
fixed precision use the finite presentations of \cite[\S8.4]{PS}.
For operands $X,Y$ on a register of dimension $b$, put
$Y'=Y[-\sigma]$. The switch formula \cite[(8.6)]{PS} uses the
combination
\[
  \frac{f(E,S_\vee)-f(E_{Y'})-f(E_X,S_X)}{bR_*},
\]
where $E$ contains the equations of the two operands and $S_\vee$
adds their outputs. In a single-operand term the entire final gate
can be removed by changing rows. Its normalized determinant cost
is $o(1)$ by the determinant test. Indeed each column of the operand carries
that same gate on the left. Once it is removed, only seed matrices,
permutations and fixed scores remain. The two subtracted terms
therefore use the two-sided seed estimates, also on the arc.
Only the positive term needs an arc upper estimate. Consequently,
once the rows have been selected, both directed
increments agree in the common case and are bounded above at $p$
by their values at infinity on the arc, up to the approximation
errors. To pass to distances use the unit Lipschitz estimate
in the threshold, then integrate the two increments using the
uniform quadratic tails of \cite[\S8.4]{PS}. Remove the row
approximation error after this integration. For the resulting
arithmetic operands this gives equality in the common case and
$d_p\le d_\infty$ on the arc, in the limit. There is no
finite-level equality of distances asserted here.

\emph{Choosing one realization.}
All discrete instructions are functions of the fixed algebraic
data, the scale and the indicated parameter choices. Sections,
coordinates and the maps in successive products and quotients can
be chosen by fixed rules. Closing the countable list under finite
strings of these operations therefore preserves countability.
For the interval readings enumerate the possible short digits
as above. For a control include the bad-fraction test of
Lemma~\ref{lem:controls}, with one packet containing \emph{all}
retained row approximations for each index at that stage.

We describe explicitly the diagonal choice in the proof of
\cite[Proposition~8.5 and Appendix~B.3]{PS}. At stage \(m\ge2\)
take finite initial lists of prescriptions, geometric accuracies,
recentering intervals, rational reading times, thresholds and row
precisions. Use every requested combination with the first \(m\)
rational pairs in dense lists for \(a,s\) and with
\(\theta_{\rm seed}=2^{-i}\), \(0\le i\le m\). A particular geometric
accuracy and recentering interval use the same fixed preparation
when its row precision is increased. In particular the dilution
described below is part of that preparation, chosen before sampling.
Use the bounds preceding \cite[Proposition~8.5]{PS} uniformly over
the retained parameters for each fixed preparation. The number
of terms in a scalar sum and the number of sheets of a cover
do not count as separate arithmetic operations in this bound.
At fixed \(k,m\) take one number field containing the data, independent of the
cloud and replica indices, large enough for the markings, frames
and root meshes of this list.

Use the joint law in that proof with the fixed-density embedding
choices above in place of candidate sampling. Use one geometric
functional and compatible placements at all replica levels,
with the local functionals sampled conditionally on each embedding
for each parameter. Use common root covers at infinity and common
generic phases for shared variables at each receiver. At cloud
index \(B_{\rm cl}\) and replica number \(2^j\) define a success
bit as there, requiring all retained row tests at tolerance
\(1/m\) outside a set of private phases of measure at most \(1/m\),
with the indicated modification for controls. Include the
good-place tests and the growing finite list of template
conditions of that proof. In the following display one may use
the cloud-ultrafilter limit in place of the inner limsup if
that is how the cloud estimates were obtained. For each fixed \(m\) the probability
of a zero bit satisfies
\[
 \lim_{k\to\infty}\ \sup_{j\ge0}\ 
    \limsup_{B_{\rm cl}\to\infty}
       \Pr(\text{zero bit at }j)=0 .
\]
In fact the number of receivers is fixed, the only growing
union bound is the one over short directions, and the common
guard tests pay only a fixed density. The arc upper estimate
at \(p\) is pointwise, with the two other row terms using the
common seed estimates. The last Markov inequality over the
private phases costs a factor \(m\) at this fixed stage.

Choose increasing thresholds \(K_m\to\infty\) so that for
\(k\ge K_m\) the limiting success probability is at least \(1/2\)
at every level and all deterministic arithmetic error bounds for the retained
choices, including each fixed preparation and dilution, meet
the requested tolerances after the cloud limit. No smallness
of an as yet unchosen geometric approximation is required here. At scale \(k\)
use the largest \(m\) with \(K_m\le k\). At fixed \(k\), if a
cloud ultrafilter was used, take an ordinary subsequence realizing
the countably many level probabilities and template conditions
before applying \cite[Lemma~8.4]{PS}. This fixes the transport
angles through the cloud limit and leaves infinitely many
successful dyadic levels on a single subsequence of cloud
indices. Stabilize the restrictions of the embeddings to the
finite data field by further passage to a subsequence. No
intersection of infinitely many success events at one finite
cloud index is needed. Use a single cloud ultrafilter on
the common subsequence at this \(k\), so that every successful
level still has its prescribed comparisons.

With these data form the grids using one scale ultrafilter.
Choose limiting exponents in the indicated open ranges off the
exceptional sets of \cite[Proposition~9.1]{PS}. Approximate them
by pairs from the retained lists. The comparisons use the actual
tested radii, without a continuity claim in the exponents.
Keep the grids and these exponents at every outer geometric stage.
For each fixed finite geometric list and accuracy choose the
reciprocal seed amplitude to be a power of two tending to infinity
no faster than the retained maximum and the finitely many
admissible bounds in (iii). At each such \(k\) form the finite
geometric diagram and take a successful dyadic level above its
threshold. This threshold may depend on the lifts and the
geometric phase nets, which enter no arithmetic union bound.
Double only completed centered points. Choose fresh finite
representatives at that level before constructing the
replica-dependent matrices.

There is a distinction between equal arithmetic formulas and
geometric representatives at an intermediate endpoint. One must
not replace boundary data in a small-energy estimate just because
two representatives have distance $o_k(1)$. Instead, let $a_i,b_i$
be the source and target chosen for the $i$th transport. Retain
the pair $b_i,a_{i+1}$ as two test points. Equality in limiting
order, with the same markings, means $d(b_i,a_{i+1})=o_k(1)$ in
signal units, and recentering preserves this distance. The realizations
in (ii) keep that bound. The energy estimate of
Section~\ref{sec:mixed} and the scalar calibration of
\cite[Proposition~9.6]{PS} are applied to each pair $a_i,b_i$
separately. To see why the error in (ii) is sufficiently small,
an excess $e$ in squared signal energy costs
\[
               O\!\left(\frac{eR_*}{\lambda D_*}\right)
\]
in the normalized leak, by \cite[(9.16)]{PS}. The scalar transport
has $\lambda D_*\asymp R_*k^{-9}$ and the path transport has
$\lambda D_*\asymp 1$. Thus $e=k^{-20}$ suffices in both cases.
An allowance $1/(k\log k)$ alone would not suffice for the scalar
transport. For each fixed accuracy first choose the number of
auxiliary copies for the tail tests, then the tail threshold
as in Section~\ref{sec:mixed}. The contribution from the
bounded threshold interval tends to zero, since its length
is now fixed and the zero-threshold leak tends to zero.
Thus with the tail chosen small enough the calibrations give
$d(T_i a_i,b_i)\le\delta_0+o_k(1)$, padding every other mode by
its origin. For a fixed chain of $l$ isometries we use
\[
 d(T_l\cdots T_1 a_1,b_l)
 \le \sum_{i=1}^l d(T_i a_i,b_i)
        +\sum_{i=1}^{l-1}d(b_i,a_{i+1}).
\]
The same argument joins the seed to $a_1$ and the last endpoint
to its chosen representative in the tests. No such join is used
to transfer an energy bound. For a reading preserved by scalar
monodromy the constant field supplies energy zero before
approximation. This is the additional calibration in the last
scalar test.

Before the final gates, dilute each ancillary template $F$ by
placing it in turn in $q$ slots, with origins $O$ in the others,
and taking successive geodesic means with fractions $1/j$ at step
$j$. For the ideal product the residual auxiliary distance is
$d(F,O)/\sqrt q$. By convexity the error is bounded by the mean of
the errors of the placements. Choose $q$ at fixed accuracy before
sampling. Use identical placements and means for shared inputs
in the common and arc preparations. The errors in (i) and (ii)
then add at most linearly over the fixed list by product isometry,
convexity and isometry of the gates.

\emph{Selecting the private phases.}
Here are explicit choices of the tolerances in this argument.
Fix the finite list of original products at one outer stage.
Let \(M_0\ge1\) count the named operands before the permutations
used for their tests. Let \(L_0\ge1\) bound, in any one operand,
the number of occurrences of initial factors plus the number
of transport steps. These two counts precede the choice of the
seed accuracy. In particular \(L_0\) counts a seed once,
regardless of the number of leaves in its construction. Let
\(\zeta>0\) be the desired error and take
\[
             0<\delta_0<\frac{\zeta}{8L_0\sqrt{M_0}} .
\]
Use this allowance for each seed and each calibration. Once
the templates are prescribed, take \(q\) so large that their
remaining distance after dilution is at most \(\delta_0\) per
seed. All these choices are made before sampling. The preceding
inequalities bound the root mean square error on any named
operand by \(2L_0\delta_0+o_k(1)\). Repeated placements in the
dilution only average the same bounds. For the supremum over
any family of simultaneous relabelings the very same estimate
holds by isometry.

By the union bound on these \(M_0\) operands and Markov's
inequality the measure of the set on which some cloud error
exceeds \(\zeta\) is at most
\[
     M_0(2L_0\delta_0+o_k(1))^2/\zeta^2<1/4
\]
for sufficiently large \(k\) in the chosen ultrafilter.
In particular the closed set of acceptable private angles
has measure greater than half. This estimate does not count
individual control permutations, lifts or net points.

At each successful cloud index
the arithmetic good set has measure greater than half as well.
Choose one angle tuple in the intersection. Compactness gives
its ultralimit on the fixed root cover. By the sequential
continuity in (i) this tuple represents the same cloud operands
as the sequence. Apply the arithmetic row estimates to the
chosen sequence of phases. Only the metric operands need to
agree with those at the limiting phase. We require no closure
of a row success event. All later gates are isometries independent of
the private angles. This argument requires no uniform convergence
of the finite-index errors on the angle space.

\emph{Choice of controls after the phase selection.}
The selected sets of good indices in Lemma~\ref{lem:controls}
need not be known when choosing the geometric representatives.
At fixed \(k\) the entire finite control group can be included
in the geometric list of Lemma~\ref{disc:criterion}. More
explicitly, if \(X\) is one of the capped recentered products
and \(\widehat X\) its representative, include the distances
to all translates by these controls, always using the same
\(\widehat X\). Ideal invariance gives
\(\max_h d(\widehat X,h\widehat X)\le 1/k\).
For the final arithmetic operand \(X'\) at infinity this yields
\[
    \max_h d(X',hX')\le 2d(X',\widehat X)+1/k ,
\]
with the common auxiliary origins understood. The event on private
phases therefore needs to control only the original operand.
For the arithmetic rows we have required success for a fraction
of the indices, with one packet at all retained precisions for each
index. On a member of the cloud ultrafilter these successful
indices are fixed at the given \(k\). Using both \(h\) and
\(hg\) from this same set now gives the control for every full
marking \(g\) at the receiver. This use of the geometric list
introduces no factor \(\#G_k\) in an arithmetic error bound.

\emph{Support and exactness.}
Apply \cite[Proposition~8.6]{PS} with the same grids at every
outer stage. Take the $k$-limit at fixed depth and accuracy before
exhausting the tests. The two placements agree in the outer limit
because their distance is bounded by the sum of their approximation
errors at infinity and the comparison is at least as strong at $p$.
Permutation isometry gives the same statement for any pair of slots.
The support argument of that proposition therefore applies. At
finite levels all modes and ancillary factors were still present.

For the scalar columns, center $T$ locally after evaluation.
Its determinant bound makes the cost $o(1)$. For this centered
gate $\widehat T$ use
\[
 \big|d(\widehat T S,R')-d(S,R')\big|\le d(\widehat T R',R').
\]
The right side tends to zero by
Lemma~\ref{disc:criterion}\textup{(ii)} and the calibration
of the third scalar pair.
Thus the required output distance is preserved even on the arc.
The comparison used here is between \(S\) and \(TS\) at
the same receiving place. Only the displacement of \(R'\)
must tend to zero there, for which the one-sided comparison
suffices.
Here is the dimension argument of
\cite[Corollary~7.9 and Proposition~10.4]{PS} at this step.
Write \(A,B\) for the input and output wires, \(D,O\) for
their objects and \(E\) for the transported extension.
The output inclusion and the input projection are tested by
shears. The two full anchor readings give \(|E|=|D|+|O|\)
and preserve the separate sizes. The preceding equalities
for \(R'=r_{0\oplus B}(t)\) at each positive integer \(t\)
give, after the metric limits,
\[
                 m_E(0\oplus B)=m_S(0\oplus B)=|O|.
\]
Thus \(E|_{0\oplus B}\) contains \(O\) with equal size, so
equals \(O\). Its input image lies in \(D\) with size
\(|E|-|O|=|D|\), hence equals \(D\). These two equalities
apply to the joint column as well as to each separate column.
In particular, when using a paired image we take both columns
with their common input and repeat the test on this larger
system. We do not infer the kernel of a joint map from the
dimensions of the separate kernels.
For the unguarded products the relabeling at $p$ is made before
taking limits, with the same auxiliary placements on both sides.
In particular a chosen algebraic root of $1-t_*^j$ in a common
formula need not be carried by the sampled embedding to the root
near one. The ratio of the two determinations is a root of unity
on the common mesh. Use \cite[(10.2)]{PS} at the intervening
logarithmic and ramp endpoints. The source permutation cancels
against the previous target permutation, leaving an output
translation preserving zero output and fixing ordinary scalar
inputs. There is no conditioning on an increasing field of roots.

\emph{Recovering the required sizes.}
For a fixed outer stage take the limit in \(k\) at its fixed
recentering depth, width and accuracy. The errors for cyclic
sections vanish in this limit. In a further pointed limit let the
depth and width grow, exhaust the tests and send the approximation
errors to zero, as in \cite[proof of Proposition~8.6]{PS}. The
origins for the extra registers and the recentered cold state
give the base points. The bounds on distances to the base points
follow from the fixed caps and the comparisons to the cold state.
In particular we do not let a fixed-time reading tend to infinity
while taking a finite approximation.

By both full anchor rays the total sizes agree, and the shears and
controls give the required arrows and the length calculus on each
product \cite[Propositions~7.5 and~7.8]{PS}. The zero-moment and
\(U_B\) tests and both preimages in \eqref{alg:interval} are
common comparisons. The positive reading on the guarded arc gives
the lower bound on the restriction with \emph{all} the witnesses.
These are precisely the measurements in
Assertion~\ref{hyp:comparison}\textup{(a)}.
For \textup{(b)} we used the extra isometry test for the output
kernel, including for every vector of scalar columns. The graph
of the simultaneous guard coordinates is tested with its guard
coordinate retained. It projects injectively to the guard, whose
size is conserved. The arc lower bound for this graph thus gives
its whole domain. The two unit computations and the ordinary
pairs in Lemma~\ref{alg:paired} use common equality, and the
enlarged paired image uses the arc rank bound. All these
comparisons therefore hold on the specified shared domains and
outputs, as required in Section~\ref{alg:guard}.

Finally, part~\textup{(c)} uses an equality on the original
products at the receiving place. The common and arc calculations
there have the same functional with parameter \(k^a\lambda\),
the same roots for shared variables, and the same seed expressions,
dilutions, and placements. Apply
\eqref{mark:relative}--\eqref{mark:direction} before the metric
limits. The resulting permutation is the identity on the auxiliary
registers. It sends the unguarded solution with the arc line
to the common one with the full transported line. The corresponding
quotient readings have the same distance by isometry.
Indeed the two partitions correspond, and labels within a
fiber of a template may be permuted. The active permutations
therefore induce the required equality in the limits with the
same unguarded factors as in \textup{(a)}. This argument does
not send a full-line reading through the common comparison from
infinity. Its use at the receiver is justified by
Lemma~\ref{lem:controls}. Lemma~\ref{alg:forget} now applies
before \eqref{alg:subtract}. All reading times can tend to infinity
by the finite-time bound in Section~\ref{sec:rules}.

The same grid and limiting exponents were used for the whole
calculation. Its active increment is bounded below independently
of the orders by \cite[Proposition~9.1]{PS}. This proves all the
assertions.
\end{proof}

\clearpage
\subsection{Transfer and its consequences}\label{sec:finish}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:short}]
Fix a normalized datum and a polynomial of weighted degree
at most \(N\) vanishing on its numerical values. If the
corresponding row after shuffle were nonzero on the orbit
span, Theorems~\ref{thm:simultaneous} and~\ref{thm:conditional}
would give, for arbitrarily large \(R\),
\[
 \frac{\eta_*(s_+)}3(R+2)
 \ \le\ \frac{\eta A}Q
 \ \le\ dW\bigl(1+(1-\eta)(1+n)\bigr)
 \ \le\ dW(2+n).
\]
The middle inequality is \eqref{alg:contradiction}. The
number of independent directions \(d\), the initial length
bound \(W\), the dimension \(n=\dim V\) and
\(\eta_*(s_+)>0\) are fixed before choosing \(R\). Hence the row
annihilates the orbit span. This proves \(\ST_p(N)\). Every
polynomial has finite weighted degree.
\end{proof}

\begin{corollary}[Numerical periods and higher localization]\label{cor:closing}
For any prime \(p\) and any number field \(F\), all three
assertions of Theorem~\ref{thm:main} hold at every \(v\mid p\).
Let \(S\) be any finite set of places of \(F\) containing
the infinite places and the places above \(p\). For each
integer \(r\ge2\) and \(R=\Q_p,\Z_p\),
\[
 \ker\!\left(H^1(G_{F,S},R(r))
       \longrightarrow\prod_{w\mid p} H^1(F_w,R(r))\right)=0.
\]
In the same range one has
\[
 H^2(G_{F,S},(\Q_p/\Z_p)(1-r))\simeq
 \begin{cases}
  (\Z/2\Z)^{r_1(F)} & p=2\text{ and }r\text{ even},\\
  0 & \text{otherwise}.
 \end{cases}
\]
Here \(R\) denotes the coefficient ring and \(r_1(F)\) the
number of real places.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:short} supplies \(\ST_p(N)\) in each finite
degree for the chosen embedding. The reduction in
Section~\ref{sec:ring} gives Theorem~\ref{thm:main}. To apply
Corollary~\ref{cor:finite}, choose one totally imaginary Galois
overfield \(L\) of \(F\) as there, returning to the notation
of Section~\ref{sec:schneider}. Take \(N\ge\max(1,rm_F)\).
Every polynomial test used for a minor is now covered.
Simultaneity in Theorem~\ref{thm:simultaneous} is needed for
the systems of one row at a time. No simultaneous arithmetic
realization for different fields, twists or minors is necessary.
\end{proof}

\clearpage
\phantomsection

\end{document}